\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,array}
\usepackage[margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\LeanRef}[1]{{\footnotesize\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}

\title[Perfect powers in homogeneous cyclotomic forms]{Perfect powers in homogeneous prime cyclotomic forms}
\author{Chang Liu}
\date{}
\hypersetup{pdfauthor={Chang Liu},pdftitle={Perfect Powers in Homogeneous Prime Cyclotomic Forms},pdfsubject={Number theory}}
\begin{document}
\begin{abstract}
For an odd prime \(p\), we classify the integer solutions
of \((x^p+y^p)/(x+y)=p^\epsilon z^n\) with \(\gcd(x,y)=1\), \(xy(x+y)\ne0\),
\(\epsilon\in\{0,1\}\) and integer \(n>1\). For \(p=3\) we give an Eisenstein
parametrization. For \(p\ge5\) all nontrivial solutions belong to
a rank-one elliptic family at \((p,n,\epsilon)=(5,2,0)\).
We combine a uniform descent for squares at five prime indices,
cubic descents, a cyclic height comparison and finite sieves.
The classification has been formalized in Lean~4.
\end{abstract}
\maketitle
\vspace*{-1.45\baselineskip}
\section{Introduction and statement of the classification}
For an odd prime \(p\), write
\[
 F_p(x,y)=\sum_{j=0}^{p-1}(-1)^j x^{p-1-j}y^j.
\]
Thus \(F_p(x,y)=(x^p+y^p)/(x+y)\) for \(x+y\ne0\). We require
\(x,y\in\Z\), \(\gcd(x,y)=1\), and \(xy(x+y)\ne0\) throughout.
The equations studied here are
\begin{equation}\label{eq:main}
 F_p(x,y)=p^{\epsilon}z^n,\qquad
 \epsilon\in\{0,1\},\quad n\in\mathbb N,\quad n>1,\quad z\in\Z .
\end{equation}

\begin{theorem}\label{thm:main}
The solutions of \eqref{eq:main} are as follows.
\begin{enumerate}
\item If \(p=3\), let \(\omega^2+\omega+1=0\), \(\pi=1-\omega\).
All solutions are given by
\[
 x+y\omega=\eta\pi^\epsilon(a+b\omega)^n,\qquad
 |z|=a^2-ab+b^2,
\]
where \(\eta\in\{\pm1,\pm\omega,\pm\omega^2\}\),
\(a,b\in\Z\), \(\gcd(a,b)=1\) and \(3\nmid a+b\). Discard outputs
with \(xy(x+y)=0\), and take \(z>0\) if \(n\) is odd.
\item If \(p\geq5\), the only solutions other than those in (3)
are \(\epsilon=0\), \(x=y=\pm1\), and \(z^n=1\).
\item For \((p,n,\epsilon)=(5,2,0)\), the nontrivial solutions,
up to the interchange of \(x,y\), simultaneous sign change of
\(x,y\), and sign change of \(z\), are obtained as follows. On
\(E:V^2=U^3-5U^2+5U\) let \((U_m,V_m)=m(5,5)\), \(m\geq2\).
Write \(r_m=U_m/V_m=a_m/b_m\) in lowest terms with \(b_m>0\), and set
\[
\begin{aligned}
 g_m&=\gcd(b_m+a_m,b_m-a_m),\\
 (x,y)&=g_m^{-1}(b_m+a_m,b_m-a_m),\\
 |z|&=\frac{(x+y)^2}{4}\left|(2U_m-5)r_m^2-1\right|.
\end{aligned}
\]
In particular there are infinitely many positive primitive pairs
in this exceptional case.
\end{enumerate}
\end{theorem}

The form \(F_p(x,y)\) is the homogenization of the
cyclotomic polynomial \(\Phi_p\) evaluated at \((-x,y)\).
Thus \eqref{eq:main} is a homogeneous variant of the prime-index
Nagell--Ljunggren equation. The factor \(p^\epsilon\) records the
possible contribution of the ramified prime. Allowing both bases
to vary introduces an infinite family already at \(p=5\).

\subsection*{The square equations.}
With \(y\) replaced by \(-y\), Walsh's result on Lucas sequences
\cite[Th.~1(i)]{Walsh} gives infinitely many primitive integer solutions
of \(F_5(x,y)=z^2\). At \(p=5\), the two genus-one curves obtained
from \eqref{eq:main} with \(n=2\) occur in Poonen's work
\cite[\S3]{Poonen98}. Their ranks over \(\Q\) are one and zero,
respectively, for \(\epsilon=0\) and \(1\).
Section~\ref{sec:quintic-even} gives the group calculations in our
coordinates and derives the primitive pairs, including the restrictions
on signs and the parameter \(m\).

For \(p\ge7\), the substitution \(t=-x/y\) leads to the two curves
in Ivorra's Problem~17 \cite{Leiden17}. Ivorra determined the rational
points of both curves at \(p=7,11,13,17\)
\cite[Ch.~IV, Th.~2]{IvorraThesis}. At \(p=19\) he reported the
untwisted result \cite[p.~9, Remark~2]{Ivorra}.
Section~\ref{sec:nineteen} treats both curves uniformly for all five
indices. Two real conjugate factors give a point on an elliptic
curve. Descent at the primes above \(2\) restricts its abscissa.

\subsection*{Odd prime exponents.}
For \(p>3\), setting \(n=p\) in \eqref{eq:main} gives the norm
equation in the strong Fermat conjecture of Gras and Qu\^eme
\cite[Conj.~2.4]{GQ}. Roguski \cite[Th.~1.1]{Roguski} treats this
case under a spectral hypothesis for \(p\ge11\) and gives separate
proofs for \(p=5,7\) that do not require that hypothesis.

Here the exponent \(n=q\) may be any odd prime, independently of \(p\).
For \(p\ge11\) we apply the cyclic comparison of \cite{OpenAI-Cyclic}
to bound both \(p\) and the size of a nontrivial solution.
For example, when \(q\ge5\), Section~\ref{sec:rational} gives
\(p<59\) and \(\max\{|x|,|y|\}<210\). At \(p=5,7\) we treat
cubes by descent in the corresponding cyclotomic fields.
For \(q\ge5\) we use the height bounds of
Sections~\ref{sec:small-field-height} and~\ref{sec:p5-odd-height}
to reduce the problem to finite computations.

\subsection*{Elementary reductions.}
By the symmetries, for a nontrivial pair we may write \(x=X>|y|>0\)
and \(S=x+y>0\). If \(|x|=|y|\), the domain and the coprimality
condition force \(x=y=\pm1\), which gives the trivial solutions
above. If \(p\nmid S\), Fermat's little theorem gives
\(F_p\equiv1\bmod p\). If \(p\mid S\), then \(p\nmid xy\), and
lifting the exponent gives \(v_p(F_p)=1\). In particular
\begin{equation}\label{eq:eps}
 \epsilon=\mathbf 1_{p\mid S},\qquad p\nmid z.
\end{equation}
Any prime \(\ell\mid z\) divides neither \(xy\) nor \(S\). Indeed,
the first claim follows by reduction of the homogeneous form,
and if a prime other than \(p\) divides \(S\) then \(F_p\) reduces
to \(p x^{p-1}\) at that prime. The class of \(-x/y\) therefore
has order \(p\) modulo \(\ell\). Also \(F_p\) is odd by primitivity.
Consequently
\begin{equation}\label{eq:z-mod}
 |z|\equiv1\pmod{2p},\qquad
 |z|>1\ \Longrightarrow\ |z|\ge 2p+1.
\end{equation}
If \(y>0\), then \(F_p\geq X^{p-1}/2\); if \(y<0\), the
geometric sum gives \(F_p\geq X^{p-1}\).
In either case \(F_p<p X^{p-1}\) when \(|y|<X\).
For \(p\geq5\) and \(X\geq2\) these lower bounds exclude \(|z|=1\)
in \eqref{eq:main}, since \(2^{p-2}>p\).

For each divisor \(q>1\) of \(n\), replacing \(z\) by
\(z^{n/q}\) reduces the equation to exponent \(q\). For even \(n\), put
\(h=(p-1)/2\), \(t=-x/y\) and \(W=z^{n/2}/y^h\). Then
\[
 \Phi_p(t)=p^\epsilon W^2,\qquad
 Z^2=p^\epsilon\Phi_p(t),\qquad Z=p^\epsilon W.
\]
Here \(t=0,1\) are excluded by the domain and \(t=-1\) gives the
diagonal. For \(p\ge7\) this reduction settles every even exponent
once the square case is known. At \(p=5\) a nontrivial even power must
first give an untwisted square. We distinguish \(n=2\), \(4\mid n\),
and the remaining exponents, each of which has an odd prime divisor.
In the last case take a prime factor of \(n\) if \(n\) is odd
and of \(n/2\) otherwise.

Throughout, names in typewriter font identify declarations in the
companion Lean project. We suppress the prefix \texttt{CyclotomicForms.}
The reductions above use \LeanRef{IsSolution.normalization},
\LeanRef{IsSolution.epsilon_eq_one_iff},
\LeanRef{IsSolution.natAbs_modEq_one}, \LeanRef{IsSolution.size_bounds},
\LeanRef{IsSolution.reduceExponent} and \LeanRef{exponent_cases}.

\begin{lemma}\label{lem:cyclotomic-splitting}
Let \(p\) be an odd prime, \(\xi=\zeta_p\), and \(\gamma=(x+y\xi)/(1-\xi)^\epsilon\).
If \eqref{eq:main} holds, the conjugate ideals of \((\gamma)\)
are pairwise coprime, and each is an \(n\)-th power of an ideal.
In particular, if the cyclotomic class group has order prime to \(n\),
then \(\gamma\) is a unit times an \(n\)-th power.
\end{lemma}
\begin{proof}
Each normalized factor is integral. Indeed, when \(\epsilon=1\)
we have \(p\mid S\), so \(1-\xi^i\) divides
\(x+y\xi^i=S-y(1-\xi^i)\). Since
\(\prod_{i=1}^{p-1}(1-\xi^i)=p\), the normalized factors have
product \(F_p/p^\epsilon=z^n\). A prime dividing two of them
would divide \(y(\xi^i-\xi^j)\) for distinct \(i,j\).
It cannot divide \(y\) by primitivity, and \(\xi^i-\xi^j\)
divides \(p\). This contradicts \(p\nmid z\).
Coprimality now implies the asserted ideal powers and, under the
class group hypothesis, principality of their roots.
These two steps are \LeanRef{IsSolution.cyclotomic_splitting}
and \LeanRef{IsSolution.cyclotomic_factor}.
\end{proof}

\subsection*{Organization of the proof.}
The following table lists the exponents that suffice after the
reductions above. In rows referring to odd exponents \(q\) denotes
an odd prime. The indicated sections also give the bounds
used to certify the finite tests.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Index & Exponent & Sections\\
\midrule
\(3\) & all \(n>1\) & \ref{sec:quintic-even}\\
\(5\) & \(2,4\) & \ref{sec:small-field-height}, \ref{sec:quintic-even}\\
\(7,11,13,17,19\) & \(2\) & \ref{sec:nineteen}\\
\(p\ge23\) & \(2\) & \ref{sec:rational}\\
\(5,7\) & \(3\) & \ref{sec:cubic}\\
\(5\) & \(q\ge5\) & \ref{sec:p5-odd-height}--\ref{sec:seventh}\\
\(7\) & \(q\ge5\) & \ref{sec:rational}, \ref{sec:small-field-height}, \ref{sec:small-sieves}\\
\(p\ge11\) & \(q\ge3\) & \ref{sec:rational}, \ref{sec:small-sieves}\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{sec:complete} assembles the classification.
Section~\ref{sec:formal} relates the proof to its Lean formalization
and describes how to reproduce the finite computations.

\section{The cyclic comparison}\label{sec:cyclic}
We use the cyclic comparison derived from the single-band spectral
estimate in the Lean files accompanying \cite{OpenAI-Cyclic}.
Let \(s\) denote the square or the hexagon, and put
\[
 (n_s,e_s,\delta_s)=
 \begin{cases}
 (2,0,\log 2)&\text{for the square},\\
 (3,1,\log\sqrt3)&\text{for the hexagon}.
 \end{cases}
\]
Choose a root \(w\) of \(w^2+e_sw+1=0\). Let
\(R\subset\overline{\Q}\setminus\{0,1,-1\}\) be a finite set of ratios.
For every \(r\in R\) and every \(\sigma\in\mathrm{Gal}(\overline{\Q}/\Q)\)
we require \(\sigma r\in R\) if \(\sigma w=w\) and
\((\sigma r)^{-1}\in R\) otherwise. In our applications \(R\) is
stable under both Galois conjugation and inversion.

Fix \(T>1\) and a nonempty finite family
\((a_i,b_i)_{i\in I}\) of pairs of nonzero algebraic numbers
with \(a_i/b_i\in R\). For each prime \(\ell\) and embedding of
\(\overline{\Q}\) into \(\overline{\Q_\ell}\), normalize \(v\) by
\(v(\ell)=1\) and put
\[
 k_{i,v}=\frac{2}{n_s}\min\{v(a_i),v(b_i)\}.
\]
\paragraph{Local estimates.}
We describe the admissible gains at a ratio \(r\) as in \cite{OpenAI-Cyclic}.
A first-order bound \(v(Dx)\ge h\) is understood to hold for every map
\(D:\overline{\Q_\ell}\to\mathbb C_\ell\) satisfying
\[
 \begin{aligned}
 v(D(x+y)-Dx-Dy)&\ge\min\{v(x),v(y)\},\\
 v(D(xy)-xDy-yDx)&\ge v(x)+v(y)
 \end{aligned}
\]
for all \(x,y\), with \(v(0)=+\infty\). We call such a map an
approximate derivation. Write \(\omega=\mathbf1_{\ell=n_s}\).
The determinant valuation \(v_d\), the short and long flag-row
valuations \(v_f\), and the corresponding multipliers \(\rho\) are
\[
 \begin{array}{c|c|cc|cc}
 s&v_d&v_f\ (\text{short})&v_f\ (\text{long})
 &\rho\ (\text{short})&\rho\ (\text{long})\\\hline
 \text{square}&\omega&\omega&\omega/2&1&2^{-1/4}\\
 \text{hexagon}&\omega/2&\omega/2&0&(3/4)^{1/8}&12^{-1/8}
 \end{array}
\]
For the inactive estimate, suppose \(v(r)=m\) and
\(v(Dr)\ge m-L\) with \(L\ge0\). The admissible gain is
\[
 \min\{-v_d,\ v_d-\omega-L+|m|/n_s\}.
\]
For the short flag put \(\eta=1\), and for the long flag put
\(\eta=-1\). Suppose
\[
 v(r-\eta)\ge M,\qquad v(D(r-\eta))\ge M-1,\qquad
 M-\omega>v_d .
\]
Set \(\Delta=M-\omega+v_d-2v_f\). For \(0\le d\le c\),
\(c\le\Delta\) and \(d\le\Delta-1\), the admissible gain is
\[
 2v_f+\frac{2}{T-1}\left(\rho\sqrt{T\,d(2c-d)}-c\right).
\]
Without choosing \(c,d\), one may use \(2v_f+\min\{0,\Delta-1\}\).
Any smaller gain is also admissible.

\paragraph{Global inequality.}
Let \(A_*\) satisfy
\(\log(|a_i|^{2/n_s}+|b_i|^{2/n_s})\le A_*\) for every \(i\)
and every complex embedding. Let \((c_\ell)\) and \((g_\ell)\)
be finitely supported families of real numbers with
\(9+\sum_\ell c_\ell\log\ell\le A_*\).
Suppose that for each \(\ell\) and each embedding as above there
are admissible gains \(d_{i,v}\) at \(a_i/b_i\) such that
\[
 k_{i,v}\le c_\ell\quad(i\in I),\qquad
 g_\ell\le\frac{1}{\#I}\sum_{i\in I}(d_{i,v}+k_{i,v}).
\]
Then the cyclic comparison of \cite{OpenAI-Cyclic} gives
\begin{equation}\label{eq:cyclic-global}
 \begin{aligned}
 \sum_\ell g_\ell\log\ell
 &\le A_*+\delta_s+\max\left(0,\log(n_s\#R/2)+B(T)\right),\\
 B(T)&=2\log T+
 2\left(\frac{T}{T-1}\log T-\log(T-1)\right)-4.83 .
 \end{aligned}
\end{equation}

\paragraph{Application of the comparison theorem.}
We use \eqref{eq:cyclic-global} as a cited result. More precisely,
the three local alternatives above are the inactive, active and
light cases of \LeanRef{OAI.NumberTheory.Beal.Cyclic.Shape.Local}.
The global theorem follows by applying
\LeanRef{OAI.NumberTheory.Beal.Cyclic.global_of_spectral}
to the single-band estimate
\LeanRef{OAI.NumberTheory.Beal.Spectral.inequality}
and the implication from these local estimates
\LeanRef{OAI.NumberTheory.Beal.Cyclic.localBridge}.
This is the proof of \LeanRef{Section2.global_comparison}.

For clarity, if \(\#R\le N\), assemble the data into
\LeanRef{Section2.Envelope}. At a prime \(\ell\) the finite-place
obligation is exactly \(\#I\, g_\ell\le
\sum_i(d_{i,v}+k_{i,v})\) together with the individual local
and content bounds (\LeanRef{Section2.AtFinite}).
Since \(I\) is nonempty, \(1\le\#R\le N\).
\LeanRef{Section2.Envelope.bound} gives the inequality with the
actual cardinality \(\#R\). For a gain with finite support the left
side is an ordinary finite sum (\LeanRef{Section2.prime_sum}).
By monotonicity of the logarithm we may replace \(\#R\) by \(N\).
In the hexagonal case this gives the frame term
\(\max(0,\log(3N/2)+B(T))\) as in \LeanRef{Section2.hex_sum}.

\section{Rational covers and bounds for large indices}\label{sec:rational}

Assume \(x=X>|y|>0\) and write \(H=\log X\) and \(S=X+y\).
We apply the hexagonal comparison of Section~\ref{sec:cyclic}
to two covers. In the first we average over two signs. In the
second a single ratio gives a gain at every prime dividing \(X\).
Throughout, decimal bounds are rational numbers.

\subsection{The signed cover for exponents at least three}
Let \(p\ge7\) and let \(q\ge3\) be any integer exponent in
\eqref{eq:main}. We have
\[
 q\log|z|+\epsilon\log p=\log F_p(X,y)\ge(p-1)H-\log2.
\]
Put \(a^2=-X^p,\ b^2=y^p\). Take
\((a,b),(-a,b)\) with \(r=a/b\) and
\(R=\{r,-r,r^{-1},-r^{-1}\}\). This set is stable under
conjugation and inversion and avoids \(0,\pm1\), since
\(Xy(X^p+y^p)\ne0\). The content is zero by primitivity.
Take \(T=4\) and \(A_*=\max\{9,pH/3+\log2\}\), since
\(|a|^{2/3}+|b|^{2/3}\le2X^{p/3}\).

At a finite place above \(\ell\), put \(\nu=v_\ell(2)\).
The approximate derivations of Section~\ref{sec:cyclic} satisfy
\(v(Du)\ge0\) for integers \(u\), by the product rule at \(1\)
and addition. Factoring out powers of \(\ell\) and applying the
product and quotient rules gives
\(v(Du)\ge v(u)-1\) for nonzero rational \(u\), with
\(v(Du)\ge0\) for rational units at \(\ell\).
When \(\ell\nmid Xy\), the square \(r^2\) is a rational unit, so
\(v(Dr)\ge-\nu\).

Suppose first that \(\ell\mid z\) or that \(\ell=p\mid S\).
Then \(\ell\ne2,3\) and \(\ell\nmid Xy\) by \eqref{eq:eps}
and the order argument preceding \eqref{eq:z-mod}. Put
\[
 m=v_\ell(X^p+y^p)=v_\ell(S)+\epsilon\mathbf1_{\ell=p}
                           +qv_\ell(z).
\]
Exactly one sign \(\eta\in\{\pm1\}\) gives \(v(r-\eta)=m\).
The factor \(r+\eta\) is a unit with \(v(D(r+\eta))\ge0\), so
\[
 r-\eta=-\frac{X^p+y^p}{y^p(r+\eta)}
 \quad\Longrightarrow\quad v(D(r-\eta))\ge m-1.
\]
Thus one sign of the ratio gives a short flag and the other a
long flag. For \(2\le Q\le m\) take \(c=m,\ d=m(1-1/Q)\),
so \(d\le m-1\). The average score is \(mG(Q)\), where
\[
 G(Q)=\frac{2\bigl((3/4)^{1/8}+12^{-1/8}\bigr)
                       \sqrt{1-Q^{-2}}-2}{3}.
\]
At \(\ell\mid z\) we have \(m=qv_\ell(z)\) and take \(Q=q\).
The lower bounds \(0.9646786\) and \(0.7329972\)
for the respective eighth roots give \(G(q)>g\) with
\[
 g=\begin{cases}
 0.400 & q=3,\\
 0.429 & q=4,\\
 0.442 & q\ge5 .
 \end{cases}
\]
At \(p\mid S\) we have \(m\ge2\), and \(mG(2)>2\cdot0.313>g\).

At the other places with \(\ell\nmid Xy\) the inactive estimate
applies with \(L=\nu\). If \(\ell\mid Xy\), then
\(|v(r)|=pv_\ell(Xy)/2\) by primitivity. The derivative bound for
\(r^2\) permits \(L=1+\nu\), and \(|v(r)|/3\ge7/6\)
absorbs the extra unit of loss. In both cases the inactive gain
is at least \(-\mathbf1_{\ell=2}-\tfrac12\mathbf1_{\ell=3}\).
We may therefore use
\[
 g_\ell=gqv_\ell(z)+g\epsilon\mathbf1_{\ell=p}
                    -\mathbf1_{\ell=2}-\tfrac12\mathbf1_{\ell=3}.
\]
The finite-place argument is \LeanRef{Section3.odd_local}.
Summing in \eqref{eq:cyclic-global} with \(\#R\le4\) adds a
total cost of at most \(\log6+\max\{0,\log6+B(4)\}<3.026\).
This proves
\begin{equation}\label{eq:rational-odd}
 g[(p-1)H-\log2]\le\max\{9,pH/3+\log2\}+3.026 .
\end{equation}
The comparison and the passage to this form are
\LeanRef{Section3.odd_comparison_local} and
\LeanRef{Section3.OddComparison.bound}.
Section~\ref{sec:small-field-height} uses the case \(p=7\).

\subsection{The ranges for primes at least eleven}
Among the two blocks below use the largest column heading at most
\(p\). The entry \(C_q(p)\) is a strict upper bound on \(X\).
The row marked \(q\ge5\) is independent of \(q\).
\begingroup
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrr}
p&11&13&17&19&23&29&31&37\\
\midrule
q=3   &162000&5300&234&101&35&14&12&7\\
q=4   &630&139&29&19&10&6&5&4\\
q\ge5 &210&64&18&12&8&5&4&4
\end{array}
\qquad
\begin{array}{c|rrrrrrrr}
p&41&43&47&53&59&61&67&97\\
\midrule
q=3   &6&6&5&4&4&3&3&2\\
q=4   &4&3&3&3&3&3&2&2\\
q\ge5 &3&3&3&3&2&2&2&2
\end{array}
\]
\endgroup
Indeed, for a column headed \(P\) and an entry \(C\), check
\[
 \begin{aligned}
 g(P-1)\log C&>12.026+g\log2,\\
 \bigl(g(P-1)-P/3\bigr)\log C&>3.026+(1+g)\log2 .
 \end{aligned}
\]
Both coefficients increase with \(P\), and these inequalities
contradict the two branches of \eqref{eq:rational-odd} if
\(p\ge P\) and \(X\ge C\). For a rational check use
\(\log C\ge\log u+1-u/C\) with \(u=2^a3^b5^c\), choosing one
sufficient triple with \(0\le a,b,c\le7\) per entry. For example,
the certificates take \(u=156250\) at \(C=162000\) and \(u=5625\)
at \(C=5300\). Lower bounds on
\(\log2,\log3,\log5\) are \(0.6931471803,1.0986122885,1.6094379123\),
respectively. Also \(\log2<0.6931471808\) and
\(\log3<1.0986122888\). These bounds follow,
for example, by summing the first \(40\) terms of
\(2\sum_{j\ge0}t^{2j+1}/(2j+1)\), \(t=(u-1)/(u+1)\), for
\(u=2,3,5\), with tail at most \(2t^{81}/(81(1-t^2))\).
Since \(X\ge2\), the three rows force \(p<97,67,59\),
respectively. See \LeanRef{Section3.odd_bounds}.

\paragraph{Two finite tests.}
For the smaller ranges we certify gaps between consecutive powers.
For each \(2\le X<C_q(p)\), run through \(1-X\le y\le X-1\)
and skip pairs with \(\gcd(X,y)\ne1\). Set
\[
 M=(X+y)p^{\mathbf1_{p\mid X+y}},\qquad V=X^p+y^p.
\]
Equation~\eqref{eq:eps} gives \(V=M|z|^q\) for any solution.
For each retained pair the certificate supplies a nonnegative
integer \(r\) satisfying
\[
 Mr^q<V<M(r+1)^q.
\]
To reproduce it, find the largest \(r\) with \(Mr^q\le V\) by
integer bisection and check strictness on the left. The verifier
checks both inequalities. The larger lists store \(r\) in
bits \(48j,\ldots,48j+47\) of the row for \(X\), where
\(j=y+X-1\). The two checks are justified by
\LeanRef{Section3.no_rectangle} and \LeanRef{Section3.Packed.no_run}.

For wider ranges we may simultaneously negate both coordinates
to write \(x=\pm X,\ 1\le y<X\). For each \(c=p^\epsilon\)
we use
\begin{equation}\label{eq:power-mask}
 (x^p+y^p)\bigl((x+y)c\bigr)^{q-1}=\bigl((x+y)c z\bigr)^q .
\end{equation}
At a prime \(\ell\), form the set
\(P_\ell=\{w^q\bmod\ell:0\le w<\ell\}\). For \(0\le a<\ell\)
mark position \(b\) of an \(\ell\)-bit row whenever
\[
 0\le b<\ell,\qquad
 (a^p+b^p)\bigl((a+b)c\bigr)^{q-1}\bmod\ell\in P_\ell .
\]
For each sign of \(x\), repeat the row at \(a=x\bmod\ell\)
periodically and intersect over all the chosen primes on
\(1\le y<X\). Each solution retains its bit at \(y\), even
when \(\ell\mid x+y\), since \(0\in P_\ell\).
The formal checks require that every power residue and every
corresponding position be marked. Extra marks could only enlarge
the intersections.

\begin{proposition}\label{prop:large-odd}
For \(p\ge11\) and every integer \(n\ge3\), all solutions
of \eqref{eq:main} are trivial.
\end{proposition}
\begin{proof}
For \(q\ge5\), \eqref{eq:z-mod} gives
\[
 (2p+1)^q\le F_p(X,y)<pC_q(p)^{p-1}.
\]
For primes \(17\le p<59\) the right side is less than
\((2p+1)^{14}\), and for \(p=11,13\) it is less than
\((2p+1)^{18}\), by integer comparison in the last row.
For \(p\ge17\) the gap test succeeds for all integers
\(3\le q\le13\) and all primes \(p\) with \(C_q(p)>2\).
This proves \LeanRef{Section3.trivial_ge17}.

At \(p=11,13\) the gap test succeeds for
\(q=4,5,7,11,13,17\), and at \(p=11\) also for \(q=6,9\).
For \((p,q)=(13,3)\) the residue test gives empty intersections
for both signs throughout \(X<5300\). Use all primes
\(\ell\equiv1\bmod3\) from \(19\) through \(199\) for \(c=1\)
and from \(19\) through \(151\) for \(c=13\).
These computations give \LeanRef{Section3.trivial_prime_ge5}
and \LeanRef{Section3.trivial_cubic_13}.

At \(p=13\) reduce \(n\) to \(4\) or an odd prime divisor.
At \(p=11\) and \(n\ge4\), if neither \(4\) nor a prime
\(\ge5\) divides \(n\), then \(6\mid n\) or \(9\mid n\).
This accounts for the two extra tests at \(11\).
The cube at \(11\) uses only the bound \(X<162000\) and the
residue test, carried out in Section~\ref{sec:small-sieves}.
The combined result is \LeanRef{Section3.trivial_ge11_three}.
\end{proof}

\subsection{The square cover}
Let \(p\ge23\) and \(n=2\). Put \(Y=X^p+y^p>0\) and choose
\(s^2=Y,\ t^2=X^p\). Use \(a=s+t,\ b=s-t\) and \(r=a/b\).
Since \(ab=y^p\) and \(st\ne0\), \(r\) avoids \(0,\pm1\).
The set \(\{r,r^{-1}\}\) is stable under conjugation and inversion.
At \(\ell\nmid y\) both \(a,b\) are units. At \(\ell\mid y\),
\(s,t\) are units and \(a-b=2t\), so
\(\min(v(a),v(b))\le\nu=v_\ell(2)\). The content is nonnegative
and bounded by \(c_\ell=2\nu/3\).

Every embedding sends \(s,t\) to real numbers. With \(u=|s/t|\)
we have \(u^2<2\). For \(u\le1\), the inequality
\(w^{2/3}\le(2w+1)/3\) for \(w\ge0\) gives
\((1+u)^{2/3}+|1-u|^{2/3}\le2\).
For \(1\le u\le\sqrt2<23/16\), cubing shows that the two
summands are at most \(15/8\) and \(5/8\). Their sum is at most
\(5/2<2^{4/3}\). We can thus use
\[
 A_\infty=\frac p3H+\frac43\log2,\qquad
 A_*=\max\left\{A_\infty,9+\frac23\log2\right\}.
\]

\paragraph{The local gains.}
If a nonzero integer \(w\) has order \(j\), the power rule gives
\(v(D\sqrt w)\ge j/2-1-\nu\), improved to \(-\nu\) when \(j=0\).
At \(\ell\mid X\) put \(m=pv_\ell(X)\) and \(M=m/2\).
Then \(v(t)=M\), and \(s,b\) are units. We get
\(v(Dt)\ge M-1-\nu\) and \(v(Db)\ge-\nu\).
The factor \(2\) in \(r-1=2t/b\) absorbs the loss \(\nu\), so
\(v(r-1)\ge M\) and \(v(D(r-1))\ge M-1\).

At \(\ell\ne3\) use the short flag with \(c=M\) and
\(d=c(1-2/p)\le M-1\). Its gain is \(m\beta(T,p)\), where
\[
 \beta(T,p)=
 \frac{\sqrt T(3/4)^{1/8}\sqrt{1-4/p^2}-1}{T-1}.
\]
At \(\ell=3\) we have \(\omega=1,\ v_d=v_f=1/2\),
\(M-1>v_d\) and \(\Delta=M-3/2\). Take
\(c=M-2,\ d=c(1-2/p)\). Then \(0\le d\le c\le\Delta\)
and \(d\le\Delta-1\), since
\(c-d=(m-4)/p\ge1-4/p>1/2\). Now the gain is
\(1+(m-4)\beta(T,p)\), including \(2v_f=1\).
For each rate \(\beta_0\le\beta(T,p)\) used below,
\(4\beta_0-1\le1/2\), so this gives at least
\(m\beta_0-1/2\).

At \(\ell\nmid Xy\) put \(j=v_\ell(Y)\) and
\(L=\tfrac12\mathbf1_{j=1}\). The root bounds give
\(v(Ds),v(Db)\ge-L-\nu\). Using
\(r=2s/b-1\) we find \(v(Dr)\ge-L\). As \(v(r)=0\), the
inactive gain is \(-L-\tfrac12\mathbf1_{\ell=3}\).
At \(\ell\mid y\), put \(k=pv_\ell(y)\) and let \(w\) denote
the member of \(\{a,b\}\) of smaller order. Since \(k>2\nu\)
and \(v(a-b)=\nu\), the two orders are \(\nu,k-\nu\).
We have \(v(Dw)\ge-\nu\), so \(v(D(w^2))\ge\nu\ge2\nu-1\).
Writing \(r\) or \(r^{-1}\) as \(w^2/y^p\) permits \(L=1\)
in the inactive estimate, and \(|v(r)|/3=(k-2\nu)/3\ge1\)
absorbs this loss.

Consequently \LeanRef{Section3.square_local} permits
\[
 g_\ell=\beta_0p v_\ell(X)-\tfrac12\mathbf1_{\ell=3}
                    -\tfrac12\mathbf1_{v_\ell(Y)=1}.
\]
If \(v_\ell(Y)=1\), then \(\ell\mid S\) by
\(Y=Sp^\epsilon z^2\) and \eqref{eq:eps}. Hence the last loss
costs at most \(\tfrac12\log S\), even when it occurs at \(3\)
in addition to the first loss. Applying \eqref{eq:cyclic-global}
as in \LeanRef{Section3.square_comparison_local} gives
\[
 \beta_0 pH-\tfrac12\log3-\tfrac12\log S
 \le A_*+\log\sqrt3+\max\{0,\log3+B(T)\}.
\]
Using \(S\le2X\), we obtain at least one of
\[
 \begin{aligned}
 \frac p3H &\le 9-\frac23\log2,\\
 \left((\beta_0-1/3)p-\tfrac12\right)H
 &\le C(T):=\tfrac{11}6\log2+\log3+\max\{0,\log3+B(T)\}.
 \end{aligned}
\]
Here \(C(7/4)<2.95\) and \(C(2)<2.8\). For the first bound
use \(\log(7/4)\le\log(9/5)+35/36-1\).
The following choices give the indicated conclusions in both branches.
\[
\begin{array}{cccc}
\toprule
p&T&\beta_0&\text{conclusion}\\
\midrule
23&7/4&0.3617&H<19.36,\quad X<2^{28}\\
29&7/4&0.3641&X<1900\\
31&2&0.3614&X<1932\\
37&2&0.3614&X<182\\
41\le p<157&2&0.3626&X<55\\
p\ge157&2&0.3626&X<2\\
\bottomrule
\end{array}
\]
For the rates check
\((1+(T-1)\beta_0)^8<\tfrac34T^4(1-4/p^2)^4\)
at the smallest index of each row. For the heights use the
logarithm bounds above. These estimates are
\LeanRef{Section3.square_rate_lt},
\LeanRef{Section3.square_23_small} and \LeanRef{Section3.square_bounds}.

\subsection{Exclusion of squares}
\begin{proposition}\label{prop:rational-squares}
For every prime \(p\ge23\), both equations
\(F_p(x,y)=p^\epsilon z^2\), \(\epsilon\in\{0,1\}\), have only
trivial solutions in the domain of Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
We first dispose of \(p\ge29\). For \(p=29,31\) apply
\eqref{eq:power-mask} with \(q=2\) over the common range
\(2\le X<1932\). Use all primes in the closed interval in
each row, omitting the indicated primes.
\[
\begin{array}{cccl}
\toprule
p&c&\text{interval}&\text{omissions}\\
\midrule
29&1 &[11,149]&29,113,127,137,139\\
29&29&[11,101]&29,97\\
31&1 &[13,113]&31,109\\
31&31&[13,101]&31\\
\bottomrule
\end{array}
\]
For both signs the intersections are empty, giving
\LeanRef{Section3.trivial_square_29_31}. For \(p=37\) take
\(2\le X<182\), and for every prime \(41\le p<157\) take
\(2\le X<55\). For each \(1\le b<X\) compute both quotients
\[
 N_\pm=\frac{X^p\pm b^p}{X\pm b}.
\]
Test each quotient and also its quotient by \(p\) when divisible
by \(p\). Reject nonsquares modulo any of
\(960,1001,323,667,1147,1763,2491,3599\), and for each surviving
integer \(N\) check \(\lfloor\sqrt N\rfloor^2\ne N\).
Every candidate is excluded, with no coprimality restriction in
this test. The two checks are \LeanRef{Section3.square_not_37}
and \LeanRef{Section3.square_not_large}. Together with \(X\ge2\)
they prove \LeanRef{Section3.trivial_square_ge29}.

\paragraph{The real subfield at \(23\).}
Let \(\xi=\zeta_{23}\), \(K=\Q(\xi)\) and
\(L=\Q(\xi+\xi^{-1})\). For the class number of \(K\) see
Masley \cite{Masley}. Our descent uses two facts about \(L\),
which we prove directly.

First, the class number of \(L\) is odd. The field is totally
real and Galois of degree \(11\). The discriminant formula in the
tower gives \(|D_L|^2\mid23^{21}\), so \(|D_L|\le23^{10}\).
Every class has an integral ideal representative of norm at most
\[
 \frac{11!}{11^{11}}\sqrt{|D_L|}
 \le\frac{11!}{11^{11}}23^5<901
\]
by Minkowski's theorem. The norm \(m\) of a prime ideal of \(L\)
is divisible by \(23\) or congruent to \(\pm1\bmod23\).
Indeed, away from \(23\), a prime above it in \(K\) has residue
degree \(1\) or \(2\) over it, and the reduction of \(\xi\)
has order \(23\). As \(22,24\) are not prime powers, either
\(m=23\) or \(m\ge45\).

There are at most \(81\) possible rational primes below prime
ideals of norm at most \(900\). Besides \(23\), each is the
least prime divisor of some \(23i\pm1\) with \(0\le i<40\)
and \(23i\pm1>1\). At most \(11\) primes of \(L\) lie above any
one of them. A composite ideal of norm at most \(900\) must be
a product of two primes of norm \(23\), since \(23\cdot45>900\)
and \(23^3>900\). Counting also the unit ideal gives
\[
 h_L\le1+81\cdot11+11^2<1024 .
\]
This is \LeanRef{Section3.RealSize23.class_bound}.

The product of the Galois conjugates of an ideal is the extension
of its norm, hence principal. A fixed class \(A\) in
\(\mathrm{Cl}(L)[2]\) therefore has \(A^{11}=A^2=1\), so
\(A=1\). Every other orbit has length \(11\). If \(h_L\) were
even, the two-torsion subgroup would have order \(2^d>1\) with
\(2^d\equiv1\bmod11\). Since \(2\) has order \(10\bmod11\),
we would have \(h_L\ge2^{10}\), a contradiction.
This proves \LeanRef{Section3.real_classNumber_odd23}.

Second, every totally positive unit of \(L\) is a square.
Use \(v_k=\xi^k+\xi^{-k}\) for \(1\le k\le11\).
These are units because \(1+\xi^{2k}=(1-\xi^{4k})/(1-\xi^{2k})\)
is a unit. At the embedding indexed by \(1\le j\le11\) sending
\(\xi\) to \(\exp(2\pi i j/23)\), the sign of \(v_k\) is negative
exactly when \(6\le jk\bmod23\le17\).
The product \(-v_2v_7v_9v_{10}v_{11}\) is negative only at \(j=1\),
as is checked by these eleven residues. To obtain a unit negative
only at \(j=i\), multiply each of the five indices by \(i^{-1}\)
modulo \(23\) and reduce up to sign to \(\{1,\ldots,11\}\).
Products give all \(2^{11}\) signatures. By Dirichlet's unit
theorem the group of units modulo squares has order \(2^{11}\),
so the signature map on it is injective. This is
\LeanRef{Section3.square_of_positive23}.

\paragraph{The norm and the local tests.}
By Lemma~\ref{lem:cyclotomic-splitting},
\(\gamma=(X+y\xi)/(1-\xi)^\epsilon\) has ideal \(I^2\) in \(K\).
Taking the relative ideal norm shows that \(N_{K/L}(I)^2\)
is principal. Since \(h_L\) is odd, \(N_{K/L}(I)=(b)\), whence
\(\gamma\bar\gamma=u b^2\) with \(u\in\OO_L^\times\).
At every real embedding \(\gamma\bar\gamma\) is strictly positive,
so \(u\) is totally positive. Thus \(\gamma\bar\gamma\)
is a square in \(\OO_L\), as shown in the proof of
\LeanRef{Section3.RealNorm23.square_norm} before extension to \(\OO_K\).

For each pair \((\ell,g)\) below, \(\ell\) is prime and \(g\)
has order \(23\) modulo \(\ell\).
\[
\begin{array}{c|rrrrrr}
\ell&47&139&277&461&599&691\\
g&2&6&16&14&18&20\\
\midrule
\ell&829&1289&1427&1657&1979&2393\\
g&11&23&90&16&524&55
\end{array}
\]
For \(1\le i\le11\) put \(t_i=g^i+g^{23-i}\) in \(\F_\ell\).
Evaluating at \(\xi=g^i\) and multiplying the square norm by
\((2-t_i)^{2\epsilon}\) shows that
\[
 (X^2+t_i Xy+y^2)(2-t_i)^\epsilon
\]
is a square, possibly zero. If \(y\not\equiv0\bmod\ell\), divide
by \(y^2\). For each \(\epsilon=0,1\) run through
\(s=0,\ldots,\ell-1\) and retain \(s\) when all eleven residues
\((s^2+t_i s+1)(2-t_i)^\epsilon\) belong to
\(\{a^2\bmod\ell:0\le a<\ell\}\).
Every retained \(s\) belongs to \(\{0,1,-1\}\) modulo \(\ell\).
This proves \(\ell\mid Xy(X^2-y^2)\), also true when
\(\ell\mid y\). See \LeanRef{Section3.Characters23.slope_dvd}.

The product \(P\) of the twelve primes therefore divides the same
nonzero integer even if the vanishing factor varies with \(\ell\).
But \(P>2^{111}\), whereas
\[
 2|Xy(X^2-y^2)|\le X^2y^2+(X^2-y^2)^2\le X^4<2^{112}.
\]
This contradiction proves \LeanRef{Section3.trivial_square23}.
\end{proof}

\section{A uniform descent for squares at five prime indices}\label{sec:nineteen}

\begin{proposition}\label{prop:nineteen}
Let \(p\in\{7,11,13,17,19\}\) and \(d\in\{1,p\}\).
The affine rational points on
\(Z^2=d\Phi_p(t)\) are given by
\[
\begin{array}{c|l}
d & (t,Z)\\ \midrule
1 & (-1,\pm1),\ (0,\pm1)\\
p & (1,\pm p).
\end{array}
\]
\end{proposition}

Ivorra proved both assertions for \(p=7,11,13,17\)
\cite[Ch.~IV, Th.~2]{IvorraThesis} and reported the untwisted result
at \(19\) \cite[p.~9, Remark~2]{Ivorra}. At this index the
reciprocal quotients in \cite[\S2]{Ivorra} have genus four.
For background on descent and logarithms on hyperelliptic Jacobians,
see \cite[\S4]{Stoll01} and \cite[\S\S4--5]{PS}.

We give a common proof of both assertions for all five indices.
Two conjugate factors of the
homogeneous form give a point in \(2E(L)\) on an elliptic curve over
the maximal real cyclotomic field \(L\). A descent on denominators at
the primes above \(2\) then determines which abscissas can come from
the original equation. This argument requires no rank computation.
We prove the integral assertion for exponent two first and then
recover the affine points, including the two values of \(t\) excluded
from the homogeneous problem.

\subsection{Arithmetic of the five real fields}
Put \(h=(p-1)/2\), \(\zeta=\exp(2\pi i/p)\),
\(\theta_i=\zeta^i+\zeta^{-i}\), \(\theta=\theta_1\) and
\(L=\Q(\theta)\). Write \(\OO\) for its ring of integers.
With \(C_0=2\), \(C_1=T\) and \(C_{i+1}=TC_i-C_{i-1}\), we have
\(\theta_i=C_i(\theta)\). The minimal polynomial of \(\theta\) is
\[
 f(T)=1+\sum_{i=1}^h C_i(T).
\]
Indeed, its \(h\) distinct roots are the conjugates \(\theta_i\),
\(1\le i\le h\). In the full cyclotomic ring
\(\Z[\zeta]\), the relation \(\zeta^2=\theta\zeta-1\) expresses
every element in the form \(c+d\zeta\) with \(c,d\in\Z[\theta]\).
Invariance under complex conjugation forces \(d=0\). Thus
\(\OO=\Z[\theta]\), with the power basis of length \(h\)
(\LeanRef{SquareField.degree}, \LeanRef{SquareField.integers}).
The element \(\lambda=2-\theta\) is totally positive of norm \(p\).
Each \(2-\theta_i\) generates the same prime, and
\((p)=(\lambda)^h\). Also \(2+\theta_i=\theta_s^2\) for
\(2s\equiv\pm i\bmod p\). Here \(\theta_s\) is a unit since
\(1+\zeta^{2s}\) has norm \(1\) in \(\Q(\zeta)\).
The prime and its conjugates are treated in
\LeanRef{SquareField.prime_pi} and \LeanRef{SquareField.conjugate_pi}.

\begin{lemma}\label{lem:sq-arith}
For each of the five fields, \(\OO\) is a principal ideal domain.
A unit is a square if it is totally positive, or if it is congruent
to a square modulo \(4\OO\).
\end{lemma}
\begin{proof}
The discriminant formula in the quadratic tower
\(\Q(\zeta)/L/\Q\) gives \(|D_L|^2\le p^{p-2}\), and the only possible
prime divisor of \(D_L\) is \(p\). Thus \(|D_L|\le p^{h-1}\).
The table gives integers \(D,M\) with \(p^{h-1}\le D^2\) and
\(h!D/h^h<M\). By Minkowski's bound it suffices to check prime
ideals of norm below \(M\). Away from \(p\) their norms are prime
powers congruent to \(\pm1\bmod p\). Indeed, if the norm is \(N\),
a prime above it in \(\Q(\zeta)\) has residue field of size \(N^e\)
with \(e=1\) or \(2\). The reduction of \(\zeta\) has order \(p\),
so \(N^e\equiv1\bmod p\). See \LeanRef{SquareField.discr_bound}
and \LeanRef{SquareField.norm_residue}. Testing the prime powers
\(2\le N<M\) gives
\[
\begin{array}{rrrrl}
 p&h&D&M&\text{norms away from }p\\ \midrule
 7&3&7&2&\varnothing\\
 11&5&121&5&\varnothing\\
 13&6&610&10&\varnothing\\
 17&8&20257&49&16\\
 19&9&130321&123&37,\ 113
\end{array}
\]
For \(p=17\) let
\[
 s=1+2(\theta_1+\theta_2+\theta_4+\theta_8),\qquad
 q_\pm=(5\pm s)/2 .
\]
Both \(q_\pm\) belong to \(\OO\). Reducing modulo \(f\) gives
\(q_+q_-=2\), and the automorphism \(\zeta\mapsto\zeta^3\)
interchanges them (\LeanRef{SquareField.dyadic_product},
\LeanRef{SquareField.dyadic_conjugate}). Hence each has absolute
norm \(16\). Their sum is \(5\), so they are coprime and both
are totally positive. For \(p=19\)
the products of the \(h\) conjugates of
\(\theta^3-4\theta-1\) and \(\theta^2-\theta-3\) are \(37\)
and \(113\), respectively, as follows by substituting the
\(C_i(\theta)\) and reducing modulo \(f\).
A prime of one of the listed norms lies above \(2,37\) or \(113\)
as appropriate. It contains one of the corresponding factors, whose
principal ideal has the same norm. The ramified prime was already
accounted for by \(\lambda\). This proves principality
(\LeanRef{SquareField.principal_of_pi}, \LeanRef{SquareField.principal19},
\LeanRef{SquareField.pid}).

For the unit tests take
\[
 u_0=-1,\qquad
 u_k=1+\sum_{i=1}^k\theta_i
     =\zeta^{-k}\frac{1-\zeta^{2k+1}}{1-\zeta}
       \quad(1\le k<h).
\]
These are units since \(2k+1<p\). Let \(\varphi\) be induced by
\(\zeta\mapsto\zeta^2\). Since \(\varphi(\theta)=\theta^2-2\), it acts
as squaring modulo \(2\). For \(u\in\OO^\times\) define
\(\chi(u)\in\OO/2\OO\) by the congruence
\[
 u^2-\varphi(u)\equiv 2c u^2\pmod{4\OO},\qquad c\bmod2=\chi(u).
\]
The congruence determines \(c\bmod2\) uniquely. Multiplication gives
\(\chi(uv)=\chi(u)+\chi(v)\). If \(u\equiv z^2\bmod4\OO\), then
\(\varphi(u)\equiv\varphi(z)^2\equiv z^4\equiv u^2\bmod4\OO\),
so \(\chi(u)=0\). These are the integral congruences of
\LeanRef{Squares.Units.Good.mul} and
\LeanRef{Squares.Units.Good.of_mod_four}.

Let \(\mathcal S\) have rows the sign vectors of \(u_k\), with the roots of
\(f\) in increasing order and a negative value encoded by \(1\).
Let \(\mathcal C\) record the \(\chi(u_k)\) in
\(\OO/2\OO=\F_2[T]/(f)\), with columns in order of increasing
degree. The integer encoding a row \((b_i)_{0\le i<h}\) is
\(\sum_i b_i2^i\).
\[
\begin{array}{rll}
p&\mathcal S&\mathcal C\\ \midrule
7&7,1,2&1,4,7\\
11&31,3,6,13,10&1,18,20,12,26\\
13&63,3,14,25,18,21&1,46,49,34,29,56\\
17&255,7,28,49,102,109,90,85&1,176,203,126,128,54,157,233\\
19&511,7,60,113,102,201,146,181,170&1,302,332,411,336,481,115,221,440
\end{array}
\]
For \(k>0\) the sign in the embedding \(\theta\mapsto\theta_i\)
is the sign of \(\sin((2k+1)i\pi/p)/\sin(i\pi/p)\).
The bit is therefore \(\lfloor(2k+1)i/p\rfloor\bmod 2\),
with \(i=h,\ldots,1\).
The row \(c\) of \(\mathcal C\), read as a polynomial, is checked by
\[
  u_k^2-\varphi(u_k)-2c(\theta)u_k^2\equiv0\pmod{4\OO},
  \qquad \varphi(\theta)=\theta^2-2.
\]
For each matrix \(M\), one can check the rank by summing its
rows over each nonempty subset and testing that the sum is nonzero.
More explicitly, encode a subset by the integer \(m\) with those
bits set, and denote the sum by \(R_M(m)\). An inverse \(N\)
has \(j\)-th row the mask giving \(R_M(m)=2^j\), starting at \(j=0\).
The certificates in \LeanRef{UnifiedMatrices.all_full} check
\(MN=I\) and \(R_N(R_M(m))=m\) for \(0\le m<2^h\).
Thus even the sign test alone distinguishes \(2^h\) unit square
classes. By Dirichlet's unit theorem there are exactly \(2^h\)
such classes, since \(L\) is totally real. The products of our
units therefore exhaust them. Either matrix detects the trivial
class, as in \LeanRef{Squares.Units.Rows.classify},
\LeanRef{Squares.Units.Rows.positive} and
\LeanRef{Squares.Units.Rows.mod_four}.
\end{proof}

\subsection{Two factors and an elliptic curve}
Let \(m,n,z\) be integers satisfying
\[
 F_p(m,n)=p^\epsilon z^2,\qquad \epsilon\in\{0,1\},\qquad
 \gcd(m,n)=1,\qquad mn(m+n)\ne0.
\]
If \(m=n\), then \(m=n=\pm1\) and \(F_p(m,n)=1\), so
\(\epsilon=0\) and \(z=\pm1\). Suppose \(m\ne n\).
Put \(Q_i=m^2+\theta_i mn+n^2\). By
Lemma~\ref{lem:cyclotomic-splitting}, the ideal of
\((m+n\zeta)/(1-\zeta)^\epsilon\) in \(\Q(\zeta)\) is a square.
Taking the relative ideal norm to \(L\) gives a square ideal generated
by \(Q_1/(2-\theta)^\epsilon\). By Lemma~\ref{lem:sq-arith} we have
\[
 Q_1=u c^2(2-\theta)^\epsilon,\qquad
 u\in\OO^\times,\quad 0\ne c\in\OO .
\]
This is \LeanRef{SquareField.norm_square_unit}. The identity
\[
 4Q_1=(2+\theta)(m+n)^2+(2-\theta)(m-n)^2
\]
shows that \(u\) is totally positive. Thus \(u\) is a square.
Applying the automorphism \(\zeta\mapsto\zeta^j\), we obtain
nonzero squares \(Q_i/(2-\theta_i)^\epsilon\) for \(i=1,j\)
(\LeanRef{SquareDescent.Coeffs.full_extract}).

Choose \(j=2\) except at \(p=17\), where \(j=3\), and set
\[
 A=\frac1{2+\theta},\quad B=\frac1{2+\theta_j},\qquad
 a=4A-1=\frac{2-\theta}{2+\theta},\quad
 b=4B-1=\frac{2-\theta_j}{2+\theta_j}.
\]
Write \(A=\alpha^2,\ B=\beta^2\) with
\(\alpha=1/\theta_h\) and \(\beta=1/\theta_1\) for \(j=2\),
\(\beta=1/\theta_7\) for \(j=3\). For \(s=\theta_j\) write
\[
 2-s=(2-\theta)\rho^2,\qquad s-\theta=(2-\theta)\nu,
\]
where
\[
 (\rho,\nu)=
 \begin{cases}
 (\theta_h,-1-\theta)&j=2,\\
 (1+\theta,-\theta^2-2\theta)&j=3.
 \end{cases}
\]
Here \(\rho,\nu,1+2\alpha,1+2\beta,\alpha+\beta\) are units.
For a direct check substitute \(C_i(T)\) for \(\theta_i\), invert
\(C_h\) and \(C_1\) or \(C_7\) modulo \(f\), and compute the
inverses of the five displayed units by the extended Euclidean
algorithm in \(\Q[T]\). Each inverse modulo \(f\) has an integral
representative of degree below \(h\). The identities are verified in
\LeanRef{SquareDescent.coeff7}, \LeanRef{SquareDescent.coeff11},
\LeanRef{SquareDescent.coeff13}, \LeanRef{SquareDescent.coeff17}
and \LeanRef{SquareDescent.coeff19}. In particular,
\[
 a=\lambda\alpha^2,\quad b=\lambda\rho^2\beta^2,\quad
 ab=(\lambda\alpha\rho\beta)^2,\quad
 A-B=(s-\theta)\alpha^2\beta^2.
\]
Thus \(a,b,A-B\) all generate \((\lambda)\), and \(a,b\) are
totally positive (\LeanRef{SquareDescent.Coeffs.frame}).
Consider
\[
 E:\quad Y^2=G(X)=X(X+a)(X+b).
\]
We obtain three nonzero squares \(X,X+a,X+b\) by taking
\begin{equation}\label{eq:sq-choice}
 X=\begin{cases}
 ((m+n)/(m-n))^2&(\epsilon=0),\\
 ab\,((m-n)/(m+n))^2&(\epsilon=1).
 \end{cases}
\end{equation}
Indeed,
\[
 \left(\frac{m+n}{m-n}\right)^2+a
    =\frac{4Q_1}{(2+\theta)(m-n)^2},\qquad
 \left(\frac{m-n}{m+n}\right)^2+\frac1a
    =\frac{4Q_1}{(2-\theta)(m+n)^2},
\]
and likewise for \(b,Q_j\). Multiplication of the second identity
by \(ab\) gives \(X+b\) in the twisted case.

\subsection{Halving and the dyadic alternatives}
Let \(e_0=0,e_1=-a,e_2=-b\), \(T_i=(e_i,0)\). The square class
\(\delta_i\) of \(X-e_i\) takes the value \(1\) at \(O\) and that
of \(G'(e_i)\) at \(T_i\). Each \(\delta_i\) is a homomorphism.
For a nonvertical chord or tangent \(Y=\ell(X)\), evaluation of
\(G(X)-\ell(X)^2\) at \(e_i\) makes the product of the three
differences a square. If \(\ell(e_i)=0\), differentiation gives
\(G'(e_i)\) as the product of the other two differences. Vertical
lines pair opposite points, whose classes agree.

This gives the identity of \LeanRef{SevenSquareKummer.delta_add}.
The three classes multiply to \(1\), including at \(T_i\).
Write \(\delta=(\delta_0,\delta_1)\), and denote square classes by
brackets. Then
\[
 \delta(T_0)=([ab],[a]),\qquad
 \delta(T_1)=([-a],[a(a-b)]).
\]
For any affine point \((X,Y)\) in the kernel, \(X,X+a,X+b\)
are squares, with zero allowed. Indeed each nonzero entry has
trivial class. Choose \(l^2=X,\ u^2=X+a,\ w^2=X+b\) with
\(luw=-Y\). If \(D=lu+uw+wl\), a half is
\[
 (X+D,\ luw-(l+u+w)D).
\]
Its ordinate equals \(-(l+u)(u+w)(w+l)\ne0\) since the three
squares are distinct. Substitution shows that the tangent has
slope \(-(l+u+w)\) and passes through \((X,-Y)\). Thus
\(\ker\delta=2E(L)\) by \LeanRef{SevenSquareHalf.signed_half}
and \LeanRef{SevenSquareKummer.two_components_iff_double}.
In particular \eqref{eq:sq-choice} gives an affine point of
\(2E(L)\) with nonzero ordinate (\LeanRef{UnifiedInput.untwisted_int},
\LeanRef{UnifiedInput.twisted_int}). We will also use the following
consequence. If \(\delta(S)=\delta(T)\) with \(2T=O\), then
\(S+T\in2E(L)\), so \(2S\in4E(L)\)
(\LeanRef{SquareDescent.four_of_class}).

Put \(W=\alpha\beta\) and \(P=(1,-4W)\). Taking
\((l,u,w)=(1,2\alpha,2\beta)\) gives a point \(J\) satisfying
\[
 2J=P,\qquad X(J)=(1+2\alpha)(1+2\beta),\qquad
 X(J)+a=2(1+2\alpha)(\alpha+\beta).
\]
Thus \(X(J)\) is a unit and \(X(J)+a\) is twice a unit
(\LeanRef{SquareDescent.Frame.half}).

We next reduce the possible pairs of classes. For a point
\((x,y)\) with \(y\ne0\), write \(x=m_0/n_0\) in coprime terms
in \(\OO\). Clearing denominators shows that
\[
 m_0n_0(m_0+a n_0)(m_0+b n_0)
\]
is a square in \(\OO\), by integral closure. Any common divisor of
\(m_0n_0\) and the product of the last two factors divides both
\(m_0^3\) and \(n_0^3ab\), hence divides \(ab\).
After removing the gcd, the two coprime factors are each a unit
times a square. As \([x]=[m_0n_0]\), this gives a representative
of \([x]\) equal to a unit times a divisor of \(ab\).
Applying the same argument to \(x+a\), with coefficients \(-a,b-a\),
gives a divisor of \(a(a-b)\) up to a unit
(\LeanRef{SquareDescent.divisor_class}).

Since \(a,b,A-B\) generate the same prime and \(a-b=4(A-B)\),
we obtain, up to unit factors, representatives \(1\) or \(a\)
for \(\delta_0\), and \(r\) or \(ar\) for \(\delta_1\), where
\(r\mid2\). Here exponents of primes are reduced modulo two.
The displayed values at \(T_0,T_1\) and their product at
\(T_2=T_0+T_1\) give the same conclusions at the exceptional
points (\LeanRef{SquareDescent.Frame.support0},
\LeanRef{SquareDescent.Frame.support1}). Translating first by
\(T_1\) and then by \(T_0\) if needed removes the two powers of \(a\).
Thus for every \(S\) there exists \(V\) with
\begin{equation}\label{eq:sq-indicator}
 2V=2S,\qquad \delta(V)=([D],[rU]),\qquad
 D,U\in\OO^\times,\quad r\mid2 .
\end{equation}
Subtracting \(J\) replaces \(D\) by \(D X(J)\) and \(r\) by
\(2/r\), with a possibly different second unit
(\LeanRef{SquareDescent.Frame.normalize},
\LeanRef{SquareDescent.Frame.subtract}). If \(2V=O\) or
\(2(V-J)=O\), then \(2S=O\) or \(P\). Otherwise both points
are affine with nonzero ordinate, as we now assume.

For a prime \(q\mid2\) we need the following congruence. Suppose
\((x,y)\in E(L)\) with \(y\ne0\), \(x=D(m_0/n_0)^2\),
\(D\in\OO^\times\), with \(m_0,n_0\) coprime, and \([x+a]=[c]\)
where \(c\in\OO\), \(q\nmid c\). Put \(C=Dm_0^2+a n_0^2\).
Then
\[
 Cc,\qquad DC(Dm_0^2+b n_0^2)
\]
are squares in \(\OO\), by the second class and the curve equation.
If \(q\mid C\), then \(q^2\mid C\) and \(q\nmid m_0\).
As \(a\equiv-1\bmod q^2\), we have
\(Dm_0^2\equiv n_0^2\bmod q^2\). If \(q\nmid C\), the second
square is congruent to \(DC^2\bmod q^2\) since
\(a\equiv b\bmod q^2\). In both cases \(D\) is a square modulo
\(q^2\) (\LeanRef{SquareDescent.Frame.mod_four}).

We record the factorization of \(2\). For \(p=7,11,13,19\) the
reduction of \(f\) is irreducible over \(\F_2\). For \(p=17\) it
is the product of the two irreducible polynomials
\[
 H_1=T^4+T+1,\qquad H_2=T^4+T^3+T^2+T+1.
\]
For each claimed irreducible factor \(H\), repeated squaring
modulo \(H\) gives \(\gcd(H,T^{2^i}-T)=1\) for
\(1\le i<\deg H\). For the four inert indices the residue degrees
are certified by \LeanRef{SquareDescent.Dyadic.inert7},
\LeanRef{SquareDescent.Dyadic.inert11},
\LeanRef{SquareDescent.Dyadic.inert13},
and \LeanRef{SquareDescent.Dyadic.inert19}.
In the split case \LeanRef{SquareDescent.Dyadic.split17} at
\(17\), reduction of \(q_\pm\) modulo \((2,H_i(\theta))\)
identifies \(H_1,H_2\) with \(q_-,q_+\), respectively.
In particular \(2\) is squarefree in all five rings.

If \(r=1\) up to a unit, the congruence with \(c=rU\) applies
to every \(q\mid2\). By the Chinese remainder theorem \(D\)
is a square modulo \(4\OO\), hence a square by
Lemma~\ref{lem:sq-arith}. It follows that \(x=X(V)\) is totally
positive, as is \(x+a\). Its unit representative is therefore
also a square. Thus \(V\in 2E(L)\) and \(2S\in4E(L)\).
If \(r=2\) up to a unit, applying the argument to \(V-J\) gives
\(2S\in P+4E(L)\). See \LeanRef{SquareDescent.Frame.zero_class}
and \LeanRef{SquareDescent.Frame.inert_cover}.
These cases exhaust the divisors of \(2\) except at \(p=17\).

\subsection{The two dyadic places at index seventeen}
Suppose \(p=17\) and \(r\) in \eqref{eq:sq-indicator} is
associated to one of the primes \(q_\pm\). Denote it by \(q'\),
absorbing the unit in \(U\), and put \(q=2/q'\). Work at \(q\)
with valuation \(v(2)=1\) and write \(w=\bar\theta\) in the
residue field. We have
\[
 x=X(V)=D z_0^2,\qquad x+a=c z_1^2,\qquad
 c=q' U,\qquad z_0,z_1\in L^\times .
\]
Applying the congruence above to \(V\) at \(q\) and \(V-J\)
at \(q'\) gives
\[
 D\equiv\text{a square}\pmod{q^2},\qquad
 D X(J)\equiv\text{a square}\pmod{(q')^2}.
\]
At a real place \(x+a<0\) holds exactly when \(x<0\) and
\(a<b\), by the sign of \(x(x+a)(x+b)\). Since \(q'\) is totally
positive, the negative signs of \(U\) are the intersection of
those of \(D\) and \(a-b\). These are the three conditions in
\LeanRef{SquareDescent.Frame.mixed}.

For a local unit \(c_1\) we record a residue \(i\) by exhibiting
\(\ell,b_0\in\OO\) with
\[
 q\nmid\ell,\qquad
 c_1\equiv\ell^2(1+2b_0)\pmod{q^2},\qquad i=\bar b_0^2 .
\]
The residue is well defined since two choices of \(\ell\)
agree modulo \(q\), hence their squares agree modulo \(q^2\).
These residues add on multiplication and are unchanged by unit
squares. Write \(e,\kappa\) for the residues obtained this way for
\(c\) and \(a(A-B)\), respectively. Then the square classes of
the two units and the required residues are
\[
\begin{array}{ccrrll}
 \text{factor at }q&q'&D&U&e&\kappa\\ \midrule
 H_1&q_+&151&149&w^3+w^2+w+1&w^3+w^2\\
 H_2&q_-&53&247&w+1&w^3+1 .
\end{array}
\]
Here the integer \(m\) in a unit column means the product \(u(m)\)
of the \(u_k\) selected by the bits of \(m\), starting at \(u_0\)
in the low bit. The following data suffice to check the table.
Each entry encodes a polynomial in \(\theta\), now with the
coefficient of \(\theta^i\) in bit \(i\).
\[
\begin{array}{crrcc}
 &s_0&s_1&(\ell,b_0)\text{ for }c&(\ell,b_0)\text{ for }a(A-B)\\ \midrule
 H_1&10&6&(11,12)&(3,8)\\
 H_2&8&14&(11,9)&(13,14)
\end{array}
\]
For the indicated representative \(D_0=u(151)\) or \(u(53)\),
substitution gives \(D_0\equiv s_0^2\bmod q^2\) and
\(D_0 X(J)\equiv s_1^2\bmod(q')^2\). Thus \(DD_0\) is a
square modulo \(4\OO\), since \(X(J)\) is a unit. This fixes
\([D]\) by Lemma~\ref{lem:sq-arith}. The sign masks for \(D_0\)
are \(215,232\). Intersecting with the sign mask \(240\) of
\(a-b\) gives \(208,224\), the masks for \(u(149),u(247)\).
Here the sign of \(a-b\) is that of \(\theta_3-\theta\), which
at the \(i\)-th conjugate is negative exactly when
\(\min_{k\in\Z}|3i-17k|>i\). The sign test fixes the class of \(U\).

For the last two columns substitute \(c=q'u(149)\) or \(q'u(247)\)
and \(a(A-B)\) into the congruences above. All tests modulo \(q^2\)
can be made by multiplying the difference by \((q')^2\) and
reducing modulo \(f\) and \(4\). A change by a unit square only
changes \(\ell\). The two computations are
\LeanRef{Squares.Units.mixed_first} and
\LeanRef{Squares.Units.mixed_second}.

We claim that \(2S\) satisfies
\begin{equation}\label{eq:sq-mixed}
 v(X(2S))=-2,\qquad
 \overline{4X(2S)}\notin\{1,\overline{AB}\}.
\end{equation}
For \(V=(x,y)\) the duplication formula reads
\begin{equation}\label{eq:sq-double}
 X(2S)=X(2V)=\frac{(x^2-ab)^2}{4x(x+a)(x+b)} .
\end{equation}
We may arrange that \(g=1/z_1\) is integral at our place.
Indeed, if \(v(z_1)>0\), replace the abscissa by that of \(V+T_1\).
Direct substitution gives
\[
\begin{aligned}
 x'&=-a\frac{x+b}{x+a}
    =(-aD)\left(\frac{z_0y}{x(x+a)}\right)^2,\\
 x'+a&=\frac{a(a-b)}{x+a}
     =a(A-B)c\left(\frac{2}{c z_1}\right)^2 .
\end{aligned}
\]
The new \(z_1\) has integral inverse, \(-a\equiv1\bmod4\),
and the residue attached to the new \(c\) is \(e+\kappa\).
The right side of \eqref{eq:sq-double} is unchanged
(\LeanRef{SquareDescent.LocalParams.translated_value}).
Continue to write \(x,D,c,z_0,z_1\) for the current data, and
\(i\) for the residue attached to \(c\). For \(i=e,e+\kappa\),
reduction modulo the indicated quartic gives \(i\ne0,1\) and
the following values (\LeanRef{Unified17.mixed_one},
\LeanRef{Unified17.mixed_two}).
\[
\begin{array}{cll}
 &\{1/(i(i+1)):\ i=e,e+\kappa\}&\overline{AB}\\ \midrule
 H_1&\{w^3+w+1,\ w^2+w+1\}&w^2+w\\
 H_2&\{w^2+1,\ w^3+w^2+1\}&w^3+w^2+w
\end{array}
\]

To see why these values occur, use the homogeneous relation
\[
 D(z_0g)^2+a g^2=c .
\]
Here \(z_0g\) is integral since \(D\) is a local unit. Write
\(D\equiv d_0^2\) and \(c\equiv\ell^2(1+2b_0)\bmod4\)
in the local ring, with \(i=\bar b_0^2\). Here \(4\) and \(q^2\)
generate the same local ideal. Reduction modulo \(2\) gives
\(d_0 z_0g\equiv g+\ell\), so their squares agree modulo \(4\).
Substitution, using \(a\equiv-1\bmod4\), gives
\(2g\ell\equiv 2b_0\ell^2\bmod4\), whence
\(\bar g=\bar\ell\bar b_0\ne0\).
Thus \(x=c/g^2-a\) is integral and
\(i=1/(1+\bar x)\), so \(\bar x\ne0,1\).
By \eqref{eq:sq-double},
\[
 \overline{4X(2S)}
 =\frac{(1+\bar x)^2}{\bar x}
 =\frac1{i(i+1)}.
\]
This proves \eqref{eq:sq-mixed}. The local calculation is
\LeanRef{SquareDescent.LocalParams.mixed_ratio} and
\LeanRef{SquareDescent.LocalParams.mixed}.
The two tests \LeanRef{SquareDescent.check_first}
and \LeanRef{SquareDescent.check_second} give the alternatives
at \(17\) by \LeanRef{SquareDescent.Frame.split_cover}. In summary, for every \(S\) either \(2S\in4E(L)\),
or \(2S\in P+4E(L)\), or \eqref{eq:sq-mixed} holds at some
dyadic place.

\subsection{Descent on the denominator}
At a dyadic place let \(v(2)=1\). For \(V=(x,y)\) with
\(v(x)<0\) the equation gives \(2v(y)=3v(x)\). Thus
\[
 v(x)=-2k,\qquad v(y)=-3k,\qquad
 r(V)=\overline{4^k x}\ne0 .
\]
We call \(k\ge1\) the depth and \(r(V)\) the leading residue.
Give all other points depth zero. Equivalently, at positive
depth \(k\) is the unique positive integer for which \(4^k x\)
is integral with nonzero reduction
(\LeanRef{SquareDescent.Place.Leading.unique}). Set \(s=2^k\),
\(r=r(V)\), \(g=\overline{s^3y}\). The curve equation gives
\(g^2=r^3\), and the duplication formula gives
\[
 4^{k+1}X(2V)=\frac{((s^2x)^2-s^4ab)^2}{(s^3y)^2}.
\]
Its reduction is \(r^4/r^3=r\). Thus doubling raises the depth
by one and preserves the leading residue
(\LeanRef{SquareDescent.LocalParams.double_lead}).

Every nonzero point of \(4E(L)\) has positive depth at every
dyadic place. In fact, write it as \(2Q\) with \(Q=(x,y)\in2E(L)\),
so \(y\ne0\) and \(x\) is a square. The nonintegral case follows
from the doubling rule. If \(x\) is integral, then so is \(y\).
When \(\bar x\ne1\), the numerator of \((x^2-ab)/(2y)\)
is a unit, hence the ratio is nonintegral. When \(\bar x=1\),
a square root of \(x\) reduces to \(1\), so \(x\equiv1\bmod4\).
Now \(y/4\) is integral because \(x+a,x+b\) are divisible by \(4\).
Moreover
\[
 \frac{x^2-ab}{4}=(x+1)\frac{x-1}{4}+A+B-4AB
\]
reduces to \(\overline{A+B}\ne0\) since \(A-B\) is a dyadic
unit. The same ratio, with numerator and denominator divided by
\(4\), is again nonintegral. Its square is \(X(2Q)\).
It follows also that a nonzero point of \(8E(L)\) has depth
at least two everywhere above \(2\)
(\LeanRef{SquareDescent.LocalParams.four},
\LeanRef{SquareDescent.LocalData.eight}).

At \(2P\) the duplication formula gives
\[
 4X(2P)=\frac{(A+B-4AB)^2}{AB},\qquad
 c_0=\frac{(\bar A+\bar B)^2}{\overline{AB}}.
\]
At every dyadic place,
\begin{equation}\label{eq:sq-pivot}
 \overline{A+B}\notin\{0,1\},\qquad
 c_0\notin\{0,1,\overline{AB}\}.
\end{equation}
Indeed, for \(j=2\) we have \(\bar A=1/w,\ \bar B=1/w^2\)
with \(w=\bar\theta\) of degree at least three over \(\F_2\).
Thus \(c_0=w+1/w\) and \(\overline{A+B}/\overline{AB}=w^2+w\),
which give the exclusions. For \(j=3\), reduction of
\(\bar A=1/w,\ \bar B=1/(w^3+w)\) gives
\[
\begin{array}{cll}
 &\overline{A+B}&c_0\\ \midrule
 H_1&w^2+1&w^3+w^2+w\\
 H_2&w^3+w^2&w+1 .
\end{array}
\]

The residue calculations are \LeanRef{SquareDescent.inert_leading},
\LeanRef{Unified17.pivot_one} and \LeanRef{Unified17.pivot_two}.

\begin{lemma}\label{lem:sq-four}
For every nonzero \(Q\in4E(L)\) there is a dyadic place at which
\(r(Q)\notin\{1,\overline{AB}\}\).
\end{lemma}
\begin{proof}
Fix one dyadic place for the induction on depth. The place in the
conclusion may vary. Write \(Q=4S\).
If \(2S=4S'\), then \(Q=2(4S')\), and \(4S'\ne O\) has depth
one less at the fixed place. Apply the induction hypothesis and
use preservation of the leading residue under doubling.
In the mixed case use \eqref{eq:sq-mixed} and double once.

The remaining possibility is \(2S=P+4S'\). Thus
\(Q=2P+8S'\). At the fixed place \(2P\) has depth one and
residue \(c_0\), so \eqref{eq:sq-pivot} suffices if \(8S'=O\).
Otherwise write \(U=2P=(u,v_0)\) and \(V=8S'=(x,y)\), with \(V\)
of depth \(k\ge2\). Their abscissas are distinct, and expansion of
the chord formula gives
\begin{equation}\label{eq:sq-shift}
 X(U+V)-u=\frac{G'(u)(x-u)+2G(u)-2v_0y}{(x-u)^2}.
\end{equation}
For the reduction put \(s=2^k\), \(t_0=s/2\),
\(d=s^2x-t_0^2(4u)\). Then \(\bar d=r(V)\ne0\).
Multiplying \eqref{eq:sq-shift} by \(4d^2\) gives
\[
\begin{aligned}
 4(X(U+V)-u)d^2
 &= t_0^2\bigl(3(4u)^2+8(a+b)(4u)+16ab\bigr)d\\
 &\quad+2t_0^4(8v_0)^2-s(8v_0)(s^3y).
\end{aligned}
\]
Since \(4u,8v_0,s^3y\) are integral and \(s,t_0\) reduce to
zero, we have \(\overline{4X(U+V)}=\overline{4u}=c_0\).
This proves the induction step. See \LeanRef{SquareDescent.chord},
\LeanRef{SquareDescent.LocalParams.shift_lead} and
\LeanRef{SquareDescent.LocalData.four_safe}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nineteen}]
We show that an affine \(Q=2S\) with
\(X(Q)\in\Q\cup ab\Q\) must be \(\pm P\).
If it has positive depth with \(r(Q)\ne1\) at some dyadic place,
neither \(X(Q)\) nor \(X(Q)/(ab)\) can be rational. Indeed,
\(\overline{ab}=1\), and a rational number integral at this
place with nonzero reduction has odd numerator and denominator
in lowest terms, hence reduces to \(1\)
(\LeanRef{SquareDescent.Place.Red.rational}).
This settles \(Q\in4E(L)\) by Lemma~\ref{lem:sq-four} and
the mixed case by \eqref{eq:sq-mixed}.

It remains to consider \(Q=P+4S'\). Apply the same alternatives to
\(2S'\). If \(2S'=4Y\) then \(Q=P+8Y\). If \(2S'=P+4Y\), then
\(Q=3P+8Y=-P+8(Y+J)\) since \(2J=P\). In the mixed case \(4S'\)
has depth two at the place of \eqref{eq:sq-mixed} and retains the
leading residue there. Thus in each subcase \(Q=U+V\), where
\(U=\pm P\) and either \(V=O\) or \(V\) has depth \(k\ge2\)
at some dyadic place with \(r=r(V)\notin\{1,\overline{AB}\}\).
For nonzero multiples of eight this follows from
Lemma~\ref{lem:sq-four} and the depth bound
(\LeanRef{SquareDescent.LocalData.eight_safe},
\LeanRef{SquareDescent.LocalData.alternatives}).

Suppose \(V=(x,y)\ne O\). In \eqref{eq:sq-shift} we now have
\(u=1,\ v_0=\pm4W,\ G'(1)=4(A+B)+16AB\).
Let \(s=2^k\), \(d=s^2(x-1)\) and \(g=\overline{s^3y}\).
Then \(\bar d=r\) and \(g^2=r^3\). Clearing denominators gives
\[
\begin{aligned}
 \frac{X(Q)-1}{8s}d^2
   &=\frac{s}{2}(A+B+4AB)d\\
   &\quad+4s^3(v_0/4)^2-(v_0/4)(s^3y).
\end{aligned}
\]
Since \(k\ge2\), only the last term survives reduction. Thus
\[
 \overline{\frac{X(Q)-1}{8s}}=\frac{\bar W g}{r^2}\ne0,1.
\]
Indeed its square is \(\overline{AB}/r\ne1\). This excludes
\(X(Q)\in\Q\). Moreover \(X(Q)\equiv1\bmod8\), whence
\[
 \overline{\frac{X(Q)/(ab)-1}{4}}=\overline{A+B}\notin\F_2
\]
by \eqref{eq:sq-pivot}, excluding \(X(Q)\in ab\Q\).
These exclusions are \LeanRef{SquareDescent.LocalParams.near_lead}
and \LeanRef{SquareDescent.LocalParams.near_exclude}.
It follows that \(V=O\), so \(Q=\pm P\) and \(X(Q)=1\)
(\LeanRef{SquareDescent.LocalData.only_pivots},
\LeanRef{SquareDescent.Arithmetic.abscissa}).
The last congruence holds also for \(X(Q)=1\), so even this
abscissa is excluded for the twist.

Apply this result to \eqref{eq:sq-choice}. In the untwisted case
\(X=1\) implies \((m+n)^2=(m-n)^2\), contradicting \(mn\ne0\).
In the twisted case \(X\in ab\Q\) is impossible. This finishes
the integral proof under the assumption \(m\ne n\), leaving
only the diagonal solutions. For each twist the required data
are supplied by \LeanRef{SquareDescent.ready7}, \LeanRef{SquareDescent.ready11},
\LeanRef{SquareDescent.ready13}, \LeanRef{SquareDescent.ready17}
and \LeanRef{SquareDescent.ready19}. Applying
\LeanRef{SquareDescent.trivial_of_ready} to these data gives
the integral result \LeanRef{Aligned.small_square}.

Finally take \(d=p^\epsilon\) and an affine rational point
\(Z^2=d\Phi_p(t)\). For \(t\ne0,1\) write \(t=-m/n\) in lowest
terms with \(n>0\). By homogeneity,
\[
 F_p(m,n)=p^\epsilon (n^h Z/p^\epsilon)^2 .
\]
When \(\epsilon=0\) this integer is a rational square and hence
an integer square. When \(\epsilon=1\), \(pF_p(m,n)\) is an
integer square whose root is divisible by \(p\). Either way
we obtain an integral solution with \(mn(m+n)\ne0\).
Consequently \(\epsilon=0\), \(m=n\) and \(t=-1\).
As \(\Phi_p(-1)=\Phi_p(0)=1\), \(\Phi_p(1)=p\) and \(p\) is
not a rational square, the displayed points in the proposition
are exactly the solutions, including both signs of \(Z\).
The transfer is given by \LeanRef{exists_solution_of_rational_square},
\LeanRef{square_iff_rational} and \LeanRef{rational_iff_twisted},
and the full equivalence by \LeanRef{Aligned.proposition4_1}.
\end{proof}

\section{Two height bounds for the small indices}
\label{sec:small-field-height}
In this section \(q\) denotes the exponent \(n\), which may be composite.
Keep the normalization \(x=X>|y|>0\) and take \(z>0\).
For \(p=5\) we use the three conjugate linear factors below.
For \(p=7\) we can work directly with the rational cover.

\begin{proposition}\label{prop:small-field-height}
For \(p=5,q=4,\epsilon=0\) one has \(\log X<400\).
For \(p=7\) and \(q\ge5\) one has
\[
 \log X<12.64,\qquad X<330000,\qquad q\le23 .
\]
\end{proposition}
\begin{proof}
At \(p=5,q=4,\epsilon=0\) put \(\xi=\zeta_5\) and
\(\lambda=1-\xi\). Normalize the three terms by
\[
 A=\frac{(\xi^2-\xi^3)(x+y\xi)}{\lambda},\quad
 B=-\frac{(\xi^3-\xi)(x+y\xi^2)}{\lambda},\quad
 C=-\frac{(\xi-\xi^2)(x+y\xi^3)}{\lambda} .
\]
The coefficient ratios are units and \(A=B+C\). By
Lemma~\ref{lem:cyclotomic-splitting} the three ideals are pairwise
coprime, of absolute norm \(z^4\) and prime to \(2,3,5\).
Away from \(5\), at most one of the four conjugates of \(x+\xi y\)
can vanish modulo a prime, by primitivity and distinctness of
the reduced fifth roots. If one does, its order is \(m=4v_\ell(z)\).
Differentiating \(\xi^5=1\) gives \(v_\ell(D\xi)\ge0\) there.
Dividing the product \(z^4\) by the other three units therefore
gives derivative order at least \(m-1\) for the nonunit factor.
At \(5\) all factors are units and a derivative loss of one suffices.
These are the estimates of \LeanRef{Section9.jets_of_solution}
at \(q=4,\epsilon=0\).

For each conjugate triple choose \(v^4=C,\ u^4=-B\).
Rotate \(u\) by powers of \(i=\sqrt{-1}\) and put
\(a=i(v+u),\ b=v-u,\ r(u)=a/b\).
The sixteen ratios and their inverses form a Galois-stable set
of size at most \(32\), since \(r(u)r(-u)=-1\).
A zero, pole or value \(\pm1\) would force \(u^4=v^4\).
The content is zero by coprimality at odd primes. At \(2\),
\(u/v\) cannot reduce to \(1\) since \(1-(u/v)^4=A/C\) is a unit.
The bounds \(|B|,|C|\le4X\) give \(|a|,|b|\le2(4X)^{1/4}\),
so we may take \(A_*=\log X/6+9\).

Use the hexagon with \(T=4\). If \(A\) has order \(m>0\),
then \(u,v\) are units and \(\ell\ne2,3,5\). In
\(A=(v^2-u^2)(v^2+u^2)\) exactly one factor has order \(m\).
Division by the unit factor preserves the derivative bound \(m-1\).
When \(v^2-u^2\) has order \(m\), factoring once more gives
two inactive ratios \(r(\pm u)\) of orders \(\pm m\), with gain zero.
When \(v^2+u^2\) has order \(m\), use
\(r(u)^2-1=-2(v^2+u^2)/(v-u)^2\).
Dividing by the unit among \(r(u)\pm1\) gives contact of order
\(m\) and derivative order at least \(m-1\). The opposite rotation
has the opposite flag since \(r(-u)=-1/r(u)\).
Rotating by \(i\) interchanges the cases. Thus we have one short
and one long flag, both with \(c=m,d=3m/4\).

Away from \(2,3,5\), if \(A\) is a unit, the inactive gain is zero.
Indeed a fourth root of a factor of order \(m\ge4\) has derivative
order at least \(m/4-1\ge0\), and unit roots have integral derivatives.
At \(2\) the fourth roots lose at most two orders and \(i\) at most one.
At \(3\) the determinant costs \(1/2\), and at \(5\) we allow loss one.
For \(\ell\mid z\) exactly one conjugate of \(A\) has order
\(4v_\ell(z)\). Thus \LeanRef{Section5.fourth_flags} gives average
gain over the sixteen pairs at least
\[
 \frac{\sqrt{15}\{(3/4)^{1/8}+12^{-1/8}\}-4}{12}
  v_\ell(z)-2\mathbf1_{\ell=2}-\tfrac12\mathbf1_{\ell=3}
  -\mathbf1_{\ell=5}.
\]
The coefficient exceeds \(0.21\) and the total loss is
\(2\log2+\tfrac12\log3+\log5<3.55\).
The frame term is below \(4\) and \(\log\sqrt3<0.55\).
Thus \LeanRef{Section5.fourth_finite}, \LeanRef{Section5.fourth_envelope}
and \LeanRef{Section5.fourth_comparison} give
\(0.21\log z\le\log X/6+9+0.55+4+3.55\).
Since \(\log z\ge\log X-\log2/4\), we obtain \(\log X<400\)
(\LeanRef{Section5.fourth_height}).

For \(p=7\) and \(q\ge5\) the rational cover already suffices.
With \(H=\log X\), \eqref{eq:rational-odd} gives
\[
 0.442(6H-\log 2)\le\max\{9,7H/3+\log 2\}+3.026.
\]
Solving separately for the two entries of the maximum yields
\[
 H\le\max\left\{\frac{12.026+0.442\log 2}{6\cdot0.442},
           \frac{3.026+1.442\log 2}{6\cdot0.442-7/3}\right\}<12.64.
\]
Each prime divisor of \(z\) is \(1\bmod 14\), and the first such
prime is \(29\). Thus \(z\ge29\), since \(z>1\). From
\(q\log29<\log7+6H<24\log29\) we obtain \(q\le23\).
Using \(\log29\ge3.365\) and \(\log330000\ge12.64\)
gives the stated integer bounds. These are
\LeanRef{Section8.seven_rational_height} and
\LeanRef{Section8.seven_rational_box}. Both parts of the
proposition are collected in \LeanRef{Aligned.proposition5_1}.
\end{proof}

\section{Cubic powers for the fifth and seventh cyclotomic forms}
\label{sec:cubic}

\begin{proposition}\label{prop:cubic}
Let $p\in\{5,7\}$ and $e\in\{0,1\}$. If $x,y,z$ are integers,
$\gcd(x,y)=1$, $xy(x+y)\ne0$, and
\[
                  \frac{x^p+y^p}{x+y}=p^e z^3,
\]
then $e=0$, $x=y=\pm1$ and $z=1$.
\end{proposition}

Poonen \cite[\S4]{Poonen98} factors $x+\xi y$ modulo cubes in
$\Q(\zeta_5)$ in his study of $x^5+y^5=z^3$. Here the denominator
$x+y$ changes the equation. We first determine which unit classes
survive reduction modulo $9$. Each surviving class gives a cubic
on which we need only the action of conjugation or of $\xi\mapsto\xi^2$.
We determine these actions by descent and then recover the required
coordinate ratios by explicit formulas.

\subsection{Fields and unit classes}

Let $\xi=\exp(2\pi i/p)$, $K_p=\Q(\xi)$, $K_p^+=\Q(\xi+\xi^{-1})$,
$\omega=\exp(2\pi i/3)$ and $M_p=K_p(\omega)=\Q(\zeta_{3p})$.
For fixed $p$ write $K=K_p$, $F=K_p^+$ and $M=M_p$. Write $\kappa$ or a bar for complex conjugation
on $K$, and let $\sigma\xi=\xi^2$.

\begin{lemma}\label{lem:cubfields}
For $p=5,7$, the fields $K_p$ and $M_p$ have class number one.
\end{lemma}
\begin{proof}
We give the small class number calculations used here
(cf.~\cite{Masley}). With $r$ the degree and $s$ the number
of complex places, the Minkowski bound is
$(4/\pi)^s r!\sqrt{|D|}/r^r$. The cyclotomic discriminants give
\[
\begin{array}{c|rrrr}
 & K_5 & K_7 & M_5 & M_7\\ \hline
 |D| & 5^3 & 7^5 & 3^4 5^6 & 3^6 7^{10}\\
 \text{strict upper bound} & 2 & 7 & 8 & 104
\end{array}
\]
If the field contains a primitive $\ell$th root for a prime $\ell$,
a prime ideal of norm $N$ satisfies $\ell\mid N$ or $\ell\mid N-1$.
Indeed the root reduces to $1$ only in characteristic $\ell$,
and otherwise has order $\ell$. This deals with $K_7$. For $M_5$,
apply the test with $\ell=3,5$. Below $8$ the only possibility
greater than one is $6$, which is not a prime power. For $M_7$
the tests with $\ell=3,7$ leave $7\mid N$, $N=43$ or $N=64$.

To see that each such prime is principal, write $\eta=\zeta_{21}$.
The following table gives products of conjugate factors. In each row
$w$ is a primitive $21$st root and $v=w^3$.
\[
\begin{array}{c|r|l|r}
 g(w)&m&g(w)g(w^m)&\text{product over six pairs}\\ \hline
 1-w+w^3&8&v(1-v^3)&7\\
 1+w-w^3&8&-v^5(1+v^3)(2+v^3)&43\\
 1-w^3-w^9&20&2(1+v^2)(1+v^5)&64
\end{array}
\]
Substitute $w=\eta^j$ for $j=1,2,10,4,5,13$. The third column
follows from $w+w^8+w^{15}=0$ and $\Phi_7(v)=0$.
As $v$ runs over the primitive seventh roots, the products of
$1-v^3$, $1+v^i$ for $i=2,3,5$, and $2+v^3$ are $7,1,43$,
respectively. If the last entry is $m_0$, taking norms shows
that every one of the twelve factors has absolute norm $m_0$,
since all are conjugate. A prime of norm $N$ as above contains
the corresponding integer $m_0$, hence contains one factor.
The principal ideal of that factor has norm $m_0\le N$,
so equality of the ideals follows. The formal class number results are
\LeanRef{classNumber_five}, \LeanRef{classNumber_seven},
\LeanRef{Section6.classNumber_fifteen} and
\LeanRef{Section6.classNumber_twentyone}. The last uses
\LeanRef{Section6.TwentyOne.principal_below_104}.
\end{proof}

Set $U=1+\xi$, $V=1+\xi+\xi^2$ and $\lambda=1-\xi$.
\begin{lemma}\label{lem:cubunits}
For a solution in Proposition~\ref{prop:cubic} one has
\[
 \begin{array}{ll}
 p=5: & (x+y\xi)/5^e=U^h\beta^3,\\[2pt]
 p=7: & (x+y\xi)/\lambda^e=d\,U^h\beta^3,
 \end{array}
 \qquad
 \beta\in K^\times,\quad d\in\Q^\times,\quad h\in\{0,1\}.
\]
For $p=7$, $e=1$ one must have $h=0$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:cyclotomic-splitting} and~\ref{lem:cubfields}
give $x+y\xi=\lambda^e u\gamma^3$ with $u$ a unit and
$\gamma\in\OO_K$. We describe the unit calculations before
absorbing cubes into $\gamma$.

For $p=5$ we use the decomposition
\begin{equation}\label{eq:fifth-unit-decomp}
  \OO_K^\times=\{\pm\xi^i U^m:i,m\in\Z\}.
\end{equation}
Indeed $U(1+\xi^2)=-\xi^4$, and the two squared absolute values
of $U$ at the nonconjugate embeddings have sum $3$ and product
$1$. Choose the embedding with $|U|>1$ and write
$v=u U^{-m}$ with $1\le |v|<|U|$. The two squared absolute
values of $v$ have product $1$, so their sum is less than $3$.
Write $v=\sum_{i=0}^4 c_i\xi^i$ with $c_i\in\Z$ and $c_4=0$.
Summing the squared absolute values over all four embeddings gives
\[
                  \sum_{0\le i<j\le4}(c_i-c_j)^2<6 .
\]
If two entries differ by at least $2$, their mutual contribution
is at least $4$ and each remaining entry contributes at least $2$
in its two differences with them. Thus $c_i\in\{-1,0,1\}$.
Among the $3^4$ choices the nonzero vectors of length squared
less than $6$ have either just one nonzero entry or
$c_0=c_1=c_2=c_3=\pm1$. Both give signed fifth roots.
This proves \eqref{eq:fifth-unit-decomp}
(\LeanRef{Section11.fifth_unit_decomposition}).
Every signed fifth root is a cube.

For $p=7$ the unit rank is two and the torsion order is $14$.
Thus there are nine classes modulo cubes. Both $U,V$ are units,
with inverses $-(\xi+\xi^3+\xi^5)$ and $-(\xi+\xi^4)$.
At $\xi=21,21^2$ modulo $43$ the fourteenth powers of
$(U,V)$ are $(1,36)$ and $(36,1)$, respectively. Since $36$
has order three, the nine products $U^aV^b$, $0\le a,b<3$,
give different classes and exhaust the possibilities
(\LeanRef{Section6.seven_cube_units}).

In either case we now have
\[
       x+y\xi=\lambda^e U^aV^b\gamma^3,\qquad
       0\le a,b<3,\qquad b=0\ \text{if }p=5.
\]
For each allowed $e,a,b$, take $r=\sum_{i=0}^{p-2}r_i T^i$,
$r_i\in\{0,1,2\}$, and form
\[
 (1-T)^e(1+T)^a(1+T+T^2)^b r^3
       \quad\text{in }(\Z/9\Z)[T]/(\Phi_p(T)).
\]
Since $\OO_K=\Z[\xi]$, the identity $(r+3s)^3\equiv r^3\pmod9$
proves that this covers all possible cubes. Multiply by cyclic convolution modulo $T^p-1$
and subtract the coefficient of $T^{p-1}$ from each lower coefficient.
Discard the vector if a coefficient of degree at least two survives
or the first two are both divisible by $3$. For $p=5$ the
$2\cdot3\cdot3^4$ tests give the following possibilities,
with a simultaneous choice of sign in each pair.
\[
 \begin{array}{cc|ll|c}
 e&a&\multicolumn{2}{c|}{(x,y)\bmod 9}&h\\ \hline
 0&0&\pm(1,0)&\pm(0,1)&0\\
 0&1&\pm(1,1)&\pm(2,-2)&1\\
 1&0&\pm(4,4)&\pm(1,-1)&1\\
 1&2&\pm(4,0)&\pm(0,4)&0
 \end{array}
\]
The last column uses $\lambda^4 U^2=5\xi^3$. In the last two
rows replace $\gamma$ by $\xi\gamma/(\lambda U)$ and
$\xi\gamma/\lambda$, respectively, after dividing the left side
by $5$. These steps are \LeanRef{Section6.cube_filter_exact}
and \LeanRef{Section6.cube_unit_five}.

For $p=7$ the $2\cdot 3^2\cdot 3^6$ tests give the following
necessary conditions, with $h$ the least nonnegative residue of
$a-b$ modulo $3$.
\[
 \begin{array}{cc|l}
 e&h&\text{condition}\\ \hline
 0&0&9\mid x\ \text{or}\ 9\mid y\\
 0&1&9\mid x-y\\
 1&0&9\mid x+y
 \end{array}
\]
The identity $7=-\xi\lambda^6(UV)^2$ gives
$(-\xi^5\lambda^2UV)^3=7UV$. Writing
$U^aV^b=U^{a-b}(UV)^b$ therefore gives $d=7^{-b}$ after
absorbing cubes. See \LeanRef{Section6.seven_cube_filter_exact}
and \LeanRef{Section6.cube_unit_seven}.
\end{proof}

\subsection{Four affine point conditions}

For $d\ne0$, write $E(d)$ for the projective cubic
$A^3+B^3=dC^3$. We call an affine point $(a,b)$ \emph{real}
if $\bar a=a$ and $\bar b=b$, and \emph{exchanged} if $\bar a=b$.
Cubing is injective in each $K_p$. For $p=5$ this follows from
the torsion order $10$. For $p=7$, a nontrivial cube root of
unity would reduce at $\xi\mapsto7$ modulo $29$ to a root of
$X^2+X+1$, which has none there
(\LeanRef{Section6.seven_cube_one}). In particular the only
$K$-point at infinity is $[1:-1:0]$.

\begin{lemma}\label{lem:cubgroups}
The following statements hold for affine points $(a,b)\in K_p^2$.
\begin{enumerate}
\item For $p=5$ put $\theta=\xi+\xi^{-1}$. There are no real
points on $E(\theta)$, and every point on $E(1)$ is real.
\item For $p=7$ every point on $E(7)$ is real, and every point
on $E(49)$ satisfies $\sigma a=a$ and $\sigma b=b$.
\end{enumerate}
\end{lemma}

In each symmetry assertion it suffices to treat the first coordinate,
since interchanging $a,b$ gives the second.
We record a chord calculation used three times. For $d\in F^\times$,
let $\iota$ act on the affine points of $E(d)$ either by
$(a,b)\mapsto(\bar a,\bar b)$ or by $(a,b)\mapsto(\bar b,\bar a)$.
Suppose $\iota$ has no fixed affine point. For $P=(a,b)$ set
$(A,B)=P+\iota P$ and $(C,D)=P-\iota P$ using vector addition.
If $C^3+D^3\ne0$, put
\[
 t=-\frac{3(AC^2+BD^2)}{C^3+D^3}.
\]
Expanding the cubic along the line
$((A+tC)/2,(B+tD)/2)$ gives the two known parameters $1,-1$
and this third parameter. Since $\bar t=-t$, the third point
is fixed by $\iota$, a contradiction. Thus $C^3+D^3=0$.
Injectivity of cubing gives $C+D=0$, so that $a+b=\bar a+\bar b$.
Since $a+b\ne0$, the identity $3ab(a+b)=(a+b)^3-d$ makes
$ab$ real as well. Conjugation therefore permutes $a,b$.
Excluding real points forces exchange, and excluding exchanged
points forces reality. The three uses are
\LeanRef{Section6.CubeFiveZero.swap},
\LeanRef{Section6.FiveAnti.of_no_anti} and
\LeanRef{Section6.SeptAnti.of_no_anti}.

\subsection{Descent in the fifth cyclotomic field}\label{c5:descent}

\begin{proof}[Proof of Lemma~\ref{lem:cubgroups}(1)]
Put $K=K_5$, $F=K_5^+$, $\theta=\xi+\xi^{-1}=\varphi^{-1}$
with $\varphi=1+\theta$, and $M=K(\omega)=\Q(\zeta_{15})$.
We shall exclude two kinds of affine points
$(a,b)\in K^2$ on $a^3+b^3=d$,
\[
\begin{array}{lll}
 \text{(i)} & d=\theta, & \bar a=a,\quad\bar b=b,\\
 \text{(ii)}& d=1,      & \bar a=b .
\end{array}
\]

By the chord calculation, exclusion of (ii) makes every point of
$E(1)$ real. In the descent that follows, $x,y,z$ denote auxiliary
integral coordinates in $K$, independent of the integer variables
of Proposition~\ref{prop:cubic}.

\smallskip\noindent\emph{The denominator at $3$.}
In either case assume a point exists. Choose
$(a,b)=(A/C,B/C)$ with $A,B,C\in\OO_K$, $C\ne0$, and $(A,B)=1$.
Indeed we may scale the pair to coprime integral coordinates by
Lemma~\ref{lem:cubfields}, and then $C^3=(A^3+B^3)/d$ is integral
since $d$ is a unit. Minimize $|N_{K/\Q}(C)|$ over all points in the case under
consideration and all their primitive representatives.

The ring $k=\OO_K/(3)$ is a field. Indeed multiplication in the
power basis modulo $\Phi_5$ gives zero for a pair of the $3^4$
coefficient vectors only if one vector vanishes. This finite check
is used in \LeanRef{Section6.FiveLocal.prime3}.
If $A^3+B^3=U^3+V^3$ in $\OO_K$, put $S=A+B$, $S'=U+V$.
Then
\begin{equation}\label{c5:pair}
 S\equiv S'\pmod3,\qquad S(AB-UV)\equiv0\pmod3 .
\end{equation}
The first congruence follows by Frobenius. It gives $S^3\equiv
(S')^3\pmod9$, so the second follows from
$S^3-(S')^3=3(SAB-S'UV)$. If $3\nmid S$, the two pairs therefore
agree modulo $3$ up to permutation.

Suppose $3\nmid C$. In (i) take $(U,V)=(\xi^2C,\xi^3C)$,
whose cubes sum to $\theta C^3$. Their sum is nonzero modulo $3$,
and $A/C$ would reduce to one of $\xi^2,\xi^3$. Conjugation exchanges
these distinct residues, which contradicts $\bar a=a$.
In (ii) take $(U,V)=(C,0)$. Exactly one of $A/C,B/C$ would reduce to
zero, although conjugation exchanges them. This proves $3\mid C$.
Hence $3\mid A+B$ and $3\nmid AB$. From
$(A+B)^3-3AB(A+B)=dC^3$ we now get $9\mid A+B$.
The two obstructions are \LeanRef{Section6.FiveLocal.real_first}
and \LeanRef{Section6.FiveAnti.anti_denominator}.

\smallskip\noindent\emph{Extracting a cube over $M$.}
Write $A+B=9H$, and let $\tau$ fix $K$ and send $\omega$ to $\omega^2$.
Factoring after division by $27$ gives
\begin{equation}\label{c5:split}
 T=3H(2+\omega)-B,\qquad H T\,\tau(T)=d(C/3)^3 .
\end{equation}
The factor $T$ is coprime to $3H$ since $(B,3H)=1$. It is also
coprime to $\tau(T)$ since their difference is $3H(1+2\omega)$ and
$(1+2\omega)^2=-3$. The class number of $M$ is one by
Lemma~\ref{lem:cubfields}. Thus $T$ is a unit times a cube in $\OO_M$.

This is \LeanRef{Section6.FifteenExtract.extract}. We next show
that the unit may be chosen in $\OO_K^\times$.

\smallskip\noindent\emph{The $81$ unit classes.}
Write $\xi=\eta^3$, $\omega=\eta^5$ for $\eta=\zeta_{15}$.
The four units, in order, are
\[
       \omega,\qquad 1-\xi\omega,\qquad 1-\xi^2\omega,\qquad\theta .
\]
For $v=\xi,\xi^2$ one has
$(1-v\omega)(1-v\omega^2)(1+v^3)=1$, and $\theta(1+\theta)=1$.
The unit rank is three and the torsion order is $30$.
For torsion $\zeta$ we have $\zeta=\zeta^{10}(\zeta^{-3})^3$
with $\zeta^{10}$ a power of $\omega$. Thus reducing the three
free exponents and one torsion exponent modulo three gives at most
$81$ classes.

Reduce $\eta$ successively to $9,19,20,10$ modulo $31$,
all of order $15$. In each row record the exponent $j\in\F_3$
for which the tenth power of the indicated unit equals $5^j$.
The resulting matrix is
\[
 R_{15}=\begin{pmatrix}
  2&0&1&1\\
  1&0&1&2\\
  2&1&2&1\\
  2&1&1&2
 \end{pmatrix},\qquad \det R_{15}=-4\not\equiv0\pmod3 .
\]
If two products differ by a unit cube, the four tenth powers
agree, since $3\cdot10=30$. The matrix certifies that the $81$
exponent vectors give distinct tuples. Equivalently, one can
compare the four powers for every pair of vectors, as in
\LeanRef{Section6.FifteenUnits.cover}. The count gives surjectivity.

\smallskip\noindent\emph{Eliminating the $26$ nonzero triples.}
We have $\OO_M=\OO_K\oplus\omega\OO_K$ since
$\OO_M=\Z[\eta]$, $\eta$ is a product of powers of $\xi,\omega$,
and $\tau(\eta)=\eta^{11}$ fixes $\xi$ but moves $\omega$.
In particular $3\nmid 1+2\omega$ by uniqueness of coordinates.
Write the factor obtained in \eqref{c5:split} as
\[
  T=R_{\alpha}(\xi,\omega)\,\theta^l v^3,\qquad
  R_{\alpha}(X,W)=W^{i_0}\prod_{j=1}^{2}(1-X^j W)^{i_j},
  \qquad \alpha=(i_0,i_1,i_2)
\]
with exponents in $\{0,1,2\}$ and $v\in\OO_M$.
Both $T$ and $\theta^l v^3$ are fixed modulo $3$ by $\tau$.
For the second assertion expand the cube in the basis $1,\omega$
and use $\omega^3=1$. Since $T$ is coprime to $3$, cancellation gives
\[
       3\mid R_\alpha(\xi,\omega)-R_\alpha(\xi,-1-\omega).
\]

Here is a way to reproduce all the polynomial identities excluding
$\alpha\ne0$, also used below at conductor $21$. For a given $p$
extend the product to $j=(p-1)/2$ and work initially in
$\Z[X,W]/(\Phi_p(X),W^2+W+1)$. Compute
$R_\alpha=A_\alpha+B_\alpha W$ by multiplying coefficient pairs by
\[
       (a,b)(c,d)=(ac-bd,\ ad+bc-bd).
\]
The difference under $W\mapsto-1-W$ is $(1+2W)B_\alpha$.
For each nonzero vector reduce $B_\alpha$ modulo $3$ and compute
$J_\alpha=B_\alpha^{3^{p-1}-2}$ in $\F_3[X]/(\Phi_p)$.
Check $J_\alpha B_\alpha=1$ there. To recover the integral
certificates, lift the coefficients of $J_\alpha$ in degree
less than $p-1$ to $\{-1,0,1\}$. Take $L_\alpha$ to be the
remainder of $J_\alpha B_\alpha-1$ modulo $\Phi_p$, divided by $3$.
The resulting identity is
\begin{equation}\label{eq:cubic-unit-test}
 \begin{aligned}
 &J_\alpha\bigl(R_\alpha(X,W)-R_\alpha(X,-1-W)\bigr)\\
 &\hspace{20mm}=(1+2W)(1+3L_\alpha)
           \pmod{\Phi_p(X),\,W^2+W+1}.
 \end{aligned}
\end{equation}
For $p=5$ this gives an identity for each of the $3^3-1=26$
nonzero triples.
For example, $\alpha=(0,0,1)$ gives $B_\alpha=-X^2$,
$J_\alpha=-X^3$ and $L_\alpha=0$ modulo $\Phi_5$.
Substituting $(\xi,\omega)$ for any such triple occurring in $T$
would give $3\mid1+2\omega$.
Thus $\alpha=0$, as certified in \LeanRef{Section6.FifteenData.distinguish}.
We have proved
\[
      T=e(x-\omega y)^3,\qquad e=\theta^l,\quad x,y\in\OO_K
\]
by \LeanRef{Section6.FifteenKernel.descend}.

\smallskip\noindent\emph{A triple with zero sum.}
Comparing the coefficients of $1,\omega$ gives
\begin{equation}\label{c5:forms}
 \begin{aligned}
 P(x,y)&=x^3-y^3-3x^2y-6xy^2,\\
 A&=eP(x,y),\qquad B=eP(y,x).
 \end{aligned}
\end{equation}
Set $z=-x-y$ and $g=3e(x^2+xy+y^2)$. Expansion gives
$g^3xyz=A^3+B^3=dC^3$. Thus $g\ne0$ and $c=C/g$ is integral since
$d$ is a unit. We obtain
\begin{equation}\label{c5:triple}
 x+y+z=0,\qquad xyz=dc^3\ne0,\qquad 3c\mid C .
\end{equation}
The entries are pairwise coprime, since a common prime of any two
would divide $A,B$. Also $3\nmid x-y$, by reducing $B$ modulo $3$.

We check how conjugation acts on $Q=[x:y:z]$. For $x+y+z=u+v+w=0$,
\begin{equation}\label{c5:cross}
 \begin{aligned}
 &P(x,y)P(v,u)-P(y,x)P(u,v)\\
 &\hspace{12mm}=9(xv-yu)(xw-yv)(xu-yw).
 \end{aligned}
\end{equation}
Thus two triples of sum zero giving the same projective pair
$[P(x,y):P(y,x)]$ differ projectively by a cyclic permutation
$\rho(x,y,z)=(y,z,x)$. In (i), $[A:B]$ is fixed, hence
$\bar Q=\rho^j Q$ for some $j$. Applying conjugation again yields
$Q=\rho^{2j} Q$, so $\bar Q=Q$. In (ii) let $s$ interchange the first
two entries. Then $\bar Q=\rho^j s Q$. Replacing $Q$ by $\rho^m Q$
with $2m+j\equiv0\pmod3$ gives $\bar Q=s Q$ in the new ordering,
since $s\rho=\rho^{-1}s$. Cyclic permutation preserves
\eqref{c5:triple}. These two choices of order are made in
\LeanRef{Section6.FiveLift.fixed} and
\LeanRef{Section6.FiveLift.swapped}.

\smallskip\noindent\emph{A smaller denominator.}
Coprimality and \eqref{c5:triple} imply that each entry is the
product of a power of $\theta$ and a cube in $\OO_K$. Indeed, apply
\eqref{eq:fifth-unit-decomp} at the primitive root $\xi^2$ and use
$1+\xi^2=\xi\theta$. Also $\theta$ is not a cube. At $\xi=2$
modulo $31$ we have $\theta=18$ and $18^{10}=5$,
which excludes an integral cube root, hence any cube root in $K$
(\LeanRef{Section6.FiveUnitClass.theta_not_cube}). In (i) the
three exponents cannot be distinct modulo $3$. Otherwise their sum
would be zero modulo $3$ and $xyz=\theta c^3$ would make $\theta$ a
cube. Rotate the triple so that the first two classes agree. In (ii),
$\overline{x/z}=y/z$ implies $x\bar x=y\bar y$, so the first two
classes agree already, since conjugation fixes $\theta$ and squaring
is injective on the group of cube classes.

Now $x=uX^3$ and $y=uY^3$ for a common unit $u$ and coprime
$X,Y\in\OO_K$. Define $Z$ by the first equality below. The other two
follow from \eqref{c5:triple}.
\begin{equation}\label{c5:new}
 Z=-\frac{c}{uXY},\qquad z=-duZ^3,\qquad X^3+Y^3=dZ^3.
\end{equation}
In particular $Z$ is integral and nonzero, and $3Z\mid C$. As
\[
 (X/Z)^3=-d\,x/z,\qquad (Y/Z)^3=-d\,y/z ,
\]
injectivity of cubing in $K$ gives the same conjugation condition
on $(X/Z,Y/Z)$ as on $(a,b)$. But
$81|N_{K/\Q}(Z)|\le |N_{K/\Q}(C)|$, contrary to minimality.
These descents, with steps \LeanRef{Section6.FiveStep.fixed_step}
and \LeanRef{Section6.FiveStep.swapped_step}, give
\LeanRef{Section6.FiveDone.real_fifth} and
\LeanRef{Section6.FiveDone.fermat_reality}, respectively.
\end{proof}

\subsection{The two cubics over the seventh cyclotomic field}
\label{c7:descent}

\begin{proof}[Proof of Lemma~\ref{lem:cubgroups}(2)]
The two cubics admit the same factorization. On \(E(7)\) it decreases a denominator.
On \(E(49)\) we use it in the other direction to improve a congruence
between a point and its \(\sigma\)-conjugate.

Put \(K=K_7\), \(F=K_7^+\) and \(t=\xi+\xi^{-1}\). In \(\OO_F\) set
\[
 d_0=t(t+1),\qquad \delta=-3+t+2t^2.
\]
The identity \(t^3+t^2-2t-1=0\) gives
\begin{equation}\label{eq:cubseven}
 d_0\delta^3=7,\qquad d_0(t^2+t-2)(2-t^2)=1 .
\end{equation}
Thus \(d_0\) is a real unit (\LeanRef{Section6.SeptEnd.delta}).
For \(m=1,2\) write \(D=d_0^m\) and
\(\Delta=\delta^m\). Each affine point of \(E(7^m)(K)\) has the form
\begin{equation}\label{c7:raw}
 [a:b:C]=[\Delta A:\Delta B:C],\qquad
 A^3+B^3=DC^3,\quad (A,B)=1,\quad C\ne0
\end{equation}
with \(A,B,C\in\OO_K\). Indeed, reduce the ratio of the two coordinates
after division by \(\Delta\), using Lemma~\ref{lem:cubfields}
to choose coprime numerators. The cube of the common denominator
is integral since \(D\) is a unit. Scaling by \(\Delta\in F^\times\)
preserves both reality and exchange under complex conjugation.

\smallskip\noindent\emph{The relative unit calculation.}
The order of \(3\) modulo \(7\) is six. Thus a prime above
\(3\) has norm \(3^6\), the norm of \((3)\) itself. It follows
that \(k=\OO_K/(3)\) is a field of order \(729\)
(\LeanRef{Section6.SeptLocalThree.prime3}).
In \(M=K(\omega)\) take \(\xi=\eta^3,\ \omega=\eta^7\)
for \(\eta=\zeta_{21}\). The automorphism \(\tau(\eta)=\eta^8\)
fixes \(\xi\) and exchanges \(\omega,\omega^2\).
As before, \(1,\omega\) form an integral basis over \(\OO_K\),
so \(3\nmid1+2\omega\). We claim that if \(T\in\OO_M\)
is coprime to \(3\), is a unit times a cube, and satisfies
\(3\mid T-\tau(T)\), then
\begin{equation}\label{c7:relative}
 T=e(x-\omega y)^3,\qquad e\in\OO_K^\times,\quad x,y\in\OO_K .
\end{equation}

There are at most \(3^6=729\) unit classes modulo cubes.
Indeed the unit rank is five and the torsion order is \(42\).
For torsion \(\zeta\) we have \(\zeta=\zeta^{28}(\zeta^{-9})^3\)
and \(\zeta^{28}\in\langle\omega\rangle\). Use the units
\[
  \omega,\quad 1-\xi\omega,\quad 1-\xi^2\omega,\quad
  1-\xi^3\omega,\quad t,\quad 1+t .
\]
The three middle factors have relative norms
\(1+\xi^j+\xi^{2j}\), which are units by the calculation for \(V\).
For the elements \(s=9,38,25,10,23,40\) of order \(21\) in \(\F_{43}\), in that order,
substitute \((\xi,\omega)=(s^3,s^7)\) and write the fourteenth
powers of the six entries as powers of \(36\).
The exponent matrix and its inverse modulo three are
\[
 \begin{aligned}
 R_{21}&=\begin{pmatrix}
 2&2&2&1&1&1\\1&1&2&0&2&0\\2&0&2&0&0&2\\
 1&0&1&2&2&0\\1&2&1&1&1&1\\1&2&2&0&0&2
 \end{pmatrix},
 &
 R_{21}^{-1}&=\begin{pmatrix}
 2&0&2&1&2&2\\1&0&2&2&1&0\\2&0&1&2&0&1\\
 0&1&0&1&2&2\\1&2&0&1&0&1\\2&0&2&0&1&0
 \end{pmatrix}.
 \end{aligned}
\]
For each of the \(729\) products, the six residues of its
fourteenth power are unchanged by a unit cube. Substituting
\(0,1,2\) for \(1,36,36^2\) and applying the inverse matrix
recovers the exponent vector. This is the test in
\LeanRef{Section6.TwentyOneData.decode} used by
\LeanRef{Section6.TwentyOneUnits.cover}. Hence all classes occur.

Write \(T=R_\alpha(\xi,\omega)t^i(1+t)^j v^3\), with
\(R_\alpha\) as in \eqref{eq:cubic-unit-test}, now using
\(\alpha=(i_0,i_1,i_2,i_3)\). As at conductor \(15\),
\(\tau\) fixes cubes modulo \(3\) and we can cancel the last
three factors. Thus \(3\mid R_\alpha(\xi,\omega)-R_\alpha(\xi,-1-\omega)\).
The coefficient-pair multiplication and powering in
\eqref{eq:cubic-unit-test} give \(J_\alpha B_\alpha=1\) modulo
\(3,\Phi_7\) for all \(3^4-1=80\) nonzero vectors.
For instance, for \((0,0,0,1)\) one gets \(B_\alpha=-X^3\),
\(J_\alpha=-X^4\) and \(L_\alpha=0\) modulo \(\Phi_7\).
If any such vector occurred, the corresponding identity would
give \(3\mid1+2\omega\), a contradiction. Hence \(\alpha=0\)
and \eqref{c7:relative} follows with \(e=t^i(1+t)^j\)
(\LeanRef{Section6.TwentyOneData.distinguish} and
\LeanRef{Section6.TwentyOneKernel.descend}).

\smallskip\noindent\emph{A common descent step.}
Suppose \(3\mid C\) in \eqref{c7:raw}. Reduction modulo \(3\)
gives \(3\mid A+B\) and \(3\nmid AB\). The identity
\(A^3+B^3=(A+B)((A+B)^2-3AB)\) now gives \(A+B=9H_0\).
In \eqref{c5:split} take \(T=3H_0(2+\omega)-B\), so that
\[
 H_0 T\tau(T)=D(C/3)^3,\qquad
 \tau\in\operatorname{Gal}(M/K),\quad \tau(\omega)=\omega^2.
\]
The factors are pairwise coprime, since \((H_0,B)=1\),
\(3\nmid B\) and \(T-\tau(T)=3H_0(1+2\omega)\) with
\((1+2\omega)^2=-3\). Lemma~\ref{lem:cubfields} and \eqref{c7:relative}
apply to \(T\), since \(D\) is a unit and \(3\mid T-\tau(T)\).
The extraction of a cube up to a unit is
\LeanRef{Section6.TwentyOneExtract.extract}. With \(P(x,y)=x^3-y^3-3x^2y-6xy^2\), the identities
\eqref{c5:forms} and \eqref{c5:triple} give
\begin{equation}\label{c7:model}
 \begin{aligned}
 A&=eP(x,y),\qquad B=eP(y,x),\qquad C=3e(x^2+xy+y^2)c,\\
 x+y+z&=0,\qquad xyz=Dc^3\ne0,\qquad (x,y)=1,\qquad 3\nmid x-y.
 \end{aligned}
\end{equation}
In particular \(c\) is integral, since its cube is integral.
The last condition follows from \(3\nmid B\).
The three expressions for \(A,B,C\) are invariant under cyclic
permutation of \(x,y,z\). By the cross product in \eqref{c5:cross},
two triples giving the same ratio \(A:B\) agree projectively
up to a cyclic permutation. For a real point, conjugation can
therefore only fix the triple projectively, since its order divides
two. For an exchanged point it acts by a transposition up to
projective scaling, and we can rotate so that
\(\kappa(x/z)=y/z\). The two constructions are
\LeanRef{Section6.SeptLift.fixed} and \LeanRef{Section6.SeptLift.swapped}.

Each of \(x,y,z\) is a unit times a cube in \(\OO_K\), by pairwise
coprimality. In the exchanged case write \(x=e_1X^3,\ y=e_2Y^3\)
with real units \(e_1,e_2\). This is possible since \(\xi^3 U,\xi^6 V\)
are real and the extra powers of \(\xi\) are cubes.
The relation \(\overline{x/z}=y/z\) gives \(x\bar x=y\bar y\).
If \(R=X\bar X\), \(S=Y\bar Y\), this reads \(e_1^2 R^3=e_2^2 S^3\).
Hence \((e_2 S/(e_1 R))^3=e_2/e_1\) and the quotient on the left
before cubing is integral. We can absorb it into \(Y\) to obtain
a common unit (\LeanRef{Section6.SeptEnd.aligned}).
Whenever the two classes agree, the construction in
\eqref{c5:new} gives
\begin{equation}\label{c7:new}
 \begin{gathered}
 x=uX^3,\quad y=uY^3,\quad z=-DuZ^3,\quad c=-uXYZ,\qquad
 u\in\OO_K^\times,\\
 X^3+Y^3=DZ^3,\qquad (X,Y)=1,\qquad 3Z\mid C,\quad Z\ne0 .
 \end{gathered}
\end{equation}
The new point \([\Delta X:\Delta Y:Z]\) retains the conjugation
condition, since \((X/Z)^3=-Dx/z\), \((Y/Z)^3=-Dy/z\) and
cubing is injective in \(K\).

\smallskip\noindent\emph{Descent on \(E(7)\).}
For either value of \(m\), if \(3\nmid C\), put \(a_0=a/C\),
\(b_0=b/C\) in the localization at \(3\). Then
\begin{equation}\label{c7:local}
 a_0+b_0\equiv1,\qquad a_0 b_0\equiv (1-7^m)/3\pmod3 .
\end{equation}
The first congruence follows by cubing in the residue field.
For the second, cube the first congruence modulo \(9\) and use
\(a_0^3+b_0^3=7^m\).

Let \(m=1\). We exclude affine exchanged points. If such a point
has \(3\nmid C\), \eqref{c7:local} gives \(A\equiv B\not\equiv0\pmod3\).
Set \(u=A/C,\ v=B/C\), so that \(u^3+v^3=d_0\).
On this scaled cubic the tangent construction sends \((u,v)\) to
\[
 \left(
 \frac{u(u^3+2v^3)}{u^3-v^3},
 \frac{v(v^3+2u^3)}{v^3-u^3}
 \right).
\]
The denominators are nonzero. Otherwise \((2a_0)^3=28\), impossible
upon reducing this integral cube root at \(\xi\mapsto4\) modulo \(43\),
where \(28^{14}=6\). Expansion gives another exchanged point
on \(E(d_0)\). Its first denominator is divisible by \(9\)
since \(u\equiv v\not\equiv0\pmod3\), whereas the numerator
\(u((u^3-v^3)+3v^3)\) has valuation one. Thus after clearing
denominators we obtain an exchanged point in \eqref{c7:raw}
with \(3\mid C\) (\LeanRef{Section6.SeptAnti.start}).

Choose such a point with \(|N_{K/\Q}(C)|\) minimal. Apply
\eqref{c7:model} and \eqref{c7:new}. If \(3\nmid Z\), then
\eqref{c7:local} gives \(X\equiv Y\pmod3\), contradicting
\(3\nmid x-y\). Thus the new point is another candidate, with
\(729\,|N_{K/\Q}(Z)|\le |N_{K/\Q}(C)|\), a contradiction.
The chord calculation now gives reality for all affine points
of \(E(7)\) (\LeanRef{Section6.seven_reality}).

\smallskip\noindent\emph{Projective congruences on \(E(49)\).}
Take \(m=2\) for the rest of the proof. Work locally at \(3\) and
represent a projective point by a triple \(\mathbf v\) of integral
coordinates with at least one \(3\)-adic unit. Write
\[
 \mathcal N_n(\mathbf v)
 \quad\Longleftrightarrow\quad
 \sigma(v_i)v_j-v_i\sigma(v_j)\equiv0\pmod{3^n}\quad(i<j).
\]
This is independent of the representative, since such triples differ
by a local unit. Equivalently \(\sigma(\mathbf v)\equiv
\lambda\mathbf v\pmod{3^n}\) for a local unit \(\lambda\), as one
sees by using a unit coordinate. The prime over \(3\) is unique.
In particular \(\sigma\) preserves the valuation, and the
representative in \eqref{c7:raw} is always admissible.
For a chord triple \((U_0,V_0,W_0)\) with \(W_0\ne0\) and
\(3\nmid U_0\), we only need \(3^j\mid W_0\Rightarrow3^j\mid C\).
This follows from \(\Delta A W_0=U_0 C\).
Choose \(rA+sB=1\) and put
\(l=rU_0+sV_0\). Then
\[
 l(\Delta A,\Delta B,C)=\Delta(U_0,V_0,W_0).
\]
The minors scale by \(l\sigma(l)\), and the factor
\(\Delta\sigma(\Delta)\) may be cancelled at \(3\).
This proves the transfer back to the given triple
(\LeanRef{Section6.Sept49.normalize}).

We prove \(\mathcal N_n\) for every real or exchanged point by
induction on \(n\), starting with the tautology at \(n=0\).
At the induction step, a point at infinity satisfies the assertion
at every precision. For \(3\mid C\), reduction gives
\([a:b:C]=[1:-1:0]\) modulo \(3\), proving the step to \(n=1\)
in this case. For \(n\ge1\) suppose we have \eqref{c7:model}
and \eqref{c7:new}. Then \([a:b:C]\) is the image of
\([\Delta X:\Delta Y:Z]\) under the map
\begin{equation}\label{c7:map}
 [r:s:w]\longmapsto
 [P(r^3,s^3):P(s^3,r^3):-3(r^6+r^3s^3+s^6)rsw].
\end{equation}
Indeed, multiplying the three output coordinates by \(eu^3\)
gives \(\Delta^8(a,b,C)\). The factor \(\Delta\) is a local unit
and \(l=r-s\) is a local unit at the input, since \(3\nmid x-y\).
If the input \(\mathbf v\) satisfies \(\mathcal N_n\), then
\(l\sigma(\mathbf v)\equiv\sigma(l)\mathbf v\pmod{3^n}\).
Cubing either of the first two congruences gains one power of \(3\)
because \(n\ge1\). The last coordinate in \eqref{c7:map} already
has a factor \(3\). All three polynomials have degree nine, so
at precision \(n+1\) the output satisfies the same relation with
\(l^9\) in place of \(l\). Cancelling local units gives the desired
minors (\LeanRef{Section6.Sept49.improve}). This proves
\(\mathcal N_{n+1}\) by induction for all points to which
\eqref{c7:new} applies. In particular this settles exchanged points
with \(3\mid C\). We next treat the real points with \(9\mid C\).

\smallskip\noindent\emph{Matching unit classes at \(3\).}
Let \(\phi(\xi)=\xi^3\), the lift of Frobenius at \(3\).
For a nonzero element \(s=U^i V^j b_1^3\), with \(b_1\in\OO_K\)
and \(i,j\in\{0,1,2\}\), set
\[
 q=-(\xi^2+2\xi^3+2\xi^4+\xi^5),\qquad
 g_s=iq+j(-1-q)\pmod3 .
\]
Then \(q^3\equiv q+1\pmod3\), and
\begin{equation}\label{c7:char}
 s^3\equiv(1+3g_s)\phi(s)\pmod9.
\end{equation}
Indeed \(U^3=(1+3q)\phi(U)\) and
\(V^3=(1+3(-1-q))\phi(V)\) by reduction modulo \(\Phi_7\).
The cube factor contributes zero to \(g_s\), by cubing
\(b_1^3\equiv\phi(b_1)\pmod3\). The relation holds even for \(3\mid b_1\).
The nine classes give distinct values in \(k\).
Indeed \(g_s^3-g_s=i-j\) and \(g_s=(i-j)q-j\) recover both
exponents (\LeanRef{Section6.Sept49Filter.char_inj}). With \(x,y,z\) as in
\eqref{c7:model} each has such a representation. Summing
\eqref{c7:char} and using \(x^3+y^3+z^3=3xyz\) gives, in \(k\),
\begin{equation}\label{c7:sum}
 xyz=g_x x^3+g_y y^3+g_z z^3 .
\end{equation}
As \(x^2+xy+y^2\equiv(x-y)^2\) is a unit at \(3\),
\(9\mid C\) implies \(3\mid c\). Rotate the triple to put
\(3\mid z\). This preserves the real condition. Then \(x=-y\ne0\)
in \(k\), and \eqref{c7:sum} gives \(g_x=g_y\). This supplies
\eqref{c7:new} and proves the step for these real points
(\LeanRef{Section6.Sept49Filter.rotate} and
\LeanRef{Section6.Sept49.deep_step}).

\smallskip\noindent\emph{The remaining residue classes.}
We use two chords. In each case the transformation has the form
\(\mathbf v'=M(\mathbf v)\mathbf v-L(\mathbf v)\mathbf q\)
where \(M,L\) are homogeneous of degrees one and two,
respectively, with integral, \(\sigma\)-fixed coefficients and
\(\sigma(\mathbf q)=\mathbf q\). In the formulas below substitution
gives
\[
 M(\mathbf v')=M(\mathbf v)^2,\qquad
 L(\mathbf v')=-M(\mathbf v)^2 L(\mathbf v),
 \qquad \mathbf v''=M(\mathbf v)^3\mathbf v .
\]
Thus when \(M(\mathbf v)\) is a local unit, \(\mathcal N_j(\mathbf v')\)
implies \(\mathcal N_j(\mathbf v)\). Indeed the quadratic map carries
the multiplier at \(\mathbf v'\) to its square at \(\mathbf v''\).

First let \(3\nmid C\). The numbers
\[
 u_0=4+\xi+\xi^2+\xi^4,\qquad v_0=7-u_0
\]
are fixed by \(\sigma\) and exchanged by \(\kappa\), with
\(u_0 v_0=14\), \(u_0^3+v_0^3=49\) and \((u_0-v_0)^2=-7\).
By \eqref{c7:local}, after interchanging \(u_0,v_0\) if necessary,
\((a,b)\equiv(v_0 C,u_0 C)\pmod3\).
The two residues are distinct and exchanged by conjugation,
so the point cannot be real
(\LeanRef{Section6.Sept49.AntiChord.choose_fixed} and
\LeanRef{Section6.Sept49.real_den}). For an exchanged point
take \(\mathbf v=(a,b,C)\), \(\mathbf q=(u_0,v_0,1)\) and
\[
 M=u_0^2 a+v_0^2 b-49C,\qquad L=u_0 a^2+v_0 b^2-49 C^2 .
\]
Expansion gives \(\mathbf v'\in E(49)\) in projective coordinates,
and the exchange condition persists, since the chord is preserved
by conjugation followed by the interchange.
Modulo \(3\), \(M\equiv C\) and \(L\equiv C^2\). Thus the first
coordinate of \(\mathbf v'\) is a unit and the last is divisible
by \(3\). The exchanged case already proved, including infinity,
gives \(\mathcal N_{n+1}(\mathbf v')\), hence
\(\mathcal N_{n+1}(\mathbf v)\)
(\LeanRef{Section6.Sept49.anti_move}).

It remains to consider a real point with \(C=3H\), \(3\nmid H\).
In \eqref{c7:model} we then have \(3\nmid c\). We claim that
\begin{equation}\label{c7:sign}
 H\equiv\pm(a-b)\pmod3 .
\end{equation}
In \(k\) the sum of the three characters is \(-1\). In fact
\(\Delta^3 xyz=49c^3\), and the character \eqref{c7:char}
is additive on products and unique at local units, with value
\((49^2-1)/3\equiv-1\pmod3\) at \(49\).
Put \(W=x-y\), \(s=z/W\) and \(G=g_x-g_y\) in \(k\).
The real condition gives \(s^{27}=s\) since \(\kappa\) acts by
the \(27\)th power on \(k\), as \(3^3\equiv-1\pmod7\). As \(x=z-W\), \(y=z+W\) in \(k\),
\eqref{c7:sum} becomes
\[
 \frac{xyz}{W^3}=s^3-s=-s^3-G,\qquad s^3+s=G .
\]
Hence \(s^9-s=G^3-G\in\F_3\), by the formula for \(g_x,g_y\).
Cubing gives \(s-s^3=G^3-G\). Since \(xyz\ne0\) in \(k\),
\(xyz=\pm W^3\), and \(c=\pm\Delta W\) there. From
\eqref{c7:model} we obtain \(H=eW^2 c\) and
\(a-b=-\Delta eW^3\) in \(k\), proving \eqref{c7:sign}
(\LeanRef{Section6.Sept49Filter.residue} and
\LeanRef{Section6.Sept49.real_res}).

Set \(T_0=a-b\), \(J=(a+b)/9\). Here \(J\) is integral and
\(T_0\) is a local unit. Our cubic and the map back to \(E(49)\) are
\[
 JT_0^2+27J^3=196H^3,\qquad
 (T_0,J,H)\longmapsto(9J+T_0,9J-T_0,6H).
\]
Choose \(r=\pm1\) with \(H\equiv-rT_0\pmod3\).
For \(\mathbf v=(T_0,J,H)\) take the chord through
\(\mathbf q=(13,r,r)\) with
\[
 \begin{aligned}
 M&=26rT_0+250J-588H,\\
 L&=26T_0J+rT_0^2+81rJ^2-588rH^2 .
 \end{aligned}
\]
These are the mixed coefficients of the auxiliary cubic, and
\(\mathbf v'=(T_0',J',H')\) is again a real point on it.
Modulo \(3\) we get \(J\equiv-rT_0\), \(M\equiv rT_0\),
\(L\equiv-rT_0^2\), hence \(3\nmid T_0'\) and \(3\mid H'\).
The image of \(\mathbf v'\) on \(E(49)\) has denominator divisible
by \(9\) and first coordinate a local unit. The preceding real
case supplies \(\mathcal N_{n+1}\) for that image if \(H'\ne0\).
If \(H'=0\), then \(J'((T_0')^2+27(J')^2)=0\) forces \(J'=0\)
since the second factor is a local unit. All minors then vanish.

To recover the precision on the auxiliary cubic, divide by \(T_0'\)
and put \(h=H'/T_0'\), \(j=J'/T_0'\). Taking the difference of
the first two image coordinates gives \(2T_0'\). Thus
\(\sigma(h)\equiv h\pmod{3^n}\) from the last coordinate \(6H'\).
The equation \(j+27j^3=196h^3\) then gives
\(\sigma(j)\equiv j\pmod{3^n}\), since the coefficient of
\(\sigma(j)-j\) after subtraction is \(1\) modulo \(3\).
This proves \(\mathcal N_n(\mathbf v')\), hence
\(\mathcal N_n(\mathbf v)\) by the chord identity. The map back
gains one power of \(3\), because after dividing by \(T_0\) its
variable terms are \(9J/T_0\) and \(6H/T_0\). The resulting
triple is \(2(a,b,C)\), and \(2\) is a local unit.
These are \LeanRef{Section6.Sept49.move_precision},
\LeanRef{Section6.Sept49.move_weak} and
\LeanRef{Section6.Sept49.real_move}. This completes the induction.

Each minor is divisible by every power of \(3\), hence vanishes.
This proves that \(\sigma\) fixes all real and exchanged affine
points on \(E(49)\) (\LeanRef{Section6.Sept49.real_fixed} and
\LeanRef{Section6.Sept49.anti_fixed}).

\smallskip\noindent\emph{Passage to arbitrary points.}
Use the Mordell curve
\[
 W:\quad Y^2=X^3-1037232,\qquad
 X=\frac{588}{a+b},\qquad Y=\frac{1764(a-b)}{a+b}
\]
for \(a^3+b^3=49\). Conversely, for \(X\ne0\) set
\[
              a=\frac{1764+Y}{6X},\qquad b=\frac{1764-Y}{6X}.
\]
Substitution verifies both formulas. The identity of \(W\)
is fixed by \(\sigma\). If a finite point \(P\) satisfies
\(\kappa P=\pm P\), then \(\bar X=X\) and \(\bar Y=\pm Y\).
For \(X\ne0\) the inverse formulas therefore give a real or
exchanged pair. The result just proved fixes \(a,b\), hence \(X\).
For \(X=0\), \(X\) is fixed directly. In either case \(\sigma\)
fixes \(Y^2\) and hence \(Y\), since \(\sigma^3=1\).

For arbitrary \(P\in W(K)\) apply this conclusion to
\(P+\kappa P\) and \(P-\kappa P\). Addition gives
\(2(\sigma P-P)=0\). A nonidentity point of order two would have
\(Y=0\), so \(X\) would be an integral cube root of \(1037232\).
At \(\xi\mapsto4\) modulo \(43\) this is impossible since
\(1037232^{14}\equiv6\pmod{43}\).
Thus \(\sigma P=P\), and the inverse formulas prove the claim
for every affine point of \(E(49)\)
(\LeanRef{Section6.Sept49General.of_two} and
\LeanRef{Section6.fixed_forty_nine}).
\end{proof}

\subsection{Recovering the primitive pair}

\begin{proof}[Proof of Proposition~\ref{prop:cubic}]
Use $\beta,h$ and, when $p=7$, $d$ from Lemma~\ref{lem:cubunits}.

\smallskip\noindent\emph{The first class at $p=5$.}
For $h=0$ let $B=\xi^4\beta$. Then
\[
 B^3=\frac{\xi^2(x+\xi y)}{5^e},\qquad
 \bar B^3=\frac{\xi^3(x+\xi^4 y)}{5^e},\qquad
 (\sigma B)^3=\frac{\xi^4(x+\xi^2 y)}{5^e}.
\]
It follows that $B^3+(\sigma B)^3=\theta\bar B^3$.
By Lemma~\ref{lem:cubgroups}(1) and the chord calculation,
$(B/\bar B,\sigma B/\bar B)$ is exchanged. Thus
$\bar B^2=B\,\sigma B$. Cubing and substituting gives
\[
  0=(x+\xi^4y)^2-(x+\xi y)(x+\xi^2y)=xy(2\xi^4-\xi-\xi^2).
\]
Since $xy\ne0$, squaring $2\xi^4=\xi+\xi^2$ would give
$(\xi-\xi^2)^2=0$. This excludes the class
(\LeanRef{Section6.no_cube_five_zero}).

\smallskip\noindent\emph{A coordinate formula for the other classes.}
Suppose $uA^3+(1-u)B^3=C^3$ with $ABC\ne0$, where $u\in K$
is not a cube. If $AC=B^2$, multiplication by $A^3$ gives
\[
                     (A^3-B^3)(uA^3+B^3)=0 .
\]
The second factor cannot vanish, since $(-B/A)^3\ne u$.
Thus $A=B=C$ by injectivity of cubing. Otherwise set
\[
 f=\frac{-C^2-uAB}{AC-B^2},\qquad
 g=\frac{uA^2+BC}{AC-B^2}.
\]
Expansion gives
\begin{equation}\label{eq:cubic-ratios}
 \begin{aligned}
 f^3+g^3&=u(u-1),& fA+gB+C&=0,\\
 fB+gC&=uA,& fC+gA&=(1-u)B.
 \end{aligned}
\end{equation}
For the first identity, clearing denominators gives the original
cubic times $C^3+3uABC+u^2A^3-uB^3$.
Eliminating $C$ from the first two linear relations gives
\[
                   A(fg+u)=B(f-g^2).
\]
Here $fg+u=0$ would force $f=g^2$, hence $(-g)^3=u$.
In particular, if $u$ is real and $(qf,qg)$ is a real point
for some $q\in F^\times$, then $A/B$ is real.

\smallskip\noindent\emph{The second class at $p=5$.}
For $h=1$, put $\varphi=1+\xi+\xi^{-1}$, so that
$\varphi^2=\varphi+1$ and $(1+\xi^2)\varphi=\xi$.
Using the formula for $\beta^3$ and its two conjugates gives
\[
    \varphi^2\beta^3-\varphi\bar\beta^3=(\sigma\beta)^3.
\]
Take $(A,B,C)=(\beta,\bar\beta,\sigma\beta)$ and $u=\varphi^2$.
At $\xi\mapsto2$ modulo $31$ we have $\varphi\mapsto19$
and $19^{10}=25$. Thus $\varphi$ is not a cube, since a cube
root would be integral. The same holds for $\varphi^2$.
Off $AC=B^2$, \eqref{eq:cubic-ratios} gives
$(f/\varphi,g/\varphi)\in E(1)$, a real point.
In the coordinates $r=f/\varphi$, $s=g/\varphi$ the inverse
ratio is $(r-\varphi s^2)/(\varphi(rs+1))$.
In all cases $\beta/\bar\beta$ is real, so $\bar\beta=\pm\beta$.
Comparing $x+\xi y=5^e(1+\xi)\beta^3$ with
$\xi x+y=5^e(1+\xi)\bar\beta^3$ yields $x=\pm y$.
See \LeanRef{Section6.cube_real_one_of_fermat} and
\LeanRef{Section6.cube_five_one_of_fermat}.

\smallskip\noindent\emph{Two classes at $p=7$ leading to $E(7)$.}
Let $t=\xi+\xi^{-1}$. The following two substitutions give
$(t+1)A^3-B^3=tC^3$.
\[
 \begin{array}{cc|l|l}
 e&h& d\beta^3 &(A,B,C)\\ \hline
 0&1&(x+\xi y)/(1+\xi)&(\beta,\bar\beta,\sigma\beta)\\
 1&0&(x+\xi y)/(1-\xi)&(\sigma\beta,\beta,\sigma^2\beta)
 \end{array}
\]
For instance, in the second row use the three fractions with
$\xi,\xi^2,\xi^4$ and clear denominators by $\xi(1-\xi^4)$.
The two identities are \LeanRef{Section6.seven_diagonal_plus}
and \LeanRef{Section6.seven_diagonal_minus}.
Now set
\[
 u=(t+1)/t=t^2+t-1,\qquad q=2+t-t^2.
\]
The trace equation $t^3+t^2-2t-1=0$ gives $q^3u(u-1)=7$.
At $\xi\mapsto4$ modulo $43$ the value of $u$ is $24$,
with $24^{14}=36$, so $u$ is not a cube. Thus $A/B$ is real
by the coordinate formula and Lemma~\ref{lem:cubgroups}(2)
applied to $(qf,qg)$ when $AC\ne B^2$
(\LeanRef{Section6.seven_real_ratio}).
In the first row we get $\bar\beta=\pm\beta$ as before.
In the second, cubing the reality relation for $\sigma\beta/\beta$
and clearing denominators gives
\[
       (\xi^2x+y)(x+\xi y)=(x+\xi^2y)(\xi x+y).
\]
The difference is $\xi(\xi-1)(x^2-y^2)$. Both rows give
$|x|=|y|$ (\LeanRef{Section6.cube_seven_diagonal}).

\smallskip\noindent\emph{The cyclic class at $p=7$.}
Here $e=h=0$. Put $\nu=\xi^3$, $t=\nu+\nu^{-1}$ and
$X=\xi\beta$, $Y=\bar X$, $Z=\sigma X$. Then
$dX^3=x\nu+y\nu^{-1}$ and substitution gives
\[
                tX^3-(t+1)Y^3=t(t+1)Z^3 .
\]
Set
\[
 \begin{aligned}
 (A,B,C)&=(X/\xi,Y\xi,Z/\xi^2),&
 u&=\frac{\xi^4}{t+1}=-(\xi^3+\xi^5),\\
 D&=-3+t+2t^2,& Q&=7\xi^4/D .
 \end{aligned}
\]
Using $(t+1)u=\xi^4$ and $t(1-u)\xi^2=-1$ gives
$uA^3+(1-u)B^3=C^3$. Reduction by $\Phi_7(\xi)$ yields
\[
 \sigma u=(u-1)/u,\qquad \xi^5u(u-1)=D-1,\qquad D^3=7(D-1).
\]
In particular $D\ne0$ and $Q^3u(u-1)=49$.
Reduction at $\xi\mapsto21$ modulo $43$ gives
$u\mapsto23$ and $23^{14}=36$. Thus $u$ is not a cube.
These are the coefficient calculations of
\LeanRef{Section6.seven_cyclic_coeff} and
\LeanRef{Section6.seven_cyclic_equation}.

We prove the single equality $(\sigma A)C=B\,\sigma B$.
For $AC=B^2$ it follows from $A=B=C$ as above.
Otherwise \eqref{eq:cubic-ratios} gives $(Qf,Qg)\in E(49)$.
Cubing shows that $\sigma Q=-uQ$ by injectivity, so
Lemma~\ref{lem:cubgroups}(2) gives
\[
                    f=-u\,\sigma f,\qquad g=-u\,\sigma g .
\]
Write $(L,M,N)=(\sigma A,\sigma B,\sigma C)$.
Conjugating the last and the first linear relations of
\eqref{eq:cubic-ratios} by $\sigma$ gives
\[
                 fN+gL+M=0,\qquad fL+gM=uN .
\]
These are the first two linear relations with $(A,B,C)$
replaced by $(N,L,M)$. Eliminating the first coordinate gives
\[
 (f^2+ug)B+(fg+u)C=0,\qquad
 (f^2+ug)L+(fg+u)M=0.
\]
If $f^2+ug=0$, the first equation forces $fg+u=0$ since $C\ne0$.
Then $f^3=u^2$, so $(f^2/u)^3=u$, which is impossible.
It follows that $LC=BM$. This calculation requires
no division by $NM-L^2$ (\LeanRef{Section6.SevenCyclicMap.recover}).
Undoing the scaling and using $\xi^7=1$ gives
$(\sigma X)Z=Y\,\sigma Y$, as in
\LeanRef{Section6.seven_fixed_of_fermat}.
Cubing and multiplying by $d^2$ now gives
\[
 0=(x\nu^2+y\nu^{-2})^2
       -(x\nu^{-1}+y\nu)(x\nu^{-2}+y\nu^2)
   =xy(2-t).
\]
This contradicts $xy\ne0$ and $\nu\ne1$
(\LeanRef{Section6.cube_seven_zero}).

In all remaining cases $|x|=|y|$. Since $x+y\ne0$ and
$\gcd(x,y)=1$, we have $x=y=\pm1$. Then $1=p^e z^3$
gives $e=0$ and $z=1$. The two conclusions are
\LeanRef{Section6.trivial_five_cube} and
\LeanRef{Section6.trivial_seven_cube}. Clearing the nonzero
denominator in the displayed equation of the proposition gives
the integral form used in these two results, as recorded in
\LeanRef{Aligned.proposition6_1}.
\end{proof}

\section{The Eisenstein case and even exponents at the prime five}\label{sec:quintic-even}

\subsection{The Eisenstein case}
Let \(\omega^2+\omega+1=0\) and \(\pi=1-\omega\). The norm
\(N(x+y\omega)=x^2-xy+y^2=F_3(x,y)\) makes \(\Z[\omega]\)
Euclidean. Indeed, to divide \(\alpha\) by \(\beta\ne0\), round the
two coordinates of \(\alpha\bar\beta/N(\beta)\) to nearest integers.
The error has norm at most \(3/4\), so the remainder has norm less
than \(N(\beta)\). Solving \(N(\eta)=1\) gives the six units of
Theorem~\ref{thm:main}(1).

Multiplication by \(\pi\) sends \((a,b)\) to \((a+b,2b-a)\).
Thus \(\pi\mid x+y\omega\) exactly when \(3\mid x+y\).
Write \(x+y\omega=\pi^\epsilon\alpha\) using \eqref{eq:eps}.
When \(\epsilon=1\), put \(b=(x+y)/3\), so
\(\alpha=(x-b)+b\omega\) and \(3\nmid x\). In either case
\(\alpha\) has coprime coefficients whose sum is prime to \(3\).
For any such element \(\beta=a+b\omega\), the ideal
\((\beta,\bar\beta)\) contains \(b(\omega-\bar\omega)\) and
\(a(\omega-\bar\omega)\), hence contains \(\omega-\bar\omega\).
It therefore contains \(\pi\), an associate of this difference,
and also \(3\) and \(a+b=\beta+b\pi\). Thus it is the unit ideal.

Now \(\alpha\bar\alpha=z^n\) is a product of coprime factors.
Unique factorization gives \(\alpha=\eta(a+b\omega)^n\).
The divisor \(a+b\omega\) inherits both coefficient conditions,
and taking norms gives \(|z|=a^2-ab+b^2\), with \(z>0\)
when \(n\) is odd. Conversely, put \(\beta=a+b\omega\) with
the stated conditions. An integer dividing both coefficients of
\(\eta\pi^\epsilon\beta^n\) divides both
\(\pi^\epsilon\beta^n\) and \(\pi^\epsilon\bar\beta^n\),
since \(\pi\) and \(\bar\pi\) are associates. By coprimality it
divides \(\pi^\epsilon\), whose first coefficient is \(1\).
The coefficients are therefore primitive, and the norm gives
\eqref{eq:main} with the prescribed signs. Discarding just the
outputs with \(xy(x+y)=0\) proves \LeanRef{three_iff}.
In particular \(|z|=1\) is allowed here, as in
\((x,y,z,\epsilon)=(2,1,1,1)\) for every \(n>1\).

\subsection{The two quartics at index five}
Set \(S=x+y\) and \(D=x-y\). We have
\begin{equation}\label{eq:quintic-sym}
 16F_5(x,y)=S^4+10S^2D^2+5D^4 .
\end{equation}
If \(D=0\), primitivity gives \(x=y=\pm1\) and \(F_5=1\).
For \(D\ne0\) and \(F_5(x,y)=5^\epsilon Z^2\) we obtain
\[
 \begin{array}{c|c|c|l}
 \epsilon&r&w&w^2\\ \hline
 0&D/S&4Z/S^2&1+10r^2+5r^4\\
 1&S/(5D)&4Z/D^2&1+50r^2+125r^4 .
 \end{array}
\]
For \(w^2=1+Ar^2+Br^4\), the two changes of coordinates are
\begin{equation}\label{eq:quartic-to-ec}
 U=\frac{w+1}{2r^2}+\frac A4,\qquad V=\frac Ur,\qquad
 r=\frac UV,\qquad w=(2U-A/2)r^2-1 .
\end{equation}
Indeed, \(16U=r^2(16U^2-8AU+A^2-4B)\), so \(r\ne0\)
and \(A^2\ne4B\) imply \(UV\ne0\). This identity gives
\(V^2=U^3-\tfrac A2U^2+\tfrac{A^2-4B}{16}U\), and reversing
the calculation gives the quartic whenever \(V\ne0\).
The two curves in the order of the table are
\[
 E_0:\ V^2=U^3-5U^2+5U,\qquad
 E_1:\ V^2=U^3-25U^2+125U .
\]
The two lifts are \LeanRef{IsSolution.to_E0} and
\LeanRef{IsSolution.to_E1}.

\begin{lemma}\label{lem:quintic-mw}
Let \(P=(5,5)\) on \(E_0\), and let \(T=(0,0)\) on either curve.
Then \(E_0(\Q)=\Z P\oplus\langle T\rangle\) and
\(E_1(\Q)=\langle T\rangle\).
\end{lemma}
\begin{proof}
We use the two-isogeny descent of \cite[Chap.~III]{SilvermanTate2015}
and give the lifts explicitly. Write
\[
 E:\ V^2=U(U^2-cU+d),\qquad
 E':\ v^2=u(u^2+2cu+d)
\]
for \((c,d)=(5,5)\) or \((25,125)\). In both cases \(c^2=5d\),
so \(c^2-4d=d\). On either curve, for any nonzero abscissa \(a/b\)
in lowest terms, clearing denominators gives an integer square
\[
 ab(a^2+C ab+db^2),\qquad C=-c\ \text{or}\ 2c .
\]
The gcd of the two factors \(ab\) and \(a^2+Cab+db^2\)
divides \(d\), since \(a,b\) are coprime. Dividing both factors
by that gcd shows that the square class of \(a/b\) is represented
by a signed divisor of \(d\), hence by one of \(\pm1,\pm5\).
This is \LeanRef{Quintic.squareClass_of_abscissa}.
Translation by \(T\) sends \((U,V)\) to
\((d/U,-dV/U^2)\), and likewise on \(E'\). Every nonzero
abscissa on \(E\) is positive. After translation if necessary
we may therefore take \(U=s^2\ne0\).

\paragraph{Two successive lifts.}
Put \(u=2U-c+2V/s,\ v=2su\). Substitution gives
\[
 u^2+2cu+d=4Uu,\qquad v^2=u(u^2+2cu+d).
\]
In particular \(u\ne0\), and replacing \((u,v)\) by
\((d/u,dv/u^2)\) preserves both identities. If \(u\) or \(d/u\)
is a square, make this replacement as needed and write
\(u=f^2\). Put \(t=(u+c+v/f)/2\) and \(w=ft\). Then
\[
 t^2-ct+d=ut,\qquad w^2=t(t^2-ct+d).
\]
Here \(t\ne0\) and \(ut\ne0\). Since \((u+c)t=t^2+d\),
\((t^2-d)^2=(u^2+2cu+d)t^2\). The duplication formula gives
\begin{equation}\label{eq:quintic-double}
 U\bigl(2(t,w)\bigr)
 =\frac{(t^2-d)^2}{4t(t^2-ct+d)}=U .
\end{equation}
The sign of \(w\) can be chosen to give the required double.

\paragraph{Descent on \(E_1\).}
For \(d=125\) no negative class occurs on \(E'\).
Indeed, inversion \(u\mapsto125/u\) interchanges the two
negative classes, so it suffices to eliminate \(u=-(M/e)^2\)
with \(\gcd(M,e)=1\). Clearing denominators gives
\[
 N^2=-M^4+50M^2e^2-125e^4 .
\]
The square residues modulo \(32\) are \(0,1,4,9,16,17,25\).
Substituting these for \(M^2,e^2\) gives a square residue
only when both are even. This proves \LeanRef{Quintic.dualSign}.
Thus the two lifts apply to every point of \(E_1\) with nonzero
abscissa, up to translation by \(T\).

For \(t\ne0\) put \(\delta(t)=|v_2(t)|\). Inversion by \(125\)
preserves \(\delta\). Write \(t=a/b\) in lowest terms.
The factor \(a^2-25ab+125b^2\) is odd. If \(a,b\) have
opposite parity, \(a^2-125b^2\) is odd and the valuation of
the fraction in \eqref{eq:quintic-double} is \(-2-\delta(t)\).
If both are odd, \(a^2-125b^2\equiv4\bmod8\), and the valuation
of the fraction is \(2\). In either case its absolute valuation
is strictly larger than \(\delta(t)\), as in
\LeanRef{Quintic.depth_double}. Starting from a nonzero abscissa
of least \(\delta\), the two lifts would give one of smaller
\(\delta\). This leaves just \(O,T\) on \(E_1\), proving
\LeanRef{E1_rational_points}.

\paragraph{Descent modulo doubles on \(E_0\).}
Suppose \(U=s^2>5/2\). The dual equation
\(u^2+5=(4U-10)u\) gives \(u>0\), so that \(u\) or \(5/u\)
is a square. The two lifts give a rational half by
\LeanRef{Fourth.halve_large}.
If \(0<U=s^2\le5/2\), the inequality \(U^2-5U+5\ge0\)
forces \(U<3/2\). The points with \(U=1\) are \(\pm(P+T)\),
where \(P+T=(1,-1)\). Otherwise translation by \(P+T\) gives
the new abscissa
\[
 \left(\frac{V+1}{U-1}\right)^2+4-U
 =\left(\frac{U+V}{s(U-1)}\right)^2>\frac52 .
\]
Thus the translate has a rational half. Accounting for the
initial translation by \(T\) and including \(O,T\), we have proved
\begin{equation}\label{eq:quintic-weak}
 Q\ \text{or}\ Q+P\ \text{belongs to}\ 2E_0(\Q)+\langle T\rangle
 \qquad(Q\in E_0(\Q)).
\end{equation}
This is \LeanRef{Fourth.weak_descent}.

\paragraph{Infinite order and the height comparison.}
For \(U(Q)=a/b\) in lowest terms with \(b>0\), the duplication
formula on \(E_0\), away from \(O,T\), reads
\[
 U(2Q)=\frac{(a^2-5b^2)^2}{4ab(a^2-5ab+5b^2)} .
\]
In fact \(T\) is the only affine rational point with \(V=0\),
since the other roots would require \(\sqrt5\in\Q\).
We have \(2P=(4,-2)\) and \(U(4P)=121/16\).
When \(b\) is even, \(a\) and both quadratic factors in the
fraction are odd. Thus the denominator of \(U(2^j\cdot4P)\)
has exact \(2\)-adic order \(4+2j\). These distinct multiples
prove \LeanRef{E0_P_nontorsion}.

Write \(H(a/b)=\max\{|a|,b\}\) and
\(h(Q)=\log H(U(Q))\), with \(h(O)=0\).
The gcd of the displayed numerator and denominator divides \(100\).
Indeed, \(5\) occurs at most once in \(a^2-5b^2\). After
removing that factor if present, the remaining integer is coprime
to \(ab\) and to \(a-2b\), since
\((a-2b)(a+2b)\equiv b^2\bmod (a^2-5b^2)\).
It is therefore coprime to
\(a^2-5ab+5b^2=(a^2-5b^2)-5b(a-2b)\).
This leaves only the factors \(5^2\) and \(4\) in the gcd.

With \(H=H(a/b)\), the larger absolute unreduced entry lies
between \(H^4/16\) and \(44H^4\). The upper bound follows by
the triangle inequality. For \(a\le2b\) or \(a\ge3b\) use
\(|a^2-5b^2|\ge H^2/4\), since \(a\ge0\). For \(2b\le a\le3b\)
use \(|a^2-5ab+5b^2|\ge b^2\) and \(H\le3b\).
Including \(O,T\) separately, we have
\[
 4h(Q)-\log1600\le h(2Q)\le4h(Q)+\log44 .
\]
Thus \(4^{-j}(h(2^jQ)-\tfrac13\log1600)\) is nondecreasing
and bounded above by \(h(Q)+\tfrac13\log44\). Shifting the index
in its supremum \(\widehat h(Q)\) gives
\(\widehat h(2Q)=4\widehat h(Q)\), and
\begin{equation}\label{eq:quintic-ell-height}
 h(Q)-\tfrac13\log1600\le\widehat h(Q)
 \le h(Q)+\tfrac13\log44 .
\end{equation}
The standard approximate parallelogram law for the logarithmic
abscissa height bounds
\(h(Q+R)+h(Q-R)-2h(Q)-2h(R)\) in absolute value by a constant
independent of \(Q,R\). By \eqref{eq:quintic-ell-height} the same
defect for \(\widehat h\) is bounded. Doubling both arguments multiplies
it by four, so it vanishes. Thus
\[
 \widehat h(Q+R)+\widehat h(Q-R)=2\widehat h(Q)+2\widehat h(R).
\]
Induction gives \(\widehat h(mQ)=m^2\widehat h(Q)\), and
\(2(Q+T)=2Q\) gives invariance under translation by \(T\).
For the canonical height properties see
\cite[Thm.~VIII.9.3]{SilvermanAEC}. Our normalization uses the
full logarithmic abscissa height. The construction is
\LeanRef{Fourth.height_exists}.

The abscissa of \(8P\) is \(A/48330304\) with \(A=178516321\)
in lowest terms. Applying \eqref{eq:quintic-ell-height} there
and dividing by \(64\) yields
\[
 0.258<\widehat h(P)<0.317 .
\]
For rational checks of the endpoints use
\(2^{143}1600^2\le A^6\) and \(A^{12}44^4\le2^{351}\)
with the bounds on \(\log2\) from Section~\ref{sec:rational}.
See \LeanRef{Fourth.HeightComparison.generator}.

\paragraph{Generation by \(P,T\).}
Suppose that \(W=\Z P+\langle T\rangle\) is proper, and choose
\(Q\) of least \(\widehat h\) outside \(W\). Such a minimum exists
by \eqref{eq:quintic-ell-height}, since a bound on \(h\) leaves
only finitely many reduced fractions and hence finitely many points.
If \(A\notin W\) is \(2R\) or \(2R+T\), then \(R\notin W\) and
\(\widehat h(A)=4\widehat h(R)\ge4\widehat h(Q)\).
For \(A=Q\) this would give \(3\widehat h(Q)\le0\).
In the other case of \eqref{eq:quintic-weak}, both \(Q+P\)
and \(Q-P=(Q+P)-2P\) have this form and lie outside \(W\), so
\[
 8\widehat h(Q)\le\widehat h(Q+P)+\widehat h(Q-P)
 =2\widehat h(Q)+2\widehat h(P).
\]
Either way \(3\widehat h(Q)\le\widehat h(P)\), whence
\[
 3h(Q)\le\widehat h(P)+\log1600<0.317+\log1600<3\log13 .
\]
For the last strict inequality apply \(\log u\le u-1\) at
\(u=1600^{11}2^5/13^{33}\) and use \(\log2>0.6931471803\),
as in \LeanRef{Fourth.log_thirteen_cutoff}.

Thus \(U(Q)=a/b\) with \(1\le a,b\le12\). For each coprime pair
in this range test whether \(t=ab(a^2-5ab+5b^2)\) is nonnegative
and \(\lfloor\sqrt t\rfloor^2=t\). These tests are necessary since
\(t=(b^2V)^2\). The surviving abscissas and representatives are
\[
 \begin{array}{c|ccccc}
 U&1&4&5&5/4&1/9\\ \hline
 Q\ \text{up to sign}&P+T&2P&P&2P+T&3P+T .
 \end{array}
\]
This is \LeanRef{Quintic.small_height_points}. Every representative
belongs to \(W\), a contradiction. This proves generation
(\LeanRef{Fourth.generated_E0}). Doubling two expressions
\(kP+bT\), \(k\in\Z\), \(b\in\{0,1\}\), for the same point gives
equal \(k\)'s by the infinite order of \(P\). Since \(T\ne O\),
the two \(b\)'s agree as well (\LeanRef{Fourth.E0_decomposition}).
\end{proof}

\subsection{The primitive square family}
The twisted quartic would give a point on \(E_1\) with \(UV\ne0\),
contrary to Lemma~\ref{lem:quintic-mw}. This eliminates the twist
for every even exponent by reduction to a square
(\LeanRef{noTwistedSquare_five} and \LeanRef{no_twisted_even_five}).

In the untwisted case a nondiagonal solution lifts to an affine
point \(Q\) on \(E_0\) with \(UV\ne0\). Write
\[
 r(Q)=U/V,\qquad w(Q)=(2U-5)r(Q)^2-1 .
\]
Both negation and translation by \(T\) change \(r\) to \(-r\).
By the quartic they preserve \(|w|\), as in
\LeanRef{Fourth.Related.ordinate_abs}. We may therefore use
\(mP=(U_m,V_m)\) with \(m\ge0\) as a representative. The index
\(0\) would give \(O\) or \(T\). The index \(1\) gives
\(|r|=1\), hence \(xy=0\). We are left with \(m\ge2\).

Conversely, for every such \(m\), the point \(mP\) is affine
with \(U_mV_m\ne0\), since \(2mP\ne O\). If
\(|r_m|=|U_m/V_m|=1\), then
\[
 0=V_m^2-U_m^2=U_m(U_m-1)(U_m-5).
\]
The points above \(1,5\) double to \(\pm2P\), impossible for
\(m\ge2\) by the infinite order of \(P\)
(\LeanRef{Quintic.double_of_ratio_sq_one}).
For \(r_m=a/b\) in lowest terms with \(b>0\), put
\[
 g=\gcd(b+a,b-a),\qquad (x,y)=((b+a)/g,(b-a)/g).
\]
This primitive pair has \(S>0\), \(D/S=r_m\), \(xy\ne0\)
and \(D\ne0\). By \eqref{eq:quintic-sym} and the inverse map,
\((S^2 w(mP)/4)^2=F_5(x,y)\), so the rational square root
is an integer. Finally two primitive pairs with the same
\(|D/S|\) agree up to the stated symmetries. Indeed, after
interchange their ratios agree, and cross multiplication gives
\(xy'=x'y\). Primitivity then leaves only a simultaneous sign.
This proves the parametrization and its validity at every index,
as in \LeanRef{five_square_iff} and \LeanRef{quinticFamily_total}.

\paragraph{Infinitely many positive pairs.}
For any integer \(N\ge0\) put \(m=2(N+2)\) and
\((t,w)=(N+2)P\). In \eqref{eq:quintic-double} we have
\[
 (t^2-5)^2-\tfrac72\cdot4t(t^2-5t+5)
 =(t^2-7t+5)^2+t^2 .
\]
The denominator is \(4w^2>0\), so \(U_m\ge7/2\).
Equality \(U_m=5\) would give \(mP=\pm P\).
If \(U_m<5\), choose \((5,\nu)=\pm P\) with
\(|V_m-\nu|\ge5\). The chord slope \(\lambda\) satisfies
\(\lambda^2\ge25/(3/2)^2>10\), so the sum has abscissa
\(\lambda^2-U_m>5\). Thus for some \(j\in\{m-1,m,m+1\}\)
we have \(U_j>5\), proving \LeanRef{large_positive_multiples}.
Now \(V_j^2-U_j^2=U_j(U_j-1)(U_j-5)>0\), so \(|r_j|<1\)
and the constructed \(x,y\) are both positive.
Each ordered pair fixes \(r_j\) and permits at most two
values of \(w(jP)\). Each such value determines the point
by \eqref{eq:quartic-to-ec} and hence the index by the infinite
order of \(P\). As the indices are unbounded, the pairs form
an infinite set (\LeanRef{Fourth.fiber_finite} and
\LeanRef{positivePairs_infinite}).

\subsection{Fourth powers}
Suppose \(F_5(x,y)=z^4\) with \(|x|\ne|y|\). Write
\(X=\max\{|x|,|y|\}\). Proposition~\ref{prop:small-field-height}
gives \(\log X<400\) (\LeanRef{Section5.fourth_height}).
For the lift \(Q\) obtained with \(Z=z^2\) we have
\[
 w(Q)=(2z/S)^2,\qquad
 U(Q)=\frac{4z^2+S^2+5D^2}{2D^2}.
\]
Since \(z^4\le5X^4\), we have \(4z^2\le10X^2\). Together with
\(S^2,D^2\le4X^2\) this gives \(H(U(Q))\le34X^2\).
Write \(Q=\pm mP\) or \(\pm mP+T\), \(m\ge2\). Applying
\eqref{eq:quintic-ell-height} to the lift itself gives
\[
 \begin{aligned}
 0.258m^2&<m^2\widehat h(P)=\widehat h(Q)
 \le h(Q)+\tfrac13\log44\\
 &<800+\log34+\tfrac13\log44
 \le808<0.258\cdot56^2 .
 \end{aligned}
\]
Hence \(m\le55\) by \LeanRef{Fourth.index_le_55}.

Starting with \((U_2,V_2)=(4,-2)\), add \(P\) at each step by
the rational formulas
\[
 L_m=\frac{5-V_m}{5-U_m},\qquad
 U_{m+1}=L_m^2-U_m,\qquad V_{m+1}=L_m(5-U_{m+1})-5 .
\]
At each \(m=2,\ldots,55\) check \(U_m\ne5,\ V_m\ne0\), reduce
\(w_m=(2U_m-5)(U_m/V_m)^2-1\) to lowest terms and take the
absolute numerator \(t_m\). The first value is \(t_2=11\).
For all \(54\) indices the checks give
\(\lfloor\sqrt{t_m}\rfloor^2\ne t_m\)
(\LeanRef{Fourth.verified}). A rational square up to sign has
square absolute numerator, so this rules out \(w_m=\pm(2z/S)^2\)
by \LeanRef{Fourth.no_signed_square}, contrary to
\(|w_m|=|w(Q)|\). Thus the bounded fourth-power test
\LeanRef{four_dvd_bounded_five}, together with the height bound
and reduction of the exponent, proves triviality whenever
\(4\mid n\) at \(p=5\) (\LeanRef{Section5.trivial_four_dvd}).

\section{Residue tests and reconstruction at indices seven and eleven}
\label{sec:small-sieves}

\begin{proposition}\label{prop:seven-eleven}
For \((p,q)=(11,3)\), and for \(p=7\) and every prime \(q\ge5\),
all solutions of \eqref{eq:main} with \(n=q\) are trivial.
\end{proposition}

\begin{proof}
Suppose \(|x|\ne|y|\). By \eqref{eq:rational-odd} and the bounds
in Section~\ref{sec:rational}, the cube at index eleven has
\(X<162000\). At index seven Proposition~\ref{prop:small-field-height}
gives \(X<330000\) and \(q\le23\).

\paragraph{Three finite residue tests.}
For the first three exponent pairs we use the integer identity
\eqref{eq:power-mask}. In each row of the table, take all primes
\(\ell\equiv1\bmod q\) in the indicated closed interval.
The two columns correspond to the factors \(c=1,p\).
\[
\begin{array}{ccrcc}
\toprule
p&q&\text{strict bound on }X&c=1&c=p\\
\midrule
11&3&162000 &[7,223]&[7,223]\\
 7&5&330000 &[11,331]&[11,401]\\
 7&7&330000 &[29,617]&[29,491]\\
\bottomrule
\end{array}
\]
For each \(X\) and each sign \(x=\pm X\), start with the bits of
\(2^X-1\). Intersect with the periodic rows of allowed residues
for the given sign and discard bit zero. For example, if the row
at \(x\bmod\ell\) is the \(\ell\)-bit integer \(R\), repeat it by
multiplying by
\[
 \frac{2^{\ell(\lfloor B/\ell\rfloor+1)}-1}{2^\ell-1},
\]
where \(B\) is the strict upper bound on \(X\). This copies the
row without carries and covers every \(1\le y<X\). Both signs are
needed because we have made the smaller coordinate positive.

For \((11,3)\) and \((7,5)\) all these intersections are empty
after bit zero is discarded. For \((7,7)\) some rows retain an
imprimitive pair. For instance, at \(c=1\) the pair \((86,43)\)
has \(F_7(86,43)=43^7\). In this case each exceptional row
specifies a position \(t\) with \(\gcd(X,t)>1\). Clear that bit
where it occurs and apply the same test to all the other positions.
The exceptional row lists contain \(25\) rows for \(c=1\) and
\(4\) for \(c=7\).
Equivalently, one can check the gcd of every surviving positive
position. No primitive position survives. The three exclusions are
\LeanRef{Section3.trivial_cubic_11}, \LeanRef{Section8.trivial_seven_5}
and \LeanRef{Section8.trivial_seven_7}. The gcd check is part of
\LeanRef{Section8.SevenMask.primitive_impossible}.

\paragraph{Reconstruction at index seven.}
Return to \(x=X>|y|>0\) and put \(B=330000\), \(Z=|z|\).
We treat every integer \(11\le q\le23\). Each prime divisor of
\(Z\) is \(1\bmod14\) and
\[
 29\le Z,\qquad Z^q<7B^6.
\]
The following upper bounds \(U\) are verified by
\((U+1)^q\ge7B^6\). The row \(N\) counts the candidates in
\([29,U]\) whose prime divisors are all \(1\bmod14\).
\[
\begin{array}{c|rrrrrrr}
q&11&12&13&14&15&16&17\\
\midrule
U&1221&675&409&266&183&132&99\\
N&33&20&11&8&5&5&3
\end{array}
\qquad
\begin{array}{c|rrrrrr}
q&18&19&20&21&22&23\\
\midrule
U&76&61&49&41&34&29\\
N&3&2&2&1&1&1
\end{array}
\]
To reproduce the lists take \(Z=14j+1\) and remove the multiples
of \(3,5,11,13,17,19,23,31\). The only composite left is
\(29^2=841\) at \(q=11\), since \(29\cdot43>1221\).
Thus each candidate is \(\ell^k\) for a single prime \(\ell\).

Set \(M=Z^q\). Since \(X\) is a unit modulo \(M\), there is a
unique \(0\le t<M\) with \(Xt\equiv y\bmod M\). We have
\((-t)^7\equiv1\bmod M\) and \(-t\not\equiv1\bmod\ell\),
the latter because \(\ell\nmid X+y\). Choose any \(u\) with
\(u^7\equiv1\bmod M\) and \(u\not\equiv1\bmod\ell\).
Such a root can be computed by lifting a nonidentity seventh
root modulo \(\ell\) one digit at a time, since \(7u^6\) is
invertible modulo \(\ell\). Its reduction has order seven.
If two seventh roots \(v,w\) modulo \(M\) agree modulo \(\ell\),
the second factor in
\[
 v^7-w^7=(v-w)\sum_{j=0}^6 v^{6-j}w^j
\]
reduces to \(7v^6\ne0\bmod\ell\), so \(v\equiv w\bmod M\).
Consequently the six residues
\[
 t=-u^i\bmod M,\qquad 1\le i\le6,
\]
exhaust the possibilities, as proved in
\LeanRef{Section8.IsSlope.six_powers}.

For each residue start the Euclidean algorithm at
\((a,b,D,d)=(M,t,0,1)\). While \(b>B\), replace this quadruple by
\[
 (b,a-hb,d,D-hd),\qquad h=\lfloor a/b\rfloor .
\]
At termination, \((D,a),(d,b)\) form a basis of the lattice of
pairs \((v,w)\) satisfying \(vt\equiv w\bmod M\). We have
\(a>B\ge b\ge0\) and \(Dd\le0\). If
\((X,y)=i(D,a)+j(d,b)\), then \(j\ne0\) and \(ij\le0\) since
\(0<|y|<a\). Hence \(|d|\le |X|\). In fact
\(M\ge29^{11}>2B^2\), so \(dy-Xb\), a multiple of \(M\),
has absolute value less than \(M\). Thus it is zero, so \(i=0\)
by linear independence. Primitivity forces \(j=\pm1\). Choosing
the sign that makes the first coordinate positive gives the
reconstruction in
\LeanRef{Section9.reconstruct_eq}.

For every listed base and every one of its six residues the
algorithm gives \(|d|\ge B\), contradicting \(X<B\).
For example at \(q=11,\ Z=29\) one may take
\(u=3440828276081012\). For \(i=1\) the last pair is
\((d,b)=(1624955561,283195)\). The check for one base is
\LeanRef{Section8.base_certificate}. The complete enumeration
gives \LeanRef{Section8.seven_all_ge_eleven}, and combining the
prime exponents gives \LeanRef{Section8.seven_odd_prime}.
\end{proof}

\section{Heights and reconstruction at prime index five}\label{sec:p5-odd-height}

Let \(q\ge5\) be prime. Normalize a nontrivial solution to
\[
 F_5(X,y)=5^\epsilon z^q,\qquad X>|y|>0,\qquad \gcd(X,y)=1.
\]
Then \(z>0\), \(5\nmid z\), and \(\epsilon=1\) precisely when
\(5\mid X+y\). Each prime divisor \(\ell\) of \(z\) is \(1\bmod10\),
since \(-y/X\) has order five modulo \(\ell\). In particular
\(z\equiv1\bmod10\). The size bounds
\(X^4/2\le F_5(X,y)\le5X^4\) give \(z>1\) and hence \(z\ge11\).

\subsection*{The four conjugate triples}
For a primitive fifth root \(t\) put
\[
 A=\frac{t^2(X+ty)}{(1-t)^\epsilon},\qquad
 B=\frac{t(1+t)(X+t^2y)}{(1-t)^\epsilon},\qquad
 C=\frac{-t(X+t^3y)}{(1-t)^\epsilon}.
\]
Then \(A=B+C\). Choose \(u^2=-B,\ v^2=C\), and take
\(a=v+u,\ b=v-u,\ r=a/b\) in the hexagonal comparison.
The four ratios and their inverses form an inverse-stable,
Galois-invariant set of at most eight elements, since sign changes
fix or invert the ratio. It avoids \(0,1,-1\) as \(ABC\ne0\).

Fix a prime \(\ell\) and a place over it. Write \(v_\ell(\ell)=1\).
For \(\ell\ne5\), the distinct fifth roots remain distinct modulo
the place. At most one \(X+ty\) has positive order, by primitivity.
Their product is \(5^\epsilon z^q\), so any positive order equals
\(m=qv_\ell(z)\ge q\). In particular the four factors are units
at \(2,3\). The estimate \(v_\ell(Dt)\ge0\) follows from \(t^5=1\)
for every approximate derivation \(D\) of Section~\ref{sec:cyclic}.
All the unit factors have integral first-order bounds. For a
nonunit \(X+ty\), divide the product by the other three factors
to get \(v_\ell(D(X+ty))\ge m-1\).

At \(5\), \(v_5(1-t)=1/4\), and
\((t-1)\Phi_5'(t)=5t^4\) gives \(v_5(\Phi_5'(t))=3/4\).
Applying the polynomial rule to \(\Phi_5(t)=0\) gives
\(v_5(Dt)\ge-3/4\). For \(\epsilon=0\) use
\(X+ty=X+y-y(1-t)\). For \(\epsilon=1\) write
\[
 \frac{X+ty}{1-t}=-y+\frac{X+y}{5}\frac5{1-t}.
\]
The last factor \(5/(1-t)\) is the product of the three other
conjugates of \(1-t\). Thus the normalized expression is a unit
with derivative order at least \(-3/4\) in either case. Replacing
\(t\) by \(t^2,t^3\) in the numerator only introduces the unit
ratios \((1-t^j)/(1-t)\) in the twisted case. These first-order
bounds constitute \LeanRef{Section9.jets_of_solution}.

Since \(ab=A\), the local minimum of \(v_\ell(a),v_\ell(b)\)
is zero. Indeed if \(A\) is a nonunit then \(u,v,2\) are units
and \(a-b=2u\). We can therefore take \(c_\ell=0\) in
\eqref{eq:cyclic-global}. The local estimates are as follows.
\begin{itemize}
\item If \(B\) has order \(m>0\), the root and quotient rules give
\(r-1=2u/(v-u)\) order \(m/2\) and derivative order at least
\(m/2-1\). For \(C\) of order \(m>0\) use \(r+1=2v/(v-u)\)
instead. These are respectively the short and long flags, with
\(c=m/2,\ d=m/2-1\).
\item If \(A\) has order \(m>0\), factoring \(v^2-u^2\) gives
orders \(0,m\) in some order for \(a,b\). Divide by the unit
factor to obtain the derivative bound \(m-1\) for the other.
The inactive gain can be taken to be zero since \(m/3\ge1\).
\item When all three entries are units, use the inactive bound.
At \(2\), the loss of one on square roots is offset by the
factor \(2\) in \(r-1\), giving an integral derivative.
At \(3\) the determinant valuation \(1/2\) gives gain \(-1/2\),
and at \(5\) use \(-3/4\). Elsewhere the gain is zero.
\end{itemize}
These cases are checked in \LeanRef{Section9.local_flags}.

\subsection*{Height and base bounds}
Write \(L=q\log z/4\), \(H=\log X\).
For a threshold \(Q\le q\) take the rates \(b_j\) satisfying
\[
 (1+b_j(T-1))^8<T^4\rho_j^8(1-4/Q^2)^4,\qquad
 (\rho_0^8,\rho_1^8)=(3/4,1/12).
\]
The corresponding flag gives at least \(b_jm\) for \(m\ge q\).
Both \(t\mapsto t^2\) and \(t\mapsto t^3\) permute the four roots,
so the full order occurs once for each flag at each \(\ell\mid z\).
Averaging gives total gain at least
\((b_0+b_1)L-\tfrac12\log3-\tfrac34\log5\)
(\LeanRef{Section9.sum_placeScore}).

For \(\varphi=(1+\sqrt5)/2\) let \(u_0,v_0>0\) satisfy
\[
 u_0^2=X^2+y^2+(\varphi-1)Xy,\qquad
 v_0^2=X^2+y^2-\varphi Xy.
\]
Before division by \(|1-t|^\epsilon\ge1\), the sizes of the
triples are \((u_0,\varphi v_0,v_0)\) and
\((v_0,u_0/\varphi,u_0)\). For positive \(y\),
\(u_0\le1.62X,\ v_0\le X\). For negative \(y\),
\(u_0\le1.176X,\ v_0\le1.903X\). Thus
\((|A|+|B|+|C|)/2\le3.1X\). Since \(|ab|=|A|\) and
\(|a|^2+|b|^2=2(|B|+|C|)\), concavity of \(s^{2/3}\) gives
\[
 |a|^{2/3}+|b|^{2/3}\le2((|a|+|b|)/2)^{2/3}
 \le2(3.1X)^{1/3}.
\]
Putting \(b_*=b_0+b_1\) and \(C_T=\max(0,\log12+B(T))\),
\eqref{eq:cyclic-global} now yields
\begin{equation}\label{eq:quintic-cover}
 b_*L\le\max\left(9,\log2+\frac{\log(31/10)+H}{3}\right)
       +\log3+\tfrac34\log5+C_T .
\end{equation}
Use \(H\le L+(\log2+\epsilon\log5)/4\) and the largest
threshold \(Q\le q\) in the following table. All decimals are
rational bounds. The last column is a strict upper bound on \(H\).
\[
\begin{array}{rrrrrr}
\toprule
 Q&T&b_0&b_1&\text{upper bound on } C_T&H_{\max}\\
\midrule
 5&17/4&0.25314&0.11844&1.975730&145.52\\
 7&73/20&0.28912&0.12906&1.861894&64.58\\
 11&27/8&0.31271&0.13648&1.814937&47.04\\
 13&13/4&0.31928&0.13586&1.795384&44.61\\
 17&13/4&0.32312&0.13877&1.795384&42.30\\
 23&13/4&0.32556&0.14063&1.795384&40.95\\
 31&13/4&0.32687&0.14163&1.795384&40.26\\
 61&13/4&0.32807&0.14254&1.795384&39.65\\
\bottomrule
\end{array}
\]
Indeed if \(H\ge25\), the second term in the maximum applies.
Substitute \(L\ge H-\log10/4\) and divide by \(b_*-1/3>0\).
The logarithm intervals use
\(\log t+1-t/s\le\log s\le\log t+s/t-1\) for positive \(s,t\),
taking \(t\) to be products of integral powers of \(2,3,5\).
See \LeanRef{Section9.log_interval}, \LeanRef{Section9.row_certified}
and \LeanRef{Section9.quintic_height}.

From \(11^q\le z^q\le5X^4\) we obtain \(q<67\).
The theorem \LeanRef{Section9.quintic_box}
gives \(11\le z\le Z\) for the remaining primes \(q\ge11\), with
\[
\begin{array}{c|rrrrrrrrr}
 q&11&13&17&19&23&29&31&37\text{--}59&61\\
 \hline
 Z&32000000&1050000&24000&8200&1400&310&200&85&14
\end{array}
\]
For \(q=11\) substitute \(H\le L+(\log2+\epsilon\log5)/4\)
directly into \eqref{eq:quintic-cover}, retaining \(\epsilon\).
Using \(16.474\le\log14280000\) and \(16.895\le\log21750000\)
in the two cases gives the sharper strict bounds
\[
 z<14280000\quad(\epsilon=0),\qquad z<21750000\quad(\epsilon=1)
\]
by \LeanRef{Section9.below_twistCap}.

\subsection*{Two ways to exclude a residue}
Put \(N=z^q\), \(R=\lfloor(10N)^{1/4}\rfloor\).
Both coordinates have absolute value at most \(R\).
For a prime power \(\ell^m\mid N\) take a witness \(u\) satisfying
\(u^5\equiv1\bmod\ell^m\) and \(u\not\equiv1\bmod\ell\).
The possibilities for \(y/X\) modulo \(\ell^m\) are
\(-u^i\) for \(1\le i\le4\). Indeed the four reductions exhaust
the nontrivial fifth roots in the residue field and each lift is
unique by factoring a difference of fifth powers.
For two coprime prime powers combine the choices by the Chinese
remainder theorem. Write \(M\) for the modulus used, which may
be a proper divisor of \(N\), and \(t\) for a resulting residue.
Any solution would satisfy \(Xt\equiv y\bmod M\).

\emph{Short vectors.} For each \(t\) the certificate supplies \(d,c\)
such that, with \(r=dt+cM\),
\[
 \gcd(d,c)=1,\qquad |d|>R,\qquad (|d|+|r|)R<M.
\]
Then \(dy-Xr\) is divisible by \(M\) and has absolute value below
\(M\). Writing \(y=Xt+kM\) gives \(dk=Xc\), hence \(d\mid X\),
a contradiction. This is the test of \LeanRef{Section9.reject_at_power}
and \LeanRef{Section9.reject_pair}. For the larger table at \(q=11\)
one can instead take \(t=-s\), \(d>0\), \(r=ds\bmod M\), testing
\(\gcd(d,r)=1,\ d>R,\ (d+r)R<M\).
Now \(dy+Xr=0\) again forces \(d\mid X\).
A certified upper bound for \(R\) works in the same inequalities.
Swapping \(X,y\) inverts all local roots simultaneously,
reducing four or sixteen checks to two or eight.

\emph{Euclidean reconstruction.} When \(2R^2<M\), run the Euclidean
algorithm from \((0,M),(1,t)\), with \(0\le t<M\), dividing on the
second coordinates. Stop at the first row \((d,r)\) with \(r\le R\)
and let the preceding row be \((D,s)\). These rows form a basis of
the lattice \(Xt\equiv y\bmod M\). Write a hypothetical solution
as \(i(D,s)+j(d,r)\). Since \(0<|y|\le R<s\), one has \(j\ne0\)
and \(ij\le0\). Since \(Dd\le0\), this implies \(|d|\le X\).
The determinant bound \(2R^2<M\) then forces \(dy=Xr\).
As in the short-vector test the unimodular coefficient matrix
gives \(\gcd(d,c)=1\) for \(r=dt+cM\), so the solution is an integral
multiple of \((d,r)\). Primitivity fixes the multiple up to sign.
Thus \(|d|>R\) excludes this residue
(\LeanRef{Section9.reconstruction}).

\subsection*{Coverage of the base intervals}
For the interval tests put \(z=10i+1\). A row may be rejected
immediately by exhibiting any positive divisor of \(z\) that is
not \(1\bmod10\). The remaining rows use the tests just proved.
For an independent check one may always use \(M=N\), since
\(2R^2\le2\sqrt{10N}<N\). For each \(\ell^e\parallel N\), lift an
integer \(u\) of order five modulo \(\ell\) to \(u^{\ell^{e-1}}\)
modulo \(\ell^e\). Each powering by \(\ell\) gains a digit and
preserves the reduction. Combine the four choices per prime by
the Chinese remainder theorem and apply Euclidean reconstruction.
The Lean certificates use the following ranges.

\begin{itemize}
\item For \(q=11\), the range \(1\le i<10000\) uses short vectors
for one or two prime powers. The range \(10000\le i<2175000\)
uses the compressed tests of \LeanRef{Section9.Dense11.checked}
with simultaneous inversion. The theorem \LeanRef{Section9.clear_eleven}
joins them into a single interval covering all \(2\,174\,999\) indices.
Together with the sharper bounds this gives
\LeanRef{Section9.trivial_five_eleven}.
\item For \(q=13\) the same one- or two-prime-power test on
\(1\le i<105000\) excludes all \(104\,999\) indices
(\LeanRef{Section9.clear13}).
\item Use \(1\le i<2400\) for \(q=17\) and \(1\le i<820\) for \(q=19\),
first testing a forbidden prime divisor or four short vectors at
one prime power. By \LeanRef{Section9.short_list17} and
\LeanRef{Section9.short_list19} only the following bases can remain.
\[
\begin{array}{c|l}
q& z\\ \hline
17&4331,7171,12221,13231,13981,15851,18271,19781,20801\\
19&1271,4331 .
\end{array}
\]
For each listed base, two prime powers dividing \(N\) give
\(2R^2<M\) and all sixteen reconstructed denominators exceed \(R\)
in absolute value (\LeanRef{Section9.troublesome17} and
\LeanRef{Section9.troublesome19}).
\item For \(q=23\) there are \(58\) prime-power bases. The six
others are \(341\), \(451\), \(671\), \(781\), \(1111\) and \(1271\). Use all four or sixteen
residues modulo \(N\) respectively. For \(q=29,31\), each prime
from \(37\) through \(59\), and \(61\), the numbers of admissible
bases are \(16,11,5,1\), respectively, all prime powers.
In every case the Euclidean first coordinate exceeds \(R\) in
absolute value. The checks give \LeanRef{Section9.trivial_prime_ge23}.
\end{itemize}
Thus every prime \(q\ge11\) has been treated. The two remaining
prime exponents \(5,7\) are handled in Sections~\ref{sec:fifth}
and~\ref{sec:seventh}.

\section{Fifth powers at prime index five}\label{sec:fifth}

Suppose \(n=5\) and \(x=X>|y|>0\). We first treat two classes by
the elliptic curve of Section~\ref{sec:quintic-even}. For the other
two classes a smaller height bound allows a sieve on a pair of
integers in the real quadratic subfield.

\subsection*{Four residue classes}
Write \(\xi=e^{2\pi i/5}\), \(\lambda=1-\xi\), \(U=1+\xi\) and
\(\varphi=(1+\sqrt5)/2\). The coprime factors after division by
\(\lambda^\epsilon\) generate fifth powers of ideals. Since
\(\Z[\xi]\) is principal, \LeanRef{IsSolution.cyclotomic_factor_five}
gives a fifth power times a unit after this division.
By \eqref{eq:fifth-unit-decomp}, every unit is \(\pm\xi^i U^m\)
(\LeanRef{Section11.fifth_unit_decomposition}).

Absorb the sign and the multiples of five in \(m\) to obtain
\[
 x+\xi y=\lambda^\epsilon \xi^j U^k\beta^5,\qquad
 0\le j,k<5,\qquad \beta\in\Z[\xi].
\]
Here \(\beta^5\bmod25\) depends only on \(\beta\bmod5\).
For the \(50\) prefactors, run the four coordinates of \(\beta\)
through \(0,\ldots,4\), reducing modulo \((25,\Phi_5)\).
Require both final coordinates to vanish and at least one leading
coordinate to be a unit. The necessary conditions are
\[
\begin{array}{c|cccc}
 (\epsilon,j,k)&(0,0,0)&(0,1,0)&(0,0,1)&(1,0,0)\\
 \hline
 [x:y]\bmod25 &[1:0]&[0:1]&[1:1]&[1:-1]
\end{array}
\]
by \LeanRef{Section10.fifth_filter}. Call the first two classes pure.
In the second one interchange \(x,y\) and conjugate \(\beta\) when
testing local conditions, since \(y+\xi x=\xi\overline{x+\xi y}\).

Put \(\delta=\beta\bar\beta=(a+b\sqrt5)/2\), and let \(\delta'\)
be its conjugate. Define
\begin{align*}
 A&=x^2+(\varphi-1)xy+y^2,& B&=x^2-\varphi xy+y^2,\\
 Q(a,b)&=a^4+10a^2b^2+5b^4,& M_1(a,b)&=5bQ(a,b),\\
 M_0(a,b)&=a^5+50a^3b^2+125ab^4 .
\end{align*}
Thus \(32\delta^5=M_0+M_1\sqrt5\). Relative norms and their
conjugates give
\[
\begin{array}{c|cc|l}
 & A/\delta^5&B/(\delta')^5&\text{integer identity}\\
\hline
 \text{pure}&1&1&M_1=16xy\\
 U&\varphi^2&\varphi^{-2}&16(x-y)^2=-5bQ\\
 \lambda&\sqrt5/\varphi&\sqrt5\varphi&16(x+y)^2=25bQ
\end{array}
\]
and in the pure case \(M_0=16(2x^2-xy+2y^2)\).

We have \(a>0\), \(a^2-5b^2=4|z|>0\) and \(5\nmid a\).
A common odd prime divisor of \(a,b\) would divide \(z\) and, by
the last column, one of \(xy,x-y,x+y\). The first and last are
coprime to \(z\). In the middle case \(x^5+y^5\equiv2x^5\)
would force the prime to divide \(x\). Also \(a,b\) have the same
parity, and when both are even their halves have opposite parity
since \(z\) is odd. Thus for \(b/a=v/u\) in lowest terms with
\(u>0\), \((a,b)=e(u,v)\) where \(e=1\) for equal parities and
\(e=2\) otherwise (\LeanRef{Section10.coefficients_of_norm}).

\subsection*{The two non-pure classes}
Here \(b\ne0\) by the identities above.
As \(Q(a,b)=e^4Q(u,v)\) and \(Q(u,v)\) is coprime to \(5b\),
the last column shows that \(Q(a,b)=s^2\) for an integer \(s\).
For \(U\), \(|b|/5\) must be a rational square, and for \(\lambda\)
so must \(|b|\). Put \(r=b/a\), \(w=s/a^2\). Then
\(w^2=1+10r^2+5r^4\), and
\[
 U_0=\frac{s+a^2+5b^2}{2b^2},\qquad V=U_0/r
\]
give a point of \(E_0\) with \(U_0 V\ne0\).
Both \(A,B\) are at most \(4X^2\), and both norm multipliers
are at least \(1/4\). Hence \(a\le 2(16X^2)^{1/5}\), so that
\(\log a<60\) by the bound \(\log X<145.52\) in
Section~\ref{sec:p5-odd-height}. The multiplicative height of
\(U_0\) is at most \(10a^2\) since \(|s|\le4a^2\).
By Lemma~\ref{lem:quintic-mw} and \eqref{eq:quintic-ell-height},
the absolute index \(m\) of the point modulo torsion satisfies
\[
 0.258m^2\le \log H(U_0)+\tfrac13\log44
 <120+\log10+\tfrac13\log44<0.258\cdot22^2 ,
\]
where \(H\) is the multiplicative height. Here \(m=0,1\) are excluded by
\(0<|r|<1/\sqrt5\), and the absolute ratio is unchanged by
negation or addition of the point of order two. For each
\(2\le m\le21\) compute \(mP\) by successive additions of \(P\).
Whenever \(5|r|^2<1\), recover \(|b|\) from \(|r|\) by the parity
rule and test the reduced numerators and denominators of \(|b|\)
and \(|b|/5\) for squares. Neither is a square at any such index
(\LeanRef{Section10.forbidden_multiples}). This excludes both
non-pure classes (\LeanRef{Section10.exclude_nonpure}).

\subsection*{A square cover for the untwisted equation}
We now have \(\epsilon=0\). For each primitive fifth root \(t\)
take both signs in the ratio \(v/u\), where
\[
 u^2=-t(1+t)(x+t^2y),\qquad v^2=-t(x+t^3y),\qquad
 v^2-u^2=t^2(x+ty).
\]
Use the square comparison at \(T=5/2\), adjoining inverses to the
eight ratios. All local contents vanish. At a prime dividing the
last expression to order \(m\ge5\), the two signs give the short
and long flags with \(c=m,\ d=4m/5\le m-1\), using the first-order
bounds of Section~\ref{sec:p5-odd-height}. Their mean is at least
\(0.5679m\), since
\[
 \frac{(1+2^{-1/4})\sqrt{(5/2)(24/25)}-2}{5/2-1}>0.5679 .
\]
If \(u^2\) or \(v^2\) has positive order \(m\), the inactive term
\(m/4\) absorbs the loss of one. At unit places the losses are at
most \(1\) at \(2\), \(3/4\) at \(5\) and zero elsewhere. Thus for
\(L=(5/4)\log|z|\) the total gain is at least
\(0.5679L-\log2-\tfrac34\log5\) by \LeanRef{Section10.pure_local}.

The two values of \(\log(|u|+|v|)\) are
\[
 h_1=\tfrac14\log B+\log(1+\sqrt\varphi),\qquad
 h_2=\tfrac14\log A+\log(1+1/\sqrt\varphi).
\]
Since \(AB=z^5\) and \((1+\sqrt\varphi)(1+1/\sqrt\varphi)\le4.0584\),
their mean is at most \(L/2+\log2+0.0073\).
Multiply both coordinates by a root of
\(\alpha^{10000}=(1+t)^k\), taking
\(k=\lfloor5000(h_2-h_1)/\log\varphi\rfloor\).
This adds opposite corrections at the two embeddings and leaves
all finite absolute values unchanged. The upper bound for both
values increases from the mean by at most \(0.0001\).
The frame correction for at most \(16\) ratios is at most \(2.01855\).
Consequently \eqref{eq:cyclic-global} gives
\[
 0.5679L-\log2-\tfrac34\log5
 \le\max(9,L/2+\log2+0.0074)+\log2+2.01855 .
\]
Using \(L\ge\log X-\tfrac14\log2\), we obtain
\(\log X<78.43\) (\LeanRef{Section10.pure_height}).

\subsection*{Bounds on the half coefficients}
In either pure class \(b\ne0\) since \(M_1=16xy\).
Reducing the four coordinates of \(\beta\) modulo \(2\) and
testing the vanishing of the \(\xi^2\) coefficient of
\(\xi^j\beta^5\) gives \(2\mid b\) for \(j=0,1\).
Indeed, for \(\beta=\sum_{i=0}^3 c_i\xi^i\) one tests the parity of
\(b=c_0c_1+c_1c_2+c_2c_3-c_0c_2-c_0c_3-c_1c_3\)
in these \(32\) tests. Hence \(2\mid a\) as well
(\LeanRef{Section10.fifth_pure_factor}).

The pure identities imply \(3|M_1|\le M_0\), whence \(11|b|<a\).
Indeed, for \(c=11|b|-a\ge0\) one would have
\begin{align*}
 11^5(3|M_1|-M_0)
 &=8864a^5+a^2c(135840a^2-19600ac+3400c^2)\\
 &\quad+c^3(10000a^2-1000ac+75c^2)>0 .
\end{align*}
On this cone \(64a^5\le75(M_0+M_1)\), since the difference of the
right and left sides is
\begin{align*}
 &a^3(11a^2+375ab+3200b^2)\\
 &\qquad+ab^2(550a^2+3750ab+9000b^2)+375b^4(a+5b)\ge0 .
\end{align*}
Thus \(a^5\le75X^2\), giving \(a<10^{14}\). With
\(a_0=a/2,\ b_0=b/2\), use \(b\ne0\) and \LeanRef{Section10.pure_half_box}
to obtain
\[
 0<a_0<A_0=50000000000000,\qquad
 0<|b_0|<B_0=4550000000000 .
\]

\subsection*{Local restrictions and the determinant test}
For each prime in the following table we compute a list \(R_\ell\)
containing \(b_0/a_0\bmod\ell\). The last row is auxiliary.
\[
\begin{array}{ll}
\toprule
 \ell\text{ in order}&\#R_\ell\text{ in order}\\
\midrule
 3,19,29,59,5,751,79,199,271,251&1,1,1,1,1,5,3,4,5,5\\
 239,109,101,499&6,5,5,9\\
 661,421,401,349&10,10,10,8\\
\bottomrule
\end{array}
\]
At \(5\), \(25\mid xy\) gives \(5\mid b\) since \(5\nmid aQ\).
For the other primes use the swap above to obtain \(x+\xi y=\beta^5\)
for the local calculation. The \(3^4\) power-basis residues show
\(3\mid y\). At the primes \(\ell\equiv1\bmod5\), retain finite
slopes \(s=x/y\) for which all nonzero \(s+t\), with \(t\) running
over the four primitive fifth roots, have equal
\((\ell-1)/5\)-th powers. At \(\ell\equiv-1\bmod5\), work modulo
\(w^2-hw+1\) for both roots of \(h^2+h=1\). Require
\((s+w)^{(\ell+1)/5}\) to have zero coefficient of \(w\), since
raising a fifth power to that exponent gives a norm.

Both axes give \(M_1/M_0=0\), so encode the infinite slope by
\(s=0\). At \(3\) use this value alone. The retained slopes all satisfy
\(q(s)=2(s^2+1)-s\ne0\bmod\ell\). Thus \(M_0\ne0\bmod\ell\)
and \(\ell\nmid a\). Collect all \(t\bmod\ell\) satisfying
\(q(s)M_1(1,t)=sM_0(1,t)\) for at least one of these slopes.
The local implication, including division by two, is
\LeanRef{Section10.PureCRT.pass_all}.

Let \(M=514167124744576676312776965\), the product of the primes
in the first two rows. For each choice of residues combine them
to \(t\bmod M\). The two rows give \(1500\) and \(1350\) partial
sums using the weights
\((M/\ell)((M/\ell)^{-1}\bmod\ell)\).
For each of the \(2\,025\,000\) combinations take a nonzero signed
integer \(d\), and put \(r=dt\bmod M\) in \([0,M)\), with
\[
 |d|B_0+rA_0<M.
\]
To reproduce the witnesses, start with \((M,0),(t,1)\) and take
Euclidean remainders in the first coordinate, applying the same
operations to the second, until the current pair \((r,d)\) satisfies
the inequality. Since \(M\mid db_0-ra_0\), we must have
\(db_0=ra_0\). Each certificate has either \(r=0\), impossible
since \(b_0\ne0\), or an auxiliary prime \(\ell\) for which
\(ds\not\equiv r\bmod\ell\) for every \(s\in R_\ell\), contradicting
the equality since \(\ell\nmid a_0\).
The partial sums and coverage are verified in
\LeanRef{Section10.PureCRT.slope_covered}, and the determinant
checks in \LeanRef{Section10.PureCRT.all_clear}. This proves
\LeanRef{Section10.trivial_five_five}.

\section{Seventh powers at prime index five}\label{sec:seventh}

We finish the prime exponents at index five. Suppose that \(n=7\) and
normalize to \(x=X>|y|>0\). Section~\ref{sec:p5-odd-height} gives
\(\log X<64.58\), hence \(X<112\cdot10^{26}\).
Let \(\xi\) be a primitive fifth root of unity. In the factorization of
\(x+\xi y\), absorb the signed root of unity into the seventh power
and reduce the exponent of \(1+\xi\) modulo seven. This gives
\[
 x+\xi y=(1-\xi)^\epsilon(1+\xi)^k\beta^7,\qquad
 -3\le k\le3,\qquad \beta\in\Z[\xi].
\]
The seventh power modulo \(49\) depends only on \(\beta\bmod7\).
For each \((\epsilon,k)\) run the four power-basis coordinates of
\(\beta\) through \(0,\ldots,6\), multiplying modulo
\((49,1+t+t^2+t^3+t^4)\). Discard products with either of the last
two coordinates nonzero or both leading coordinates divisible by~7.
The remaining products satisfy the following restrictions
(\LeanRef{Section11.seventh_candidates}).
\[
\begin{array}{ccl}
\toprule
\text{case}&(\epsilon,k)&\text{condition}\\
\midrule
0 &(0,0),(1,-3)&49\mid x\ \text{or}\ 49\mid y\\
+ &(0,1),(1,-2)&49\mid x-y\\
- &(0,3),(1,0)&49\mid x+y\\
\bottomrule
\end{array}
\]

\subsection*{A real quadratic reduction}
Choose \(r=1+2(\xi+\xi^{-1})\), so \(r^2=5\). Put
\[
 U=(3+r)/2,\quad T=(5-r)/2,\quad S=(5+r)/2,\quad
 \gamma=\beta\bar\beta .
\]
Taking the relative norm gives
\(x^2+y^2+(r-1)xy/2=T^\epsilon U^k\gamma^7\).
For the pairs \((0,0),(0,1),(1,0)\) set \((\delta,C)=(\gamma,1)\).
For \((0,3)\) take \((S\gamma,625)\) and for \((1,-3),(1,-2)\)
take \((T\gamma,125)\). Write \(\delta=(a+br)/2\) with \(a,b\in\Z\)
and \(128\delta^7=M_0+M_1r\), where
\begin{align*}
 M_0(a,b)&=a^7+105a^5b^2+875a^3b^4+875ab^6,\\
 M_1(a,b)&=b(7a^6+175a^4b^2+525a^2b^4+125b^6).
\end{align*}
Comparing coordinates using \(ST=5\), \(S^2=5U\) and \(T^2=5/U\)
gives the following identities in \LeanRef{Section11.SevenNorm.reduce}.
\[
\begin{array}{ccc}
\toprule
\text{case}&M_0/(64C)&M_1/(64C)\\
\midrule
0&2x^2-xy+2y^2&xy\\
+&3x^2-4xy+3y^2&-(x-y)^2\\
-&x^2+y^2&(x+y)^2/5\\
\bottomrule
\end{array}
\]
In particular \(a>0\), \(b\ne0\), \(a^7\le M_0\) and
\(125|b|^7\le |M_1|\). In case \(0\) one has \(3|M_1|\le M_0\),
which forces \(a>16|b|\). Indeed, if \(c=16|b|-a\ge0\), expand
\(16^7(3M_1(a,|b|)-M_0(a,|b|))\) in \(a,c\).
The constant term in \(c\) is \(4997575a^7\). Group the terms of
degrees \(1,2,3\), then \(3,4,5\), then \(5,6,7\), allocating
\(2000000a^4c^3\) to the first group and \(100000a^2c^5\) to the
second. After removing \(a^4c,a^2c^3,c^5\), respectively, each
quadratic has positive leading coefficient and negative discriminant.
Thus \(7\cdot16^6|b|^7\le |M_1|\) in case \(0\).
Substitution of the bound for \(X\) gives \(a\le A,\ |b|\le B\) with
\[
 (A,B)=\begin{cases}
 (470000000,27000000)&\text{in case }0,\\
 (1200000000,540000000)&\text{in cases }+,-.
 \end{cases}
\]

\subsection*{Local slopes}
For each modulus \(m\) below we obtain \(\gcd(a,m)=1\) and a list
\(R_m\) containing \(b/a\bmod m\). Start with the projective slope
\([x:y]\). At a split prime \(\ell\), run through \([s:1]\) and
\([1:0]\) in \(\mathbb P^1(\F_\ell)\). For a representative \([u:v]\),
the nonzero values
\[
 \left(\frac{u+t v}{(1-t)^\epsilon(1+t)^k}\right)^{(\ell-1)/7}
 \qquad(t\ne1,\ t^5=1)
\]
must agree, since scaling the representative multiplies them all by
the same factor. At \(\ell=71,211,281,421,491\) this forces \(x\equiv y\)
in case \(+\) and \(x\equiv-y\) in case \(-\). Thus \(M_0\equiv
128Cy^2\ne0\bmod\ell\) and \(\ell^2\mid M_1\). Since \(a\mid M_0\),
we may take \(R_{\ell^2}\) to be the roots of \(M_1(1,t)\bmod\ell^2\).
There are seven at each modulus
(\LeanRef{Section11.SevenNorm.pass_pm}).

In case \(0\) use the split test at \(71,211,281,491,631,701\).
At \(139,349,419,2029\) use both quadratic factors
\(w^2-hw+1\) of \(\Phi_5\) over \(\F_\ell\), where \(h^2+h=1\).
For a finite slope \(s\) require that \((s+w)^{(\ell+1)/7}\)
have zero coefficient of \(w\) in both factors. Indeed, conjugation
sends \(w\) to \(w^{-1}\). The seventh power contributes a norm,
and the quotient of the conjugate unit factor by the original factor
has order dividing \(10\mid(\ell+1)/7\).
At \(7\) use the condition modulo \(49\) above.
For all these primes the infinite slope gives the same ratio
\(M_1/M_0\) as \(s=0\). For each retained finite \(s\) put
\(Q(s)=2(s^2+1)-s\). Direct enumeration gives \(Q(s)\ne0\), so
\(\ell\nmid a\). Collect all \(t\bmod\ell\) satisfying
\[
 Q(s)M_1(1,t)=s M_0(1,t)\pmod\ell
\]
for some retained \(s\), including \(s=0\).
This is the test of \LeanRef{Section11.SevenNorm.pass_axis}.

\subsection*{Two determinant checks}
Combine one residue from each main list by the Chinese remainder
theorem. The main moduli in case \(0\) are
\(7,139,211,281,349,631,2029\), with list sizes \(1,4,7,7,6,7,16\).
Use \(71,419,491,701\) as auxiliary moduli. In cases \(+,-\) the
main moduli are \(71^2,211^2,281^2,421^2\), with auxiliary modulus
\(491^2\).

For every combined residue \(t\bmod M\), where \(M\) is the product
of the main moduli, the certificate gives a signed integer \(d\ne0\).
Set \(r_0=dt\bmod M\) in \([0,M)\). The checks are
\[
 |d|B+r_0 A<M,\qquad
 r_0=0\quad\text{or}\quad
 \exists m\ \text{auxiliary},\quad
 d s\not\equiv r_0\pmod m\quad(s\in R_m).
\]
Indeed \(db-ar_0\) is a multiple of \(M\) of absolute value less
than \(M\). Its vanishing would force \(b=0\) or contradict the
auxiliary condition after cancellation of \(a\) modulo \(m\).
The witnesses can be recovered by the Euclidean algorithm on
\(M,t\), tracking the coefficient of \(t\) until the first size
inequality holds. The complete checks cover \(131\,712\) and \(2401\)
rows respectively, by \LeanRef{Section11.SevenNorm.axisClear} and
\LeanRef{Section11.SevenNorm.pmClear}. This proves
\LeanRef{Section11.trivial_five_seven}.

\section{Completion of the classification}\label{sec:complete}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
At \(p=3\), \LeanRef{three_iff} in Section~\ref{sec:quintic-even}
gives the two implications in part~\textup{(1)}. Let \(p\ge5\).
If \(|x|=|y|\), the conditions on the pair give \(x=y=\pm1\).
Now \(F_p=1\), so \(\epsilon=0\) and \(z^n=1\).
Conversely, these choices give solutions, including \(z=-1\) for
even \(n\). Suppose henceforth that \(|x|\ne|y|\).

\emph{Squares and multiples of four.} Suppose \(n=2\) or \(4\mid n\).
Reduce to exponent two with base \(z^{n/2}\).
At \(7,11,13,17,19\) use the integral conclusion of
Section~\ref{sec:nineteen} for both twists
(\LeanRef{Aligned.small_square}). At \(23\) and at primes
\(p\ge29\) use Proposition~\ref{prop:rational-squares}
(\LeanRef{Aligned.large_square}). Each forces \(|x|=|y|\).
The twisted square at \(5\) is impossible by
\LeanRef{noTwistedSquare_five}. Hence these two cases require
\(p=5,\epsilon=0\). If \(4\mid n\), reduce further to the fourth
power with base \(z^{n/4}\). The bound of
Proposition~\ref{prop:small-field-height} and the test in
Section~\ref{sec:quintic-even} give a contradiction
(\LeanRef{Section5.no_fourth}).

\emph{Odd prime divisors.} If \(n\ne2\) and \(4\nmid n\), choose
an odd prime \(q\mid n\). Replacing \(z\) by \(z^{n/q}\)
preserves the pair and twist. For \(p=5,7\) and \(q=3\)
apply Proposition~\ref{prop:cubic} (\LeanRef{Aligned.cubic}).
For \(p=5\) the exponents \(5,7\) are treated in
Sections~\ref{sec:fifth} and~\ref{sec:seventh}. For \(11,13,17,19\)
and \(q\ge23\) use Section~\ref{sec:p5-odd-height}.
These steps give \LeanRef{Aligned.quintic_odd}.
At \(p=7,\ q\ge5\) apply Proposition~\ref{prop:seven-eleven}.
At \(p\ge11\) use Proposition~\ref{prop:large-odd}, which includes
the case \((p,q)=(11,3)\) from Section~\ref{sec:small-sieves}.
Every case contradicts \(|x|\ne|y|\).

Thus \LeanRef{Aligned.branches} and \LeanRef{PrimeCases.support}
give \LeanRef{Aligned.support}, namely
\((p,n,\epsilon)=(5,2,0)\). Section~\ref{sec:quintic-even}
identifies exactly these nontrivial solutions with the family
in part~\textup{(3)} by \LeanRef{exceptional_iff}.
The reverse implication for all three parts is
\LeanRef{Classified.isSolution}. The totality of the family and
the infinitude of its positive primitive pairs follow from
\LeanRef{quinticFamily_total} and \LeanRef{positivePairs_infinite}.
\end{proof}

\section{Formal proof and reproducible computations}\label{sec:formal}

\subsection{Statement and proof dependencies}
The companion project uses Lean~4.35.0 and mathlib~v4.35.0.
The proof of Theorem~\ref{thm:main} in this edition is
\begin{verbatim}
CyclotomicForms.Aligned.classification :
    CyclotomicForms.ClassificationTheorem
\end{verbatim}
The target is defined in \texttt{CyclotomicForms/Section12/Main.lean}.
For each odd prime \(p\), integers \(x,y,z\), and natural numbers
\(\epsilon,n\) with \(\epsilon=0\) or \(1\) and \(n>1\), its first
conjunct asserts the equivalence of \LeanRef{IsSolution} and
\LeanRef{Classified}. The former contains the gcd and nonvanishing
conditions and the homogeneous equation. The latter is the disjunction
of the three families in the theorem. The definitions in
\texttt{CyclotomicForms/Defs.lean} specify the signs and symmetries.
The two other conjuncts are \LeanRef{QuinticFamilyTotal} and the
infinitude of \LeanRef{PositivePairs}.

The file \texttt{CyclotomicForms/Aligned.lean} assembles the
branches in Section~\ref{sec:complete}. The rational point table
is a consequence of the integral descent. The classification
uses that descent directly. The two height estimates precede the
finite exclusions. The cubic proposition in fractional form is
obtained from the integral cubic results by clearing the denominator.
The project includes earlier proofs for comparison. The dependency
check for this edition excludes use of the earlier classification
to deduce any of the three propositions or the new classification.

\subsection{Reproduction}
Download \texttt{CyclotomicFormsLean.zip} from\\
{\small\url{https://github.com/liuchangmath/perfect-powers/releases/tag/lean-v1.0.0}}. Extract it and run the following commands in \texttt{CyclotomicFormsLean}.
\begin{verbatim}
lake exe cache get
sh verify_aligned.sh
lake env lean VerifyStatement.lean
\end{verbatim}
The first command retrieves the mathlib cache. The second builds
the library, audits declarations, runs examples, replays the assembly
and square modules and checks the cited names. The third checks
the classification with its three cases expanded, all six propositions
and all seven lemmas. For Lemma~\ref{lem:sq-four} it checks the
dyadic conclusion separately for each of the five fields. The file \texttt{proof-map.tsv} records
the source locations and dependencies of the cited declarations.
Among the \(301\) distinct
identifiers, \(289\) occur in the dependency graph of the main result,
\(6\) more in the graphs for Propositions~\ref{prop:nineteen},
\ref{prop:small-field-height} and~\ref{prop:cubic}, and \(6\) in
separate results about the real fields, the matrices and the
elliptic curves or their applications.

The project includes the source of the comparison theorem of
\cite{OpenAI-Cyclic}. The version, license and adaptations are
recorded in \texttt{OAI-SOURCE.md}. The finite certificates are
checked in Lean. Generators and independent numerical tests are
not hypotheses of the proofs. The axiom dependencies of
\LeanRef{Aligned.classification} are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection{Matching the paper and the Lean project}
To check that the paper and the formalization match, place the archive
\texttt{Chang-Liu-Perfect-Powers-Source.zip} in the parent directory of
\texttt{CyclotomicFormsLean}. After the build, run the following commands
from the Lean project directory.
{\small
\begin{verbatim}
lake env lean CheckPaper.lean > checked.log
python3 check_sources.py ../Chang-Liu-Perfect-Powers-Source.zip checked.log
\end{verbatim}
}
The Python script checks the source hashes against \texttt{paper-sources.tsv}
and the order and locations of the printed Lean references against
\texttt{proof-map.tsv}. It also compares the recorded modules and
dependency roles with the output of \texttt{CheckPaper.lean}.

Lean checks the formal statements and proofs. The correspondence
with mathematical prose, the historical discussion and the attribution
of prior work require separate review.

\clearpage
\section*{Provenance and acknowledgements}
Chang Liu posed the research question and directed the investigation.
AI generated the mathematical arguments, manuscript and verification
programs. The initial draft credits \mbox{OpenAI}'s GPT-6.3 Astra.
\mbox{OpenAI} Codex
was used for the Lean formalization, the computational checks, and the
revision of the proofs and exposition. The Lean project incorporates
the external source files described above.

Chang Liu thanks Preda Mih\u{a}ilescu for earlier discussions of
the strong Fermat problem.


\begin{thebibliography}{99}
\raggedright
\bibitem{OpenAI-Cyclic}
OpenAI, \emph{Beal's conjecture and primes of order three},
December 14, 2026; companion Lean files at commit
\texttt{d8a83e95f2784780115951f4e26343f0de305676}.
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Jets.lean}{Jets.lean};
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Cyclic/Cover.lean}{Cyclic/Cover.lean};
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Cyclic/Local.lean}{Cyclic/Local.lean};
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Cyclic/LocalEstimate.lean}{Cyclic/LocalEstimate.lean};
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Cyclic/Global.lean}{Cyclic/Global.lean};
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Cyclic/Bridge.lean}{Cyclic/Bridge.lean},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Spectral.lean}{Spectral.lean},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/SpectralBound/Inequality.lean}{SpectralBound/Inequality.lean}.
\bibitem{Ivorra}
W.~Ivorra, \emph{Sur les courbes hyperelliptiques cyclotomiques et les
\'equations \(x^p-y^p=cz^2\)}, Dissertationes Mathematicae
\textbf{444} (2007), 1--46.
\newline\mbox{\url{https://doi.org/10.4064/dm444-0-1}}.
\href{https://www.impan.pl/en/publishing-house/journals-and-series/dissertationes-mathematicae/all/444/0/88117/sur-les-courbes-hyperelliptiques-cyclotomiques-et-les-equations-x-p-y-p-cz-2}{Publisher page}.
\bibitem{IvorraThesis}
W.~Ivorra, \emph{\'Equations diophantiennes ternaires de type
\((p,p,2)\) et courbes elliptiques}, doctoral thesis, Universit\'e
Paris~VI, 2004, Chapter IV, Theorem 2.
\href{https://www.imj-prg.fr/theses/pdf/wilfrid_ivorra.pdf#page=136}{PDF, page 136}.
\bibitem{Walsh}
P.~G.~Walsh, \emph{Squares in Lucas sequences with rational roots},
Integers \textbf{5} (2005), no.~3, A15.
\newline\mbox{\url{https://doi.org/10.5281/zenodo.7955874}}.
\href{https://emis.de/ft/19979}{Journal PDF}.
\bibitem{Masley}
J.~M.~Masley, \emph{Solution of small class number problems for cyclotomic fields},
Compositio Math.\ \textbf{33} (1976), 179--186.
\href{https://numdam.org/item/CM_1976__33_2_179_0/}{Numdam archive}.
\bibitem{SilvermanTate2015}
J.~H.~Silverman and J.~Tate, \emph{Rational Points on Elliptic Curves},
2nd ed., Springer, 2015.
\newline\mbox{\url{https://doi.org/10.1007/978-3-319-18588-0}}.
\bibitem{SilvermanAEC}
J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves},
2nd ed., Springer, 2009.
\newline\mbox{\url{https://doi.org/10.1007/978-0-387-09494-6}}.
\bibitem{PS} B.~Poonen and M.~Stoll, \emph{Most odd degree hyperelliptic
curves have only one rational point}, Ann. of Math. (2) \textbf{180}
(2014), 1137--1166.
\newline\mbox{\url{https://doi.org/10.4007/annals.2014.180.3.7}}.
\bibitem{Stoll01} M.~Stoll,
\emph{Implementing 2-descent for Jacobians of hyperelliptic curves},
Acta Arith. \textbf{98} (2001), 245--277.
\newline\mbox{\url{https://doi.org/10.4064/aa98-3-4}}.
\href{https://www.impan.pl/en/publishing-house/journals-and-series/acta-arithmetica/all/98/3/83397/implementing-2-descent-for-jacobians-of-hyperelliptic-curves}{Publisher page}.
\bibitem{Poonen98}
B.~Poonen, \emph{Some diophantine equations of the form \(x^n+y^n=z^m\)},
Acta Arith.\ \textbf{86} (1998), 193--205.
\newline\mbox{\url{https://doi.org/10.4064/aa-86-3-193-205}}.
\bibitem{Leiden17}
W.~Ivorra, Problem~17 in
\href{https://pub.math.leidenuniv.nl/~evertsejh/07-workshop-problems.pdf}{\emph{Some open problems about Diophantine equations}},
Lorentz Center, Leiden, May 2007, p.~3.
\bibitem{GQ}
G.~Gras and R.~Qu\^eme, \emph{Vandiver papers on cyclotomy revisited and Fermat's Last Theorem},
Publ. Math. Besan\c{c}on Algèbre Th\'eorie Nombres (2012), no.~2, 47--111.
\newline\mbox{\url{https://doi.org/10.5802/pmb.a-146}}.
\bibitem{Roguski}
G.~Roguski, \emph{The Strong Fermat equation via cyclic heights and two Jacobians},
v1.0.1, 15 December 2026, \newline\mbox{\url{https://doi.org/10.5281/zenodo.25251711}}.
\end{thebibliography}
\end{document}